\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Orbit equivalence universality of the unitary group and the classification of II1 factors}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{thmx}{Theorem}

\newtheorem{corx}[thmx]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\VV}{\mathcal V}
\newcommand{\UU}{\mathcal U}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qp}{\mathbb Q_{>0}}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Symf}{\operatorname{Sym_{fin}}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Ury}{\mathbb U}
\newcommand{\QU}{\mathbb{Q}\mathbb{U}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Chat}{\widehat C}
\newcommand{\chihat}{\widehat\chi}
\newcommand{\Lt}{\ell^2(X;\mathbf x)}
\newcommand{\Ltp}{\ell^2(X';\mathbf y)}
\newcommand{\bx}{\mathbf x}
\newcommand{\by}{\mathbf y}
\newcommand{\Gau}{\mathsf G}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\simAut}{\simeq_{\mathrm{Aut}}}
\newcommand{\Fock}{\mathcal F}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\T}{\mathcal T}
\newcommand{\vN}{\mathrm{vN}}

\title[Universality of the unitary group and $\mathrm{II}_1$ factors]
{Orbit equivalence universality of the unitary group and the
classification of $\mathrm{II}_1$ factors}
\date{November 2026}

\begin{document}
\begin{abstract}
Let $\UU(\HH)$ be the unitary group of a separable
infinite-dimensional Hilbert space, with the strong operator topology.
We prove that every Polish group is the image of a closed subgroup of
$\UU(\HH)$ under a continuous open homomorphism. Consequently
$\UU(\HH)$ is orbit equivalence universal: the orbit equivalence
relation of every Borel action of every Polish group is Borel
reducible to an orbit equivalence relation of $\UU(\HH)$. This answers
a question of Gao and Pestov. We then prove that
isomorphism of separable factors of any fixed type among
$\mathrm{II}_1$, $\mathrm{II}_\infty$ and $\mathrm{III}_\lambda$,
$0\leq\lambda\leq1$, of all separable factors, and of all separable
von Neumann algebras is Borel bireducible
with the orbit equivalence relation of a universal Borel action of
$\UU(\HH)$, confirming a conjecture of T\"ornquist. Hence the
classification of\/ $\mathrm{II}_1$ factors up to isomorphism is
complete for orbit equivalence relations of Polish group actions: it
is exactly as complex as the classification of separable
$C^*$-algebras up to isomorphism, or of separable Banach spaces up to
isometry, and strictly less complex than the classification of
separable Banach spaces up to isomorphism.

For the first result we color the vertices of a countable weighted
cube by points of the rational Urysohn space in such a way that every
isometry of the rational Urysohn space lifts to an isometry of the
cube, and isometries close to the identity have lifts close to the
identity. A Baire category argument transfers this to the completions,
and the metric of the cube is the square of a Hilbert space distance,
so that its isometries act unitarily. For the second we attach to a
Hilbertian
metric space a Gaussian action of the finitary symmetric group, built
from an incomplete infinite tensor product, whose conjugacy class up
to automorphisms of the group determines the space, and we transfer
these actions to $\mathrm{II}_1$ factors by a W$^*$-superrigidity
theorem of Popa and Vaes.
\end{abstract}
\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small\textbf{AI attribution.} The results in this paper were obtained
by AI agents, including GPT-6.2-Astra and 6.1-sol (OpenAI), and Fable
5.2 and Opus 5.5 (Anthropic). Konstantin Slutsky organized the AI agents but claims
no mathematical contributions to the content of this paper.
\end{minipage}}
\endgroup
\end{center}

\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}

Let $\HH$ be a separable infinite-dimensional complex Hilbert space.
We equip its unitary group $\UU(\HH)$ with the strong operator
topology: $U_j\to U$ means $\|U_j\eta-U\eta\|\to0$ for every
$\eta\in\HH$. With this topology $\UU(\HH)$ is a Polish group. This
paper has two parts. In the first we show that every Polish group is a
quotient of a closed subgroup of\/ $\UU(\HH)$; it follows that the
actions of\/ $\UU(\HH)$ are as complicated, in the sense of Borel
reducibility, as the actions of arbitrary Polish groups. In the second
we show that the isomorphism relation of\/ $\mathrm{II}_1$ factors is
exactly as complicated as the actions of\/ $\UU(\HH)$. Together, the
two parts determine the complexity of the classification problem for
$\mathrm{II}_1$ factors, and for von Neumann algebras with separable
predual in general: it is the largest that an orbit equivalence
relation of a Polish group action can have.

\subsection{The unitary group}
Our first result concerns quotients of closed subgroups of\/
$\UU(\HH)$.

\begin{thmx}\label{thm:A}
For every Polish group $G$ there are a closed subgroup
$R\leq\UU(\HH)$ and a continuous open surjective homomorphism
$R\to G$. Moreover, a single closed subgroup of\/ $\UU(\HH)$ admits
such a homomorphism onto every Polish group.
\end{thmx}

In other words, every Polish group is isomorphic, as a topological
group, to $R/N$ for some closed subgroups $N\trianglelefteq
R\leq\UU(\HH)$. (A continuous surjective homomorphism between Polish
groups is automatically open, by the open mapping theorem for Polish
groups \cite[Section~1.2]{BK96}. We keep the word ``open'' in our
statements because the proofs produce openness directly, and at one
point depend on it.) Quotients cannot be avoided: not every Polish
group is isomorphic to a subgroup of
$\UU(\HH)$: there are Polish groups with no nontrivial continuous
unitary representations at all, the first (abelian) examples being due
to Herer and Christensen \cite{HC75}; see also \cite{SS25}. By a
theorem of Megrelishvili~\cite{Meg01}, the group
$\operatorname{Homeo}_+[0,1]$ of increasing homeomorphisms of the
interval is such a group.

The theorem has a consequence for the classification of orbit
equivalence relations. For a Borel action of a Polish group $G$ on a
standard Borel space $X$ we write $E^G_X$ for its orbit equivalence
relation. If $E$ and $F$ are equivalence relations on standard Borel
spaces $X$ and $Y$, a \emph{Borel reduction} of $E$ to $F$ is a Borel
map $f:X\to Y$ such that
\[
                 x\mathrel E x'\quad\Longleftrightarrow\quad
                 f(x)\mathrel F f(x')\qquad(x,x'\in X);
\]
we write $E\leq_BF$ if one exists, and $E\sim_BF$ (\emph{Borel
bireducible}) if also $F\leq_BE$. Informally, $E\leq_BF$ says that the
$F$-classes serve as complete invariants for $E$, computed in a
definable way. A Polish group $H$ is \emph{orbit equivalence
universal} if for every Borel action of a Polish group $G$ on a
standard Borel space $X$ there is a Borel action of $H$ on a standard
Borel space $Y$ with $E^G_X\leq_BE^H_Y$.

\begin{corx}\label{cor:B}
The unitary group $\UU(\HH)$ is orbit equivalence universal.
\end{corx}

The corollary follows from Theorem~\ref{thm:A} by two standard steps.
An action of $G$ becomes an action of $R$ with the same orbits by
composing with $R\to G$, and an action of the closed subgroup $R$
induces an action of\/ $\UU(\HH)$ to whose orbit equivalence relation
the original one reduces.

Every Polish group $G$ has a \emph{universal} Borel action, whose
orbit equivalence relation is $\leq_B$-above those of all Borel
actions of $G$ \cite[Theorem~2.6.1]{BK96}. We write $E_G$ for the
orbit equivalence relation of a universal Borel action of $G$; it is
well defined up to $\sim_B$. An equivalence relation is
\emph{complete for orbit equivalence relations} if it is Borel
bireducible with some $E^G_X$ and every $E^G_X$ is Borel reducible to
it. In these terms Corollary~\ref{cor:B} says that $E_G\leq_B
E_{\UU(\HH)}$ for every Polish group $G$, that is, that
$E_{\UU(\HH)}$ is complete for orbit equivalence relations.

\subsection{\texorpdfstring{$\mathrm{II}_1$}{II1} factors}
The von Neumann algebras on a fixed separable Hilbert space form a
standard Borel space, as shown by Effros \cite{Eff65}, and so do the
factors among them \cite{Eff65} (see also \cite{Eff66}) and, for each type
$\mathrm{II}_1$, $\mathrm{II}_\infty$ and $\mathrm{III}_\lambda$,
$0\leq\lambda\leq1$, the factors of that type \cite{Eff66,Nie73,HW98};
see Section~\ref{sec:dst}. Our second main result
concerns their isomorphism relations.

\begin{thmx}\label{thm:C}
Isomorphism of separable $\mathrm{II}_1$ factors is Borel bireducible
with $E_{\UU(\HH)}$. The same holds for isomorphism of separable
$\mathrm{II}_\infty$ factors, for isomorphism of separable factors of
type $\mathrm{III}_\lambda$ for every $\lambda\in[0,1]$, for
isomorphism of separable factors, and for isomorphism of separable von
Neumann algebras.
\end{thmx}

Thus the classification problem has the same complexity for every type
of factors in the classifications of Murray and von Neumann and of
Connes, except for type~$\mathrm{I}$, where it is trivial. The upper
bounds are due to Sasyk and T\"ornquist \cite{ST09}, see also
\cite{TL12}; our contribution is the lower bound for $\mathrm{II}_1$ factors, from which the lower
bounds for factors and for von Neumann algebras follow. The lower
bound for $\mathrm{II}_\infty$ factors requires in addition that the
$\mathrm{II}_1$ factors we construct are not isomorphic to proper
amplifications of one another (Proposition~\ref{prop:amp}). The lower
bound for type $\mathrm{III}_\lambda$ uses moreover that these
$\mathrm{II}_1$ factors are full (Lemma~\ref{lem:full}), and the
uniqueness theorem of Houdayer, Marrakchi and Verraedt \cite{HMV19}
for tensor products of full factors with amenable factors. The proof
of Theorem~\ref{thm:C} does not use Theorem~\ref{thm:A}. Combining
Theorem~\ref{thm:C} with Corollary~\ref{cor:B} gives:

\begin{corx}\label{cor:D}
For every Borel action of a Polish group $G$ on a standard Borel space
$X$, the orbit equivalence relation $E^G_X$ is Borel reducible to
isomorphism of separable $\mathrm{II}_1$ factors. Hence the isomorphism relations on
separable factors of any fixed type among $\mathrm{II}_1$,
$\mathrm{II}_\infty$ and $\mathrm{III}_\lambda$, $0\leq\lambda\leq1$,
on all separable factors, and on all separable von Neumann algebras
are complete for orbit equivalence relations.
\end{corx}

The proof of Theorem~\ref{thm:C} passes through two intermediate
classification problems. A \emph{Hilbertian space} is a nonempty
separable complete metric space which is isometric to a subset of a
Hilbert space. By a theorem of Gao \cite[Theorem~4.3]{Gao05}, isometry
of Hilbertian spaces is Borel bireducible with $E_{\UU(\HH)}$. Let
$S=\Symf(\NN)$ be the countable group of permutations of
$\NN=\{1,2,\dots\}$ that move only finitely many points. Two
probability measure preserving (pmp) actions $\alpha$ of $S$ on
$(B,\mu)$ and $\beta$ of $S$ on $(B',\mu')$ are \emph{conjugate up to
an automorphism}, $\alpha\simAut\beta$, if there are
$\delta\in\Aut(S)$ and a measure preserving isomorphism $T:B\to B'$
with
\begin{equation}\label{eq:simaut}
      T\circ\alpha(s)=\beta(\delta(s))\circ T\quad
      \text{a.e., for every } s\in S.
\end{equation}
We write $\alpha^{\otimes\ZZ}$ for the diagonal action
$s\mapsto\prod_{k\in\ZZ}\alpha(s)$ on $(B^\ZZ,\mu^\ZZ)$.

\begin{thmx}\label{thm:E}
To every Hilbertian space $X$, together with a \emph{reference
sequence} (a dense sequence in $X$ in which every term occurs
infinitely often), we assign a pmp action $\Gau_X$ of $S$ on a
standard nonatomic probability space, its \emph{Gaussian tensor
action}, such that for all Hilbertian spaces $X,X'$, and any choice of
reference sequences, the following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $X$ and $X'$ are isometric;
\item[\textup{(ii)}] $\Gau_X\simAut\Gau_{X'}$;
\item[\textup{(iii)}] $\Gau_X^{\otimes\ZZ}\simAut\Gau_{X'}^{\otimes\ZZ}$.
\end{enumerate}
\end{thmx}

Condition (iii) is included because Theorem~\ref{thm:F} below recovers
an action only up to passing to $\alpha^{\otimes\ZZ}$. The second step
transfers actions of $S$ to W$^*$-superrigid actions of a group
$\Gamma\supseteq S$. Fix $n\geq3$, let $u\in\PSL(n,\ZZ)$ be the image
of the elementary matrix $1+E_{1n}$ ($E_{1n}$ the matrix unit) and
$\Sigma=\langle u\rangle\cong\ZZ$, let $\langle\zeta\rangle\cong\ZZ$
be a further infinite cyclic group, and
\begin{equation}\label{eq:Gamma}
  L=S\times\langle\zeta\rangle,\qquad
  \Gamma=\PSL(n,\ZZ)*_\Sigma(\Sigma\times L),
\end{equation}
the amalgamated free product over $\Sigma$. A pmp action $\alpha$ of
$S$ is regarded as an action of $L$ in which $\zeta$ acts trivially,
and is then \emph{coinduced} to an action $\Ind(\alpha)$ of $\Gamma$
(Section~\ref{sec:coinduction}); $M(\alpha)$ denotes the group measure
space von Neumann algebra of $\Ind(\alpha)$. Here $\PSL(n,\ZZ)$
supplies property~(T), and the functions fixed by $\zeta$ single out
the base coordinates (Lemma~\ref{lem:zfix}).

\begin{thmx}\label{thm:F}
Let $\alpha,\beta$ be pmp actions of $S$ on standard nonatomic
probability spaces. Then $M(\alpha)$ is a separable $\mathrm{II}_1$
factor, and
\[
  \alpha\simAut\beta\ \Longrightarrow\ M(\alpha)\cong M(\beta)
  \ \Longrightarrow\ \alpha^{\otimes\ZZ}\simAut\beta^{\otimes\ZZ}.
\]
\end{thmx}

By Theorems~\ref{thm:E} and~\ref{thm:F}, $X$ and $X'$ are isometric if
and only if $M(\Gau_X)\cong M(\Gau_{X'})$, and $X\mapsto M(\Gau_X)$ is
Borel (Section~\ref{sec:borel}); this is the lower bound of
Theorem~\ref{thm:C}.

\subsection{Comparison with other classification problems}
\label{sec:comparison}
Corollary~\ref{cor:D} can be compared with other
classification problems of analysis whose complexity is
known. On one side are the problems which are complete for orbit
equivalence relations. Isomorphism of separable $C^*$-algebras is
Borel reducible to an orbit equivalence relation of a Polish group
action by \cite{EFPRTT13} (see also \cite{FTT14}), and Sabok \cite{Sab16} proved that it is
complete, already for simple AI algebras, by proving completeness of
affine homeomorphism of Choquet simplices. Linear isometry of
separable Banach spaces is complete by a theorem of Melleray
\cite{Mel07}; so are isometry of Polish metric spaces, by Gao and
Kechris and, independently, Clemens \cite{CGK01} (see also \cite{GK03,Cle12}), and homeomorphism of compact metric spaces, by
Zielinski \cite{Zie16}; see also \cite{CG17,Cie19,KV20} for classes of
continua. On the other side, Ferenczi, Louveau and
Rosendal \cite{FLR09} proved that \emph{isomorphism} of separable
Banach spaces, that is, the existence of a bounded linear bijection,
is a \emph{complete analytic} equivalence relation: every analytic
equivalence relation on a standard Borel space is Borel reducible to
it. No orbit equivalence relation has this property. Indeed, by a
theorem of Kechris and Louveau \cite[Section~4]{KL97}, the relation
$E_1$ of eventual agreement between sequences of real numbers is not
Borel reducible to any orbit equivalence relation of a Polish group
action.

\begin{corx}\label{cor:G}\leavevmode
\begin{enumerate}
\item[\textup{(a)}] The following equivalence relations are pairwise
Borel bireducible: isomorphism of separable $\mathrm{II}_1$ factors;
isomorphism of separable $\mathrm{II}_\infty$ factors; isomorphism of
separable factors of type $\mathrm{III}_\lambda$, for each
$\lambda\in[0,1]$; isomorphism of separable factors; isomorphism of
separable von Neumann algebras;
isomorphism of separable $C^*$-algebras; linear isometry of
separable Banach spaces; isometry of Polish metric spaces;
homeomorphism of compact metric spaces.
\item[\textup{(b)}] Each of these relations is Borel reducible to
isomorphism of separable Banach spaces, and isomorphism of separable
Banach spaces is not Borel reducible to any of them.
\end{enumerate}
\end{corx}

Thus separable von Neumann algebras, separable $C^*$-algebras, and
separable Banach spaces up to isometry are equally hard to classify,
and separable Banach spaces up to isomorphism are strictly harder; see
Figure~\ref{fig:landscape}. For von Neumann algebras, part~(b) uses
only the upper bound of Sasyk and T\"ornquist; the new information is
in part~(a).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
   every node/.style={font=\small},
   tier/.style={draw,rounded corners,align=center,inner sep=6pt},
   >={Stealth}]
 \node[tier,fill=gray!10] (mid) {%
   \begin{tabular}{@{}>{\raggedright\arraybackslash}p{6.4cm}
                   @{\hspace{0.6cm}}>{\raggedright\arraybackslash}p{6.6cm}@{}}
   \multicolumn{2}{c}{\emph{complete for orbit equivalence relations
      (pairwise Borel bireducible)}}\\[5pt]
   \emph{this paper} & \emph{previously known}\\[3pt]
   isomorphism of separable $\mathrm{II}_1$ factors &
     isomorphism of separable $C^*$-algebras
     \cite{Sab16,EFPRTT13}\\[2pt]
   isomorphism of separable $\mathrm{II}_\infty$ factors &
     linear isometry of separable Banach spaces \cite{Mel07}\\[2pt]
   isomorphism of separable $\mathrm{III}_\lambda$ factors
     ($0\leq\lambda\leq1$) &
     isometry of Polish metric spaces \cite{CGK01}\\[2pt]
   the relation $E_{\UU(\HH)}$ of actions of\/ $\UU(\HH)$ &
     homeomorphism of compact metric spaces \cite{Zie16}
   \end{tabular}};
 \node[tier,above=1.0cm of mid] (top)
   {isomorphism of separable Banach spaces\\
    {\footnotesize a complete analytic equivalence relation
     \cite{FLR09}}};
 \node[tier,below=1.0cm of mid] (bot)
   {isomorphism of countable structures\\
    {\footnotesize (graphs, groups, linear orders, \dots)}};
 \draw[->] (bot) -- node[right] {$<_B$\ \ \cite{ST09}} (mid);
 \draw[->] (mid) -- node[right] {$<_B$\ \ \cite{FLR09,KL97}} (top);
\end{tikzpicture}
\caption{Classification problems of equal complexity. The relations in
the shaded box are pairwise Borel bireducible, each of them being
complete for orbit equivalence relations of Polish group actions; the
left column lists the main results of this paper.
The two arrows are strict: $E<_BF$ means that $E\leq_BF$ and
$F\not\leq_BE$.}
\label{fig:landscape}
\end{figure}

By Connes's theorem \cite{Con76} all amenable $\mathrm{II}_1$ factors
with separable predual are isomorphic, whereas isomorphism of
separable nuclear $C^*$-algebras is already complete \cite{Sab16}.
Part~(a) of Corollary~\ref{cor:G} says that, nevertheless,
classifying $\mathrm{II}_1$ factors is as hard as classifying all
separable $C^*$-algebras: there is a Borel map
assigning to every separable $C^*$-algebra $A$ a separable
$\mathrm{II}_1$ factor $M_A$ such that
\[
     A\cong B\quad\Longleftrightarrow\quad M_A\cong M_B
\]
for all separable $C^*$-algebras $A$ and $B$, and there is a Borel map
in the opposite direction with the same property. The map
$A\mapsto M_A$ is the composition of the reduction of\/ \cite{EFPRTT13} to a Polish group
action with the reductions of Corollary~\ref{cor:B} and
Theorem~\ref{thm:C}, and passes through the unitary group and
Hilbertian metric spaces. The same applies with separable Banach spaces up to
linear isometry, or Polish metric spaces up to isometry, in place of
$C^*$-algebras.

\subsection{Context}
Gao and Pestov \cite{GP03} proved that every abelian Polish group is a
quotient of a closed subgroup of\/ $\UU(\HH)$ (see also
\cite{Usp08}), and asked whether every separable metrizable group is a
topological factor-group of a subgroup of\/ $\UU(\HH)$. For Polish
groups the question is attributed to Kechris in
\cite[Question~34]{Pes07}; see also \cite{PU16}. Theorem~\ref{thm:A}
answers this question positively for Polish groups, with closed
subgroups and open homomorphisms. (A separable
metrizable group $G$ is a dense subgroup of a Polish group, namely its
completion for the two-sided uniformity \cite[Section~2]{PU16}.
Applying the theorem to the completion and restricting the
homomorphism to the preimage of $G$, we get a positive answer for $G$
as well, with a subgroup that need not be closed.)

The question whether $\UU(\HH)$ is orbit equivalence universal was
posed in the introduction of \cite{GP03}: is there an orbit
equivalence relation induced by a Polish group action which is not
Borel reducible to any orbit equivalence relation of an action of the
unitary group? Gao and Pestov observed there that a positive answer to
their question about factor-groups would settle this question, and
that is the route taken here; see also \cite[Question~9.3]{Sab16},
\cite[Section~4.1]{BCF23} and \cite[p.~1463]{LP18}.
Corollary~\ref{cor:B} shows that there is no such relation, that is,
that $\UU(\HH)$ is orbit equivalence universal. By
Gao's theorem quoted above, the isometry relation between Hilbertian
spaces is then complete for orbit equivalence relations as well.
Ding, Li and Peng \cite{DLP26} showed that a Polish group into which
not every Polish group embeds as a closed subgroup can induce a
complete orbit equivalence relation, answering a question of Sabok
\cite{BCF23}. Since there are Polish groups without nontrivial unitary
representations \cite{HC75}, not every Polish group embeds into
$\UU(\HH)$, so by Corollary~\ref{cor:B} the group $\UU(\HH)$ is
another example.

The isomorphism problem for separable von Neumann algebras was placed
in the framework of Borel reducibility by Sasyk and T\"ornquist
\cite{ST09} (see also \cite{ST09b}). Using Popa's rigidity theory \cite{Pop06a,Pop06b}, they
showed that isomorphism of countable structures is Borel reducible to
isomorphism of separable $\mathrm{II}_1$ factors, and that isomorphism
of factors of each of the types $\mathrm{II}_1$, $\mathrm{II}_\infty$
and $\mathrm{III}_\lambda$ is not classifiable by countable
structures (see also \cite{ST10} for Araki--Woods factors). Moroz and
T\"ornquist \cite{MT21} showed that these isomorphism relations are not
Borel. Theorem~\ref{thm:C} determines the exact complexity for
each of these types. T\"ornquist conjectured that their upper bound
\cite[Theorem~4.10]{TL12} is optimal: isomorphism of separably acting
factors, and already of\/ $\mathrm{II}_1$ factors, should be universal
for orbit equivalence relations of continuous actions of the unitary
group on Polish spaces \cite[Conjecture~4.11]{TL12}. Since continuous
actions on Polish spaces are Borel actions, and the upper bound is
witnessed by such an action, Theorem~\ref{thm:C} confirms this
conjecture.
For separable $C^*$-algebras the completeness theorem analogous to
Corollary~\ref{cor:D} is due to Sabok \cite{Sab16}; see
Section~\ref{sec:comparison}.

Conjugacy of measure preserving actions of a fixed countable group is
known to be complicated: for actions of $\ZZ$ it is not classifiable
by countable structures \cite{FW04} (see also \cite{KLP10} for
other groups) and not Borel \cite{FRW11}, and
for every nonamenable group, conjugacy, orbit equivalence and von
Neumann equivalence of free ergodic actions are not Borel \cite{GL26}.
Sabok conjectured that conjugacy of measure preserving transformations
is complete \cite[Conjecture~4.1]{BCF23}, whereas unitary equivalence
of unitary representations of a fixed countable group is Borel
\cite{HT12}. Theorem~\ref{thm:E} shows that conjugacy \emph{up to
automorphisms of the group} of pmp actions of the locally finite group
$S$ is Borel above $E_{\UU(\HH)}$, hence, by Corollary~\ref{cor:B},
complete (Corollary~\ref{cor:actions}). The twist by the uncountable
group $\Aut(S)=\Sym(\NN)$ cannot be removed by our method, which
therefore says nothing about Sabok's conjecture
(Remark~\ref{rem:noKoopman}).

Theorem~\ref{thm:F} applies W$^*$-superrigidity, from Popa's
deformation/rigidity theory \cite{Pop06c,Pop06a,Pop06b,Pop07}; the
first W$^*$-superrigid actions were found by Popa and Vaes
\cite{PV10}, see also \cite{Pet10}. W$^*$-superrigidity was later
established for Bernoulli actions of property~(T) groups
\cite{Ioa11}, for Gaussian actions of rigid groups \cite{Bou13}, for
all actions of certain amalgamated free products \cite{HPV13}, and
for coinduced actions \cite{Dri18}. Our group $S$ is locally finite,
so these results do not apply to its actions directly; this is why we
coinduce to $\Gamma$.

\subsection{Outline of the proof of Theorem~\ref{thm:A}}
Let $\Ury$ be the Urysohn space. By Uspenskij's theorem
\cite{Usp90}, every Polish group is isomorphic to a closed subgroup of
the isometry group $\Iso(\Ury)$. The preimage of a closed subgroup
under a continuous open surjection is a closed subgroup which maps
openly onto it. So the first assertion of Theorem~\ref{thm:A} reduces
to a single group (the second assertion then follows from a theorem
of Ding \cite{Din12}):
\begin{quote}
\emph{it suffices to find one closed subgroup of\/ $\UU(\HH)$ with a
continuous open homomorphism onto $\Iso(\Ury)$.}
\end{quote}
We find it as the symmetry group of a metric space $\Chat$ lying over
$\Ury$. More precisely, we construct a complete separable metric space
$(\Chat,\rho)$ and a \emph{nonexpansive} map $\chihat:\Chat\to\Ury$,
that is, a map which does not increase distances, with two properties.
\begin{enumerate}
\item[(U)] \emph{Isometries of\/ $\Chat$ act unitarily.} The metric
$\rho$ is the square of a Hilbert space distance. By a classical
theorem of Schoenberg there are then unit vectors $\xi_x$,
$x\in\Chat$, in a Hilbert space with
$\langle\xi_x,\xi_y\rangle=e^{-\rho(x,y)}$. Every isometry $h$ of
$\Chat$ defines a unitary operator $U_h$ by $U_h\xi_x=\xi_{hx}$, and
$h\mapsto U_h$ embeds $\Iso(\Chat)$ into a unitary group.
\item[(L)] \emph{Isometries of\/ $\Ury$ lift to $\Chat$.} For every
isometry $g$ of\/ $\Ury$ there is an isometry $h$ of $\Chat$ with
$\chihat\circ h=g\circ\chihat$; and if $g$ is close to the identity,
then $h$ can be chosen close to the identity.
\end{enumerate}
The group we are looking for is then the group $\Aut(\chihat)$ of all
pairs $(h,g)$ of isometries with $\chihat\circ h=g\circ\chihat$. By
(U) it embeds into a unitary group via $(h,g)\mapsto U_h$ (a lift $h$
determines $g$), and the image will be closed. By (L) the projection
$p:(h,g)\mapsto g$ maps it openly onto
$\Iso(\Ury)$. A Polish group $G$, viewed as a closed subgroup of\/
$\Iso(\Ury)$, is then the image of the closed subgroup $R=p^{-1}(G)$:
\[
\begin{array}{ccccc}
R=p^{-1}(G) & \subseteq & \Aut(\chihat) &
\xrightarrow[\text{closed embedding, by (U)}]{\ (h,g)\,\mapsto\,U_h\ }
& \UU(\HH)\\[4pt]
\Big\downarrow && \Big\downarrow\rlap{\ $\scriptstyle p$%
   \quad\text{\footnotesize open and onto, by (L)}} &&\\[4pt]
G & \subseteq & \Iso(\Ury) &&
\end{array}
\]

The space $\Chat$ is the completion of a \emph{weighted cube} $C$.
The points of $C$ are the finite subsets of a countable set $W$ of
\emph{walls}; each wall $w$ has a weight $r_w>0$; and the distance
between two points $s,t$ is the total weight of the walls that belong
to exactly one of them:
\[
   \rho(s,t)=\sum_{w\in s\sd t}r_w
      =\|1_s-1_t\|_{L^1}=\|1_s-1_t\|_{L^2}^2 .
\]
Here $s\sd t$ is the symmetric difference, and the norms are taken
with respect to the measure on $W$ in which the wall $w$ has mass
$r_w$. The last equality gives~(U); it is the familiar fact that wall
metrics are of negative type \cite[Proposition~1.1]{RS98}; see also \cite{CMV04,CDH10}. For (L), we use the effect of adding a wall $w$ to all points of a
finite set $A\subseteq C$, none of which contains $w$. The set $A$
moves to a parallel copy $\{a\cup\{w\}:a\in A\}$ of itself; every
point moves by exactly $r_w$; and for every point $x$ not containing
$w$ the distance from $x$ to the copy $a\cup\{w\}$ of $a$ is
$\rho(x,a)+r_w$, the largest value that the triangle inequality allows
(see Figure~\ref{fig:fresh} in Section~\ref{sec:coloring}). We color
the points of $C$ by points of the \emph{rational} Urysohn space
$\QU$, by a nonexpansive map $\chi:C\to\QU$, and we arrange that the
parallel copies carry all colors that are compatible with $\chi$
being nonexpansive: for every finite $A\subseteq C$, every rational
$r>0$, and every nonexpansive map $\psi:A\to\QU$ with
$d(\psi(a),\chi(a))\leq r$ on $A$, there is a wall $w$ of weight $r$,
belonging to no point of $A$, such that the copy $a\cup\{w\}$ of each
$a\in A$ has the color $\psi(a)$. Such a coloring $\chi$ is called
\emph{rich}. Rich colorings are constructed in
Section~\ref{sec:coloring} by a recursion.

In Section~\ref{sec:lifting} we show that for a rich coloring every
isometry $g$ of\/ $\QU$ lifts to an isometry of $C$, by a
back-and-forth argument that handles one wall at a time. The same
argument shows that if $g$ moves the colors of the points of a face of
the cube by at most a rational number $r>0$, then $g$ has a lift which
moves every point of this face by exactly $r$. Since every finite set of points lies in
a face, the map sending a lift to the isometry it lifts is
\emph{open}. We work with the countable spaces $C$ and $\QU$ at this
stage because both the construction of $\chi$ and the back-and-forth
are countable recursions. Section~\ref{sec:completion} passes to the
completions $\Chat$ and $\Ury$ by a Baire category argument which
uses the openness.
Section~\ref{sec:unitary} establishes~(U) and assembles the proofs of
Theorem~\ref{thm:A} and Corollary~\ref{cor:B}.

\subsection{Outline of the proof of Theorem~\ref{thm:C}}
The proof is a chain of Borel reductions, shown schematically below
together with Corollary~\ref{cor:B} (an arrow $E\to F$ means
$E\leq_BF$; the reductions through Gaussian tensor actions are carried
out on codes of Hilbertian spaces, in Section~\ref{sec:borel}):
\begin{center}
\begin{tikzpicture}[node distance=0.5cm and 1.4cm,
   box/.style={draw,rounded corners,align=center,inner sep=3.5pt,
               font=\footnotesize},
   >={Stealth}]
 \node[box] (G) {$E^G_X$};
 \node[box,right=of G] (U) {$E_{\UU(\HH)}$};
 \node[box,right=of U] (I) {isometry of\\Hilbertian spaces};
 \node[box,right=of I] (C) {Gaussian tensor\\
                            actions up to $\simAut$};
 \node[box,right=of C] (F) {isomorphism of\\$\mathrm{II}_1$ factors};
 \draw[->] (G) -- node[above,font=\scriptsize]{Cor.~\ref{cor:B}} (U);
 \draw[->] (U) -- node[above,font=\scriptsize]{\cite{Gao05}} (I);
 \draw[->] (I) -- node[above,font=\scriptsize]{Thm~\ref{thm:E}} (C);
 \draw[->] (C) -- node[above,font=\scriptsize,align=center]
      {Thm~\ref{thm:F}\\\S\ref{sec:borel}} (F);
 \draw[->] (F.south) -- node[right,font=\scriptsize]{\cite{ST09}}
      ++(0,-0.4) -| (U.south);
\end{tikzpicture}
\end{center}
The device behind~(U) above, Schoenberg's Gaussian kernel, is also the
starting point here; this time it is applied to the metric of a
Hilbertian space itself.

\emph{A cloud of unit vectors and its tensor product.} Let $X$ be a
Hilbertian space with metric $d$. By Schoenberg's theorem there are
unit vectors $\xi_x$, total in a real Hilbert space $\VV_X$, with
$\langle\xi_x,\xi_y\rangle=e^{-d(x,y)^2}$; but the Hilbert space
$\VV_X$ alone does not remember $X$, since an orthogonal operator does
not know which unit vectors belong to the cloud $\{\xi_x\}$. Fix a
dense sequence $x_1,x_2,\dots$ in $X$ in which every term is repeated
infinitely often, and let $\HH_X$ be the
closed span of the elementary tensors
$\xi_{q_1}\otimes\xi_{q_2}\otimes\cdots$ with $q_i=x_i$ for all but
finitely many $i$ (as the $\xi_x$ are total in $\VV_X$, this is von
Neumann's incomplete tensor product $\bigotimes_i(\VV_X,\xi_{x_i})$
\cite{vN39}). The group $S$ acts by permuting the tensor factors.
Isometric spaces give equivalent representations up to an automorphism
of $S$, by a back-and-forth matching of the two reference sequences.
Conversely, if $v$ involves only the first $m$ tensor factors and
$i,j>m$, then the transposition $\tau_{ij}=(i\;j)$ swaps two untouched
factors $\xi_{x_i},\xi_{x_j}$, and
\[
   \langle v,\tau_{ij}v\rangle
     =\langle\xi_{x_i},\xi_{x_j}\rangle^2\,\|v\|^2
     =e^{-2d(x_i,x_j)^2}\,\|v\|^2
\]
(Figure~\ref{fig:swap}); for arbitrary $v$ this holds up to $o(1)$ as
$\min(i,j)\to\infty$. Thus asymptotic coefficients of transpositions
encode the distances $d(x_i,x_j)$.

\emph{The Gaussian functor and the first chaos.} Theorem~\ref{thm:F}
needs a measure preserving action, and the Gaussian functor produces
one, $\Gau_X$, whose Koopman representation on mean-zero functions is
the sum of the symmetric tensor powers of $\HH_{X}\otimes\CC$, the
Wiener chaoses; for a unit vector $f$ in the $n$-th chaos the
coefficient $\langle f,\tau_{ij}f\rangle$ is
$e^{-2nd(x_i,x_j)^2}+o(1)$ as $\min(i,j)\to\infty$. \emph{A conjugacy
need not preserve the first chaos; but for every fixed mean-zero unit
vector $f$ the coefficient $\langle f,\tau_{ij}f\rangle$ is at most
$e^{-2d(x_i,x_j)^2}+o(1)$, with equality up to $o(1)$ on the first
chaos, and this extremal property is preserved by conjugacies.} Hence
a conjugacy twisted by
$\Ad(\theta)$, $\theta\in\Sym(\NN)$ (every automorphism of $S$ has this
form), satisfies
$e^{-2d(x_i,x_j)^2}-e^{-2d'(y_{\theta(i)},y_{\theta(j)})^2}\to0$ as
$\min(i,j)\to\infty$. Since $t\mapsto e^{-2t^2}$ is injective but flat
at infinity, $d(x_i,x_j)$ and $d'(y_{\theta(i)},y_{\theta(j)})$ are
asymptotically equal whenever one of them stays bounded. This suffices
to define an isometry of $X$ onto $X'$ by
$\lim_kx_{i_k}\mapsto\lim_ky_{\theta(i_k)}$, the limits being taken
along sequences of distinct indices. The argument applies verbatim to
the Gaussian action of $\HH_X\otimes\KK$ for any nonzero separable
real Hilbert space $\KK$, and $\Gau_X^{\otimes\ZZ}$ is
the case $\KK=\ell^2(\ZZ)$; this gives (iii)$\Rightarrow$(i) in
Theorem~\ref{thm:E}.

\emph{From actions to factors.} By Popa and Vaes, $\Ind(\alpha)$ is
W$^*$-superrigid, since $\PSL(n,\ZZ)$ has property (T) and acts freely
on $\Gamma/L$, hence by a generalized Bernoulli action. A twisted
conjugacy of\/ $\Ind(\alpha)$ and $\Ind(\beta)$ may be normalized to
preserve $\Sigma\times L$ and $S$; the $\zeta$-invariant functions are
then the functions of the coordinates indexed by the cosets $\sigma
L$, $\sigma\in\Sigma$, on which $S$ acts by $\alpha^{\otimes\ZZ}$. As
$\Sigma$ commutes with $L$, our argument does not separate these
coordinates, which is why Theorem~\ref{thm:F} recovers
$\alpha^{\otimes\ZZ}$ rather than $\alpha$. The theorem of Popa and
Vaes applies to isomorphisms onto amplifications as well, and since
$\Gamma$ has no nontrivial finite normal subgroups it shows that $M(\alpha)$ is
never isomorphic to a proper amplification of $M(\beta)$; tensoring
with $B(\ell^2(\NN))$ then gives the $\mathrm{II}_\infty$ case.
Finally, property~(T) of\/ $\PSL(n,\ZZ)$ makes the factors $M(\alpha)$
full, so that by a theorem of Houdayer, Marrakchi and Verraedt
$M(\alpha)$ can be recovered, up to stable isomorphism, from its
tensor product with a fixed amenable factor of type
$\mathrm{III}_\lambda$; this gives the type $\mathrm{III}$ cases.

\subsection{Cited results and organization}
Besides standard facts, the proof of Theorem~\ref{thm:A} and
Corollary~\ref{cor:B} rests on Uspenskij's theorem \cite{Usp90}, on
the density of\/ $\Iso(\QU)$ in $\Iso(\Ury)$ \cite{CV06}, on Mackey's
induced actions \cite[Theorem~2.3.5]{BK96}, and, for the last
assertion of Theorem~\ref{thm:A} only, on Ding's surjectively
universal Polish group \cite[Theorem~3.4]{Din12}. The proof of
Theorem~\ref{thm:C} rests on three published theorems: Gao's theorem
\cite[Theorem~4.3]{Gao05}, the source of the reduction; the
W$^*$-superrigidity theorem of Popa and Vaes
\cite[Theorem~6.7(1) and Lemma~6.5]{PV10}, the rigidity input of
Theorem~\ref{thm:F}; and the upper bound of Sasyk and T\"ornquist
\cite[Theorem~16(i)]{ST09}, see also \cite[Theorem~4.10]{TL12}. (Theorem and page
numbers for \cite{ST09,TL12,PV10} are those of the arXiv versions; for
\cite{PV10}, arXiv:0906.2765v2.) The $\mathrm{II}_\infty$ case of
Theorem~\ref{thm:C} uses the theorem of Popa and Vaes in its full
form, for isomorphisms onto amplifications, and the Borelness of the
set of\/ $\mathrm{II}_\infty$ factors. The type $\mathrm{III}_\lambda$
cases use in addition property~(T) of\/ $\PSL(n,\ZZ)$, the theorem of
Houdayer, Marrakchi and Verraedt \cite[Theorem~E]{HMV19}, a
theorem of Connes on the type of a tensor product
\cite[Corollaire~3.2.8]{Con73}, and the Borelness of the set of
factors of type $\mathrm{III}_\lambda$, which follows from a theorem
of Haagerup and Winsl\o w \cite[Theorem~4.9]{HW98}. Corollary~\ref{cor:G} combines
Corollary~\ref{cor:D} with the published results quoted in
Section~\ref{sec:comparison}. In Theorem~\ref{thm:F}, the groups
$\PSL(n,\ZZ)*_\Sigma(\Sigma\times\Lambda)$ and their coinduced actions
are those of Popa and Vaes \cite[Examples~6.8 and~6.9]{PV10}; what we
add is the choice $\Lambda=L=S\times\langle\zeta\rangle$ with $\zeta$
acting trivially, the extension of\/ $\Aut(S)$ to $\Gamma$, and the
recovery of the diagonal power $\alpha^{\otimes\ZZ}$ of the base
action from a conjugacy twisted by an arbitrary automorphism of\/
$\Gamma$. The Borel coding of Section~\ref{sec:borel} uses standard
techniques.

The paper is organized as follows. Section~\ref{sec:prelim} collects
the preliminaries common to both parts.
Sections~\ref{sec:coloring}--\ref{sec:unitary} prove
Theorem~\ref{thm:A} and Corollary~\ref{cor:B}: the rich coloring is
constructed in Section~\ref{sec:coloring}, isometries are lifted in
Sections~\ref{sec:lifting} and~\ref{sec:completion}, and the unitary
representation and the conclusion are in Section~\ref{sec:unitary}.
Sections~\ref{sec:prelim2}--\ref{sec:proofs} prove Theorem~\ref{thm:C}
and Corollary~\ref{cor:D}: after further preliminaries in
Section~\ref{sec:prelim2}, Theorem~\ref{thm:E} is proved in
Section~\ref{sec:E} and Theorem~\ref{thm:F} in Section~\ref{sec:F},
together with its complements on amplifications
(Proposition~\ref{prop:amp}) and on tensor products with amenable
factors (Proposition~\ref{prop:amenable});
Section~\ref{sec:borel} contains the Borel coding, and
Section~\ref{sec:proofs} the proofs of the main results and some
further consequences. The two parts can be read independently; they
meet only in Corollary~\ref{cor:D} and its consequences.

\section{Preliminaries}\label{sec:prelim}

This section fixes notation and collects the standard facts that are
used in both parts of the paper. Throughout, $\NN=\{1,2,\dots\}$ and
$\Qp$ is the set of positive rational numbers. Hilbert spaces are real
or complex; real inner products are bilinear, complex ones linear in
the second variable, and $\ii=\sqrt{-1}$. For a real Hilbert space
$\VV$ we write $\VV_\CC$ for its complexification and $O_\CC$ for the
unitary extension of an orthogonal operator $O$. The letter $\HH$
always denotes the separable infinite-dimensional complex Hilbert
space fixed in the introduction. A map $f$ between metric spaces is
\emph{nonexpansive} if $d(f(x),f(y))\leq d(x,y)$ for all $x,y$. An
\emph{isometry} of a metric space $X$ is a distance-preserving
bijection of $X$ onto itself, and two metric spaces are
\emph{isometric} if there is a distance-preserving bijection of one
onto the other.

\subsection{Orbit equivalence relations}\label{sec:oer}
Borel reductions, the relations $\leq_B$ and $\sim_B$, the orbit
equivalence relation $E^G_X$ of a Borel action, and the relation
$E_G$ of a universal Borel action of a Polish group $G$ were defined
in the introduction. We use two theorems from the monograph of Becker
and Kechris.

\begin{fact}[{\cite{BK96}}]\label{fact:bk}
Let $G$ be a Polish group.
\begin{enumerate}
\item[(a)] \textup{(\cite[Theorem~2.6.1]{BK96})} There is a Borel
action of\/ $G$ on a standard Borel space $Y$ such that
$E^G_X\leq_BE^G_Y$ for every Borel action of\/ $G$ on a standard Borel
space $X$.
\item[(b)] \textup{(Mackey; \cite[Theorem~2.3.5]{BK96}, see also
\cite[Section~3.5]{Gao09})} Let $R$ be a closed subgroup of\/ $G$,
and let $R$ act in a Borel way on a standard Borel space $X$. Then
there are a Borel action of\/ $G$ on a standard Borel space $Y$ and a
Borel injection $i:X\to Y$ such that
\[
    x\mathrel{E^R_X}x'\quad\Longleftrightarrow\quad
    i(x)\mathrel{E^G_Y}i(x')\qquad(x,x'\in X).
\]
\end{enumerate}
\end{fact}

In (b) one takes for $Y$ the quotient of $G\times X$ by the action
$\gamma\cdot(k,x)=(k\gamma^{-1},\gamma\cdot x)$ of $R$, on which $G$
acts by left translation of the first coordinate, and lets $i(x)$ be
the class of $(1,x)$; that this quotient is a standard Borel space is
part of the theorem. Applying (b) to a universal action of $R$, and
then (a), we see that $E_R\leq_BE_G$ whenever $R$ is isomorphic to a
closed subgroup of $G$.

\subsection{Polish groups}
A \emph{Polish group} is a topological group whose topology is
separable and completely metrizable. We call a map $j:H\to G$ between
topological groups a \emph{topological embedding} if it is an
injective homomorphism and a homeomorphism onto its image $j(H)$,
where $j(H)$ carries the subspace topology.

\begin{fact}\label{fact:polish}
Let $G$ be a Polish group.
\begin{enumerate}
\item[(a)] A subgroup of\/ $G$ which is Polish in the subspace
topology is closed in $G$. In particular, the image of a topological
embedding of a Polish group into $G$ is closed.
\item[(b)] If $N$ is a closed normal subgroup of\/ $G$, then $G/N$ is
a Polish group \cite[Proposition~1.2.3]{BK96}.
\end{enumerate}
\end{fact}

Part (a) is a Baire category argument: a Polish subgroup $H$ is a
dense $G_\delta$ subset of its closure $\cl H$
\cite[Theorem~3.11]{Kec95}, and so is every coset $gH$ with
$g\in\cl H$; two dense $G_\delta$ subsets of the Polish space
$\cl H$ intersect, so $gH=H$. Recall also that the quotient map
$G\to G/N$ is open.

\subsection{Isometry groups}
For a metric space $(X,d)$ we write $\Iso(X)$ for the group of its
isometries, with the topology of pointwise convergence: $h_j\to h$
means $d(h_jx,hx)\to0$ for every $x\in X$. The sets
\[
          \{h\in\Iso(X): d(hx,x)<\varepsilon\text{ for all }x\in A\},
          \qquad A\subseteq X\text{ finite},\ \varepsilon>0,
\]
form a neighborhood basis of the identity, and $\Iso(X)$ is a
topological group.

\begin{fact}\label{fact:iso}
Let $X$ be a complete separable metric space.
\begin{enumerate}
\item[(a)] $\Iso(X)$ is a Polish group \cite[Section~9.B]{Kec95}.
\item[(b)] Let $Y\subseteq X$ be dense. Every isometry of\/ $Y$
extends uniquely to an isometry of $X$. This identifies $\Iso(Y)$ with
a subgroup of\/ $\Iso(X)$, and the subspace topology on $\Iso(Y)$ is
the topology of pointwise convergence on $Y$.
\end{enumerate}
\end{fact}

For (b), an isometry of $Y$ and its inverse extend to nonexpansive
maps of $X$ which are inverse to each other. For isometries $h_j,h$ of
$X$ and points $x\in X$, $y\in Y$ we have
\begin{equation}\label{eq:dense-convergence}
            d(h_jx,hx)\leq 2d(x,y)+d(h_jy,hy),
\end{equation}
so pointwise convergence on the dense set $Y$ implies pointwise
convergence on $X$. Part (b) will be applied to the two countable
spaces of the construction in
Sections~\ref{sec:coloring}--\ref{sec:unitary} and their completions.

\subsection{The Urysohn space}
The \emph{rational Urysohn space} $\QU$ is a nonempty countable metric
space with rational distances which has the following \emph{extension
property}.
\begin{quote}
Let $M\subseteq\QU$ be finite and let $\phi:M\to\Qp$ satisfy
\begin{equation}\label{eq:katetov}
      |\phi(m)-\phi(m')|\leq d(m,m')\leq\phi(m)+\phi(m')
      \qquad(m,m'\in M).
\end{equation}
Then there is a point $c\in\QU$ with $d(c,m)=\phi(m)$ for all
$m\in M$.
\end{quote}
The inequalities~\eqref{eq:katetov} say exactly that $M$ together with
one new point at distance $\phi(m)$ from each $m\in M$ is again a
metric space. Thus every way of adding one point to a finite subset of
$\QU$, with positive rational distances, is realized inside $\QU$.
Such a space exists and is unique up to isometry, and its completion
is the \emph{Urysohn space} $\Ury$ \cite{Ury27}; see also
\cite{CV06}. By
Fact~\ref{fact:iso}(b) we regard $\Iso(\QU)$ as a subgroup of\/
$\Iso(\Ury)$. Its topology is that of pointwise convergence with
respect to the metric of\/ $\QU$; the space $\QU$ is never treated as
a discrete set.

We shall use the extension property once, in
Lemma~\ref{lem:one-point}, and the following two theorems. The first
is the reason why it is enough to lift isometries of\/ $\QU$
(Section~\ref{sec:completion}), and the second is the reduction to
$\Iso(\Ury)$ explained in the introduction.

\begin{fact}\label{fact:urysohn}\leavevmode
\begin{enumerate}
\item[(a)] $\Iso(\QU)$ is dense in $\Iso(\Ury)$ \cite{CV06}.
\item[(b)] \textup{(Uspenskij \cite{Usp90})} Every Polish group is
isomorphic, as a topological group, to a subgroup of\/ $\Iso(\Ury)$.
This subgroup is closed by Fact~\ref{fact:polish}(a).
\end{enumerate}
\end{fact}

\subsection{Positive definite kernels}\label{sec:kernels}
A symmetric kernel $k:P\times P\to\RR$ on a set $P$ is \emph{positive
definite} when the inequality $\sum_{a,b\le N}c_ac_b\,k(p_a,p_b)\geq0$
holds for all $N$, all $p_1,\dots,p_N\in P$ and all $c\in\RR^N$. Both
parts of the paper turn metric data into Hilbert space data by means
of the following two classical facts.

\begin{fact}\label{fact:kernel}\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Kolmogorov; see \cite[Theorem~C.1.4]{BHV08}.)} If
$k$ is a positive definite kernel on $P$, there are a real Hilbert
space $\VV$ and a map $\xi:P\to\VV$, $p\mapsto\xi_p$, with
$\langle\xi_p,\xi_q\rangle=k(p,q)$ and total range. If\/
$(\VV',\xi')$ is the same for a kernel $k'$ on $P'$ and $\Phi:P\to P'$
is a bijection with $k'(\Phi p,\Phi q)=k(p,q)$, there is a unique
orthogonal operator $U:\VV\to\VV'$ with $U\xi_p=\xi'_{\Phi(p)}$ for all
$p\in P$.
\item[(b)] \textup{(Schoenberg \cite[Theorem~1]{Sch38}.)} If\/ $(P,d)$
is a metric space which embeds isometrically into a real Hilbert
space, then $e^{-d^2}$ is a positive definite kernel on $P$.
\end{enumerate}
\end{fact}

We call $(\VV,\xi)$ the \emph{Hilbert space of the kernel} $k$; by
(a) it is unique up to a unique orthogonal operator. The canonical map
of a kernel is always denoted by $\xi$. When $k=e^{-d^2}$ as in (b),
the $\xi_p$ are unit vectors and
\begin{equation}\label{eq:kernel-distance}
   \|\xi_p-\xi_q\|^2=2\bigl(1-e^{-d(p,q)^2}\bigr)\leq2\,d(p,q)^2 ,
\end{equation}
so $p\mapsto\xi_p$ is continuous, and $\VV$ is separable if $P$ is.

\section{A rich coloring of the weighted cube}\label{sec:coloring}

Sections~\ref{sec:coloring}--\ref{sec:unitary} are devoted to the
proof of Theorem~\ref{thm:A}. The present section constructs the two
countable objects on which the proof rests: the weighted cube $C$, and
a coloring $\chi:C\to\QU$ which is \emph{rich}
(Definition~\ref{def:rich}). Richness is the only property of $\chi$
that Section~\ref{sec:lifting} uses to lift isometries.

\subsection{The weighted cube}
Let $W=\Qp\times\NN$. We call the elements of $W$ \emph{walls}, and
the \emph{weight} of the wall $w=(q,n)$ is $r_w=q$. All that matters
is that $W$ is countable and that every positive rational number is
the weight of infinitely many walls. Let
\[
     C=\{s\subseteq W: s\text{ finite}\},\qquad
     \wt(b)=\sum_{w\in b}r_w\quad(b\subseteq W),\qquad
     \rho(s,t)=\wt(s\sd t),
\]
where $s\sd t$ denotes the symmetric difference. Thus $\rho(s,t)$ is
the total weight of the walls that belong to exactly one of $s$
and~$t$; we say that these walls \emph{separate} $s$ from $t$. Since
$s\sd u\subseteq(s\sd t)\cup(t\sd u)$ and all weights are positive,
$\rho$ is a metric on $C$, with rational values. One should think of
$C$ as the set of vertices of an infinite-dimensional cube, of the
sets $s$ as $0$--$1$ vectors with finitely many ones, and of $\rho$ as
a weighted Hamming distance. We call $(C,\rho)$ the \emph{weighted
cube}.

For a wall $w$ we abbreviate $s\sd w=s\sd\{w\}$ and
$A\sd w=\{a\sd w:a\in A\}$. Passing from $s$ to $s\sd w$ means
crossing the wall $w$. The map $s\mapsto s\sd w$ is an isometry of
$C$ which moves every point by exactly $r_w$. The whole construction
rests on the following observation about crossing a wall which
belongs to neither of two given points.
\begin{equation}\label{eq:fresh}
   \text{If }w\notin x\text{ and }w\notin y,\text{ then}\quad
   \rho(x,\,y\sd w)=\rho(x,y)+r_w .
\end{equation}
Indeed, the walls separating $x$ from $y\sd w=y\cup\{w\}$ are those
separating $x$ from $y$, and $w$. Hence, if $w$ belongs to no point of
a finite set $A\subseteq C$, then $A\sd w$ is a copy of $A$, which we
call a \emph{parallel copy}. Every point of $A$ has moved by exactly
$r_w$, and for every point $x$ not containing $w$ the distance
$\rho(x,a\sd w)=\rho(x,a)+r_w$ is the largest that the triangle
inequality allows; see Figure~\ref{fig:fresh}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\small}]
  \fill[gray!12] (0,0) -- (7,0) -- (8.2,1.3) -- (1.2,1.3) -- cycle;
  \fill[gray!12] (0,2.4) -- (7,2.4) -- (8.2,3.7) -- (1.2,3.7) -- cycle;
  \node[anchor=west] at (8.3,0.65) {points not containing $w$};
  \node[anchor=west] at (8.3,3.05) {points containing $w$};
  \coordinate (x) at (1.6,0.55);
  \coordinate (a) at (4.2,0.4);
  \coordinate (b) at (6.3,0.95);
  \coordinate (a1) at (4.2,2.8);
  \coordinate (b1) at (6.3,3.35);
  \draw (a) -- (b);
  \draw (a1) -- (b1);
  \draw (a) -- node[right] {$r_w$} (a1);
  \draw (b) -- node[right] {$r_w$} (b1);
  \draw (x) -- node[below] {$\rho(x,a)$} (a);
  \draw[dashed] (x) -- node[above left] {$\rho(x,a)+r_w$} (a1);
  \foreach \p in {x,a,b,a1,b1} \fill (\p) circle (1.6pt);
  \node[below left] at (x) {$x$};
  \node[below] at (a) {$a$};
  \node[below right] at (b) {$b$};
  \node[above] at (a1) {$a\sd w$};
  \node[above right] at (b1) {$b\sd w$};
\end{tikzpicture}
\caption{Crossing a wall $w$ that belongs to none of the points
$x,a,b$. The set $A=\{a,b\}$ moves to its parallel copy $A\sd w$:
distances inside $A$ are unchanged, each point moves by $r_w$, and the
distance from $x$ to $a\sd w$ is $\rho(x,a)+r_w$.}
\label{fig:fresh}
\end{figure}

\subsection{Colorings}
A \emph{coloring} is a nonexpansive map $\chi:C\to\QU$; we think of
$\chi(s)$ as the color of the point $s$. (Being nonexpansive, a
coloring will extend to the completion of $C$ in
Section~\ref{sec:completion}.) Suppose $\chi$ is a coloring,
$A\subseteq C$ is finite, and $w$ is a wall which belongs to no point
of $A$. Consider the colors that $\chi$ puts on the parallel copy
$A\sd w$, that is, the map $\psi:A\to\QU$, $\psi(a)=\chi(a\sd w)$. Two
things can be said about $\psi$ in advance. It is nonexpansive,
because $a\mapsto a\sd w$ is an isometry. And it is close to $\chi$:
$d(\psi(a),\chi(a))\leq\rho(a\sd w,a)=r_w$. A coloring is rich if
nothing else can be said.

\begin{definition}\label{def:rich}
A coloring $\chi:C\to\QU$ is \emph{rich} if the following holds. Let
$A\subseteq C$ be finite, let $r\in\Qp$, and let $\psi:A\to\QU$ be a
nonexpansive map with
\[
                d(\psi(a),\chi(a))\leq r\qquad(a\in A).
\]
Then there is a wall $w$ of weight $r_w=r$, belonging to no point of
$A$, such that
\[
                \chi(a\sd w)=\psi(a)\qquad(a\in A).
\]
\end{definition}

For example, take $A=\{\varnothing\}$. Richness then says that every
point $c\in\QU$ with $d(c,\chi(\varnothing))\leq r$ is the color of a
one-element set $\{w\}$ with $r_w=r$: at distance $r$ from the point
$\varnothing$ we see all the colors that lie within $r$ of its own
color. Richness will be applied in Section~\ref{sec:lifting} in the
following way: when a partially defined lift of an isometry $g$ of\/
$\QU$ has to be extended across a wall, $\psi$ will describe the
colors that $g$ dictates on the new points, and the wall $w$ provided
by richness tells us where to send them.

Rich colorings exist because a wall $w$ that has not been used before
puts the copy $A\sd w$ as far as possible from everything already
colored. By~\eqref{eq:fresh}, a point $x$ colored earlier is at
distance $\rho(x,a)+r$ from $a\sd w$, and the two conditions on $\psi$
already give
\[
   d(\chi(x),\psi(a))\leq d(\chi(x),\chi(a))+d(\chi(a),\psi(a))
   \leq\rho(x,a)+r .
\]
So the old colors impose no constraint on the new ones beyond the two
conditions of the definition, and a recursion can take care of each
triple $(A,r,\psi)$ by a wall of its own. Besides this, the recursion
must give a color to every point of $C$. This requires the following
lemma, which is the only place where the extension property of\/ $\QU$
is used.

\begin{lemma}[One-point extension]\label{lem:one-point}
Let $A\subseteq C$ be finite, let $\chi_0:A\to\QU$ be nonexpansive,
and let $z\in C\setminus A$. Then $\chi_0$ extends to a nonexpansive
map $A\cup\{z\}\to\QU$.
\end{lemma}
\begin{proof}
We need a point $c\in\QU$ with $d(c,\chi_0(x))\leq\rho(z,x)$ for all
$x\in A$. If $A$ is empty, any point will do. Otherwise let
$M=\chi_0(A)$ and put
\[
       \phi(m)=\min_{x\in A}\bigl(\rho(z,x)+d(\chi_0(x),m)\bigr)
       \qquad(m\in M).
\]
This is the length of a shortest route from $z$ to $m$ which first
travels inside $C$ to a point $x\in A$, then jumps to its color, and
then travels inside $\QU$. The values $\phi(m)$ are rational, and
positive because $z\notin A$. We verify~\eqref{eq:katetov}. Each
function $m\mapsto\rho(z,x)+d(\chi_0(x),m)$ is nonexpansive, hence so
is their minimum $\phi$, which gives
$|\phi(m)-\phi(m')|\leq d(m,m')$. If $x$ and $y$ realize the minima
defining $\phi(m)$ and $\phi(m')$, then
\begin{align*}
 \phi(m)+\phi(m')&\geq d(m,\chi_0(x))+\rho(x,y)+d(\chi_0(y),m')\\
           &\geq d(m,\chi_0(x))+d(\chi_0(x),\chi_0(y))+d(\chi_0(y),m')
            \geq d(m,m'),
\end{align*}
where we used the triangle inequality in $C$, then that $\chi_0$ is
nonexpansive, then the triangle inequality in $\QU$. By the extension
property there is a point $c\in\QU$ with $d(c,m)=\phi(m)$ for all
$m\in M$. For $x\in A$ we get
$d(c,\chi_0(x))=\phi(\chi_0(x))\leq\rho(z,x)$, as required.
\end{proof}

The next proposition also records that rich colorings are surjective.
This makes the image of the extended coloring dense
(Section~\ref{sec:completion}), so that a lift determines the isometry
which it lifts (Corollary~\ref{cor:closed}).

\begin{proposition}\label{prop:rich}
There is a rich coloring $\chi:C\to\QU$. Every rich coloring is
surjective.
\end{proposition}
\begin{proof}
\emph{Existence.} Call a triple $(A,r,\psi)$ a \emph{request} if
$A\subseteq C$ is finite, $r\in\Qp$, and $\psi$ is any map from $A$ to
$\QU$. There are countably many requests; enumerate them as
$(A_k,r_k,\psi_k)$, $k\geq0$. We list all maps $\psi$, and not only
those allowed by Definition~\ref{def:rich}, because that definition
refers to the coloring, which is not yet built. We construct finite
sets $\varnothing=C_0\subseteq C_1\subseteq\cdots\subseteq C$ and
nonexpansive maps $\chi_k:C_k\to\QU$, each extending the previous one.
At stage $k$ we first color the points of $A_k$, so that the $k$-th
request can be tested against the definition, and then, if it passes
the test, we fulfill it on a parallel copy of $A_k$.
\begin{enumerate}
\item Using Lemma~\ref{lem:one-point} finitely many times, extend
$\chi_k$ to a nonexpansive map $\chi_k'$ on $C_k'=C_k\cup A_k$.
\item Suppose that $\psi_k$ is nonexpansive and that
$d(\psi_k(a),\chi_k'(a))\leq r_k$ for all $a\in A_k$. Choose a wall
$w$ of weight $r_k$ which belongs to no point of $C_k'$; this is
possible because $C_k'$ is a finite set of finite sets, and infinitely
many walls have weight $r_k$. Let $C_{k+1}=C_k'\cup(A_k\sd w)$ and let
$\chi_{k+1}$ extend $\chi_k'$ by
\[
            \chi_{k+1}(a\sd w)=\psi_k(a)\qquad(a\in A_k).
\]
If the supposition fails, let $C_{k+1}=C_k'$ and
$\chi_{k+1}=\chi_k'$.
\end{enumerate}
In step~(2) the points $a\sd w$, $a\in A_k$, are pairwise distinct,
and they do not lie in $C_k'$, since they contain $w$. So
$\chi_{k+1}$ is well defined, and we must check that it is
nonexpansive. For two new points,
$d(\psi_k(a),\psi_k(b))\leq\rho(a,b)=\rho(a\sd w,b\sd w)$. For an old
point $x\in C_k'$ and a new point $a\sd w$ we have, by the assumption
on $\psi_k$ and by~\eqref{eq:fresh},
\[
   d(\chi_k'(x),\psi_k(a))\leq
   d(\chi_k'(x),\chi_k'(a))+d(\chi_k'(a),\psi_k(a))
       \leq\rho(x,a)+r_k=\rho(x,a\sd w).
\]

Let $\chi$ be the union of the maps $\chi_k$. It is defined on all of
$C$, because every point $z\in C$ belongs to some $A_k$ (there are
requests with $A_k=\{z\}$) and $A_k\subseteq C_{k+1}$. It is
nonexpansive, because any two points of $C$ lie in a common $C_k$. To
see that $\chi$ is rich, let $(A,r,\psi)$ be as in
Definition~\ref{def:rich}. It is the request with some number $k$. At
stage $k$ we have $A\subseteq C_k'$ and $\chi_k'=\chi$ on $A$, so the
supposition of step~(2) holds, and the wall $w$ chosen there is as
required.

\emph{Surjectivity.} Let $\chi$ be rich and $c\in\QU$. Apply richness
to the one-point set $A=\{\varnothing\}$, the map
$\psi(\varnothing)=c$, and a positive rational
$r\geq d(c,\chi(\varnothing))$. We get a wall $w$ with
$\chi(\{w\})=c$.
\end{proof}

\section{Lifting isometries to the cube}\label{sec:lifting}

For the rest of Sections~\ref{sec:lifting}--\ref{sec:unitary} we fix a
rich coloring $\chi:C\to\QU$. Its symmetries are the pairs
\[
   \Aut(\chi)=\{(h,g)\in\Iso(C)\times\Iso(\QU):\
                \chi\circ h=g\circ\chi\}.
\]
If $(h,g)\in\Aut(\chi)$, we say that $h$ is a \emph{lift} of $g$:
$h$ permutes the points of the cube, and their colors change
according to $g$. The set $\Aut(\chi)$ is a subgroup of
$\Iso(C)\times\Iso(\QU)$, because $\chi\circ h=g\circ\chi$ and
$\chi\circ h'=g'\circ\chi$ imply $\chi\circ hh'=gg'\circ\chi$ and
$\chi\circ h^{-1}=g^{-1}\circ\chi$. We give it the subspace topology.
The projection
\[
        p_0:\Aut(\chi)\to\Iso(\QU),\qquad p_0(h,g)=g,
\]
is then a continuous homomorphism. The goal of this section is to
prove that $p_0$ is onto and open
(Corollary~\ref{cor:rational-open}). Onto means that every isometry
of\/ $\QU$ has a lift. Since $p_0$ is a homomorphism, open means that
isometries sufficiently close to the identity have lifts in any
prescribed neighborhood of the identity.

\subsection{Faces and cube maps}
A lift will be constructed in countably many steps, one wall at a
time. It cannot be constructed one point at a time, because an
isometry between two finite subsets of $C$ need not extend to an
isometry of $C$. For instance, if $r_w=2$ and $r_{w_1}=r_{w_2}=1$,
then the map $\varnothing\mapsto\varnothing$,
$\{w\}\mapsto\{w_1,w_2\}$ preserves the distance, but no isometry of
$C$ extends it: the point $\{w_1\}$ lies at distance $1$ from both
$\varnothing$ and $\{w_1,w_2\}$, whereas no point lies at distance $1$
from both $\varnothing$ and $\{w\}$. The isometries of $C$ that we
shall use are the following ones. Let $t,t'\in C$, and let $\sigma$
be a permutation of $W$ which preserves weights, that is,
$r_{\sigma(w)}=r_w$ for all $w$. Then
\begin{equation}\label{eq:global-cube-map}
            h(s)=t'\sd\sigma(s\sd t)\qquad(s\in C)
\end{equation}
is an isometry of $C$; here and below, $\sigma(b)$ denotes the image
of the set $b$ under $\sigma$. The map $h$ sends $t$ to $t'$, and if
$s$ is reached from $t$ by crossing certain walls, then $h(s)$ is
reached from $t'$ by crossing their $\sigma$-images. All our lifts
will be of this form; in fact $C$ has no other isometries
(Remark~\ref{rem:concrete}). Their finite approximations are defined
on \emph{faces}, and richness will supply, for each wall $v$, a
partner $\sigma(v)$ of the same weight for which the colors match.

For $t\in C$ and a finite set of walls $D\subseteq W$, the
\emph{face} through $t$ with directions $D$ is
\[
            F(t,D)=\{t\sd b: b\subseteq D\}.
\]
It consists of the $2^n$ points that can be reached from $t$ by
crossing walls in $D$, where $n$ is the number of elements of $D$.
Let $F(t,D)$ and $F(t',D')$ be faces and let $\sigma:D\to D'$ be a
weight-preserving bijection. The \emph{cube map} $f=[t,t',\sigma]$ is
the bijection
\[
     f:F(t,D)\to F(t',D'),\qquad f(t\sd b)=t'\sd\sigma(b)
     \quad(b\subseteq D).
\]
A cube map preserves distances:
\[
  \rho\bigl(t'\sd\sigma(b_1),t'\sd\sigma(b_2)\bigr)
  =\wt\bigl(\sigma(b_1\sd b_2)\bigr)=\wt(b_1\sd b_2)
  =\rho(t\sd b_1,t\sd b_2).
\]
Its inverse is the cube map $[t',t,\sigma^{-1}]$. The same
computation shows that~\eqref{eq:global-cube-map} is an isometry of
$C$, with inverse $s\mapsto t\sd\sigma^{-1}(s\sd t')$.

The next lemma extends a cube map
which is compatible with the coloring across one more wall; see
Figure~\ref{fig:one-wall}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\small}]
  \coordinate (e) at (0,0);
  \coordinate (e2) at (2.6,0);
  \coordinate (ev) at (0,1.9);
  \coordinate (e2v) at (2.6,1.9);
  \coordinate (f) at (6.4,0);
  \coordinate (f2) at (9,0);
  \coordinate (fw) at (6.4,1.9);
  \coordinate (f2w) at (9,1.9);
  \draw (e) -- (e2);
  \draw (ev) -- (e2v);
  \draw (e) -- node[left] {$r_v$} (ev);
  \draw (e2) -- (e2v);
  \draw (f) -- (f2);
  \draw (fw) -- (f2w);
  \draw (f) -- (fw);
  \draw (f2) -- node[right] {$r_w=r_v$} (f2w);
  \foreach \p in {e,e2,ev,e2v,f,f2,fw,f2w} \fill (\p) circle (1.6pt);
  \node[below] at (e) {$e$};
  \node[above] at (ev) {$e\sd v$};
  \node[below] at (f) {$f(e)$};
  \node[above] at (fw) {$f(e)\sd w$};
  \node[below] at (1.7,0) {$F$};
  \node[above] at (1.7,1.9) {$F\sd v$};
  \node[below] at (8.1,0) {$F'$};
  \node[above] at (8.1,1.9) {$F'\sd w$};
  \draw[->,shorten >=8pt,shorten <=8pt] (e2) -- node[below] {$f$} (f);
  \draw[->,dashed,shorten >=8pt,shorten <=8pt] (e2v) --
        node[above] {$f^+$} (fw);
\end{tikzpicture}
\caption{Lemma~\ref{lem:one-wall}. The cube map $f:F\to F'$ is
extended to $F\sd v$ by sending $e\sd v$ to $f(e)\sd w$. Richness
provides a wall $w$ for which $f(e)\sd w$ has the color
$g\chi(e\sd v)$.}
\label{fig:one-wall}
\end{figure}

\begin{lemma}[Adding one wall]\label{lem:one-wall}
Let $g\in\Iso(\QU)$, and let $f=[t,t',\sigma]:F(t,D)\to F(t',D')$ be a
cube map with $\chi\circ f=g\circ\chi$ on $F(t,D)$. Let $v$ be a wall
not in $D$. Then there is a wall $w$ not in $D'$, with $r_w=r_v$, such
that the cube map
\[
   f^+=[t,t',\sigma\cup\{(v,w)\}]:F(t,D\cup\{v\})\to F(t',D'\cup\{w\}),
\]
which extends $f$, satisfies $\chi\circ f^+=g\circ\chi$ on
$F(t,D\cup\{v\})$.
\end{lemma}
\begin{proof}
Write $F=F(t,D)$ and $F'=F(t',D')$. The larger face
$F(t,D\cup\{v\})$ consists of $F$ and its translate $F\sd v$. For
any wall $w\notin D'$ of weight $r_v$, the map $f^+$ agrees with $f$
on $F$ and sends $e\sd v$ to $f(e)\sd w$. So we need such a wall $w$
with
\begin{equation}\label{eq:one-wall-goal}
       \chi(f(e)\sd w)=g\chi(e\sd v)\qquad(e\in F).
\end{equation}
The right-hand side is the color that $g$ dictates for the point
$f(e)\sd w$. Accordingly, define $\psi:F'\to\QU$ by
\[
            \psi(f(e))=g\chi(e\sd v)\qquad(e\in F).
\]
This map is nonexpansive, being the composition of the isometry
$f^{-1}$, the isometry $e\mapsto e\sd v$, the nonexpansive map $\chi$,
and the isometry $g$. Moreover, since $\chi(f(e))=g\chi(e)$,
\[
  d\bigl(\psi(f(e)),\chi(f(e))\bigr)
  =d\bigl(g\chi(e\sd v),g\chi(e)\bigr)
  =d\bigl(\chi(e\sd v),\chi(e)\bigr)\leq\rho(e\sd v,e)=r_v .
\]
So richness applies to $A=F'$, $r=r_v$ and $\psi$. It gives a wall $w$
of weight $r_v$, belonging to no point of $F'$, with
$\chi(e'\sd w)=\psi(e')$ for all $e'\in F'$; this
is~\eqref{eq:one-wall-goal}. Finally $w\notin D'$, because every wall
in $D'$ belongs to some point of $F'$: a wall $w'\in D'$ belongs
either to $t'$ or to $t'\sd w'$.
\end{proof}

The lifting theorem has two parts. Part~(a) is the extension property
obtained by iterating the lemma. Part~(b) is the quantitative
statement behind openness: if $g$ moves the colors of a face by at
most $r$, then some lift of $g$ moves the face itself by exactly $r$.

\begin{theorem}[Lifting]\label{thm:lifting}
Let $g\in\Iso(\QU)$.
\begin{enumerate}
\item[(a)] Every cube map $f:F\to F'$ with $\chi\circ f=g\circ\chi$ on
$F$ extends to a lift of $g$.
\item[(b)] Let $F$ be a face and let $r\in\Qp$ be such that
$d(g\chi(e),\chi(e))\leq r$ for all $e\in F$. Then $g$ has a lift $h$
with $\rho(he,e)=r$ for all $e\in F$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $f=[t,t',\sigma_0]$ with $\sigma_0:D_0\to D_0'$, and
enumerate $W=\{w_1,w_2,\dots\}$. Starting from $\sigma_0$, we
construct weight-preserving bijections $\sigma_n:D_n\to D_n'$ between
finite sets of walls, each extending the previous one, such that
each cube map $f_n=[t,t',\sigma_n]$ satisfies
$\chi\circ f_n=g\circ\chi$ on its domain $F(t,D_n)$. The odd steps put
every wall into the domain of some $\sigma_n$, so that the limit map
is defined on all of $C$; the even steps put every wall into the
range, so that the limit map is onto.

At step $2m-1$ we make sure that $w_m\in D_{2m-1}$. If $w_m$ already
lies in $D_{2m-2}$, we change nothing. Otherwise we apply
Lemma~\ref{lem:one-wall} to $f_{2m-2}$, $g$ and $v=w_m$.

At step $2m$ we make sure that $w_m\in D_{2m}'$. If $w_m$ already
lies in $D_{2m-1}'$, we change nothing. Otherwise we apply
Lemma~\ref{lem:one-wall} to the inverse cube map
$f_{2m-1}^{-1}=[t',t,\sigma_{2m-1}^{-1}]$, which satisfies
$\chi\circ f_{2m-1}^{-1}=g^{-1}\circ\chi$, to the isometry $g^{-1}$,
and to $v=w_m$. The lemma gives a wall $w\notin D_{2m-1}$ of weight
$r_{w_m}$ such that, for
$\sigma_{2m}=\sigma_{2m-1}\cup\{(w,w_m)\}$, the cube map
$f_{2m}^{-1}=[t',t,\sigma_{2m}^{-1}]$ satisfies
$\chi\circ f_{2m}^{-1}=g^{-1}\circ\chi$; equivalently,
$\chi\circ f_{2m}=g\circ\chi$.

The union $\sigma$ of the maps $\sigma_n$ is a weight-preserving
permutation of $W$, so $h(s)=t'\sd\sigma(s\sd t)$ is an isometry of
$C$ as in~\eqref{eq:global-cube-map}. Every point $s\in C$ lies in a
face $F(t,D_n)$, because the finite set $s\sd t$ is contained in some
$D_n$; and on $F(t,D_n)$ the map $h$ coincides with $f_n$. Hence $h$
extends $f$, and $\chi\circ h=g\circ\chi$ on all of $C$.

(b) Let $F=F(t,D)$. The map $\psi=g\circ\chi|_F$ is nonexpansive and
satisfies $d(\psi(e),\chi(e))\leq r$ on $F$. By richness there is a
wall $w$ of weight $r$, belonging to no point of $F$, with
\[
                \chi(e\sd w)=g\chi(e)\qquad(e\in F).
\]
As at the end of the proof of Lemma~\ref{lem:one-wall}, $w\notin D$.
Therefore the map $f(e)=e\sd w$ is the cube map
$[t,t\sd w,\mathrm{id}_D]$ from $F$ onto its parallel copy $F\sd w$,
and the displayed equation says that $\chi\circ f=g\circ\chi$ on $F$.
By (a), $f$ extends to a lift $h$ of $g$, and
$\rho(he,e)=\rho(e\sd w,e)=r$ for $e\in F$.
\end{proof}

\begin{corollary}\label{cor:rational-open}
The homomorphism $p_0:\Aut(\chi)\to\Iso(\QU)$ is surjective and open.
\end{corollary}
\begin{proof}
\emph{Onto.} Let $g\in\Iso(\QU)$. Apply
Theorem~\ref{thm:lifting}(b) to the one-point face
$F=\{\varnothing\}$ and a positive rational
$r\geq d(g\chi(\varnothing),\chi(\varnothing))$.

\emph{Open.} Since $p_0$ is a homomorphism, it is enough to show that
$p_0(N)$ is a neighborhood of the identity of\/ $\Iso(\QU)$ for every
$N$ in some neighborhood basis of the identity of\/ $\Aut(\chi)$. Such
a basis is formed by the sets
\[
   N=\{(h,g)\in\Aut(\chi):\ \rho(hx,x)<\varepsilon\ (x\in A),\
        d(gm,m)<\varepsilon\ (m\in M)\},
\]
where $A\subseteq C$ and $M\subseteq\QU$ are finite and
$\varepsilon>0$. Given such an $N$, let $F$ be a face containing $A$,
for instance $F=F(\varnothing,D)$ with $D=\bigcup_{s\in A}s$, and let
$r$ be a rational number with $0<r<\varepsilon$. The set
\[
   O=\{g\in\Iso(\QU):\ d(g\chi(e),\chi(e))<r\ (e\in F),\
        d(gm,m)<\varepsilon\ (m\in M)\}
\]
is a neighborhood of the identity. For $g\in O$,
Theorem~\ref{thm:lifting}(b) gives a lift $h$ of $g$ with
$\rho(he,e)=r<\varepsilon$ for all $e\in F$. Then $(h,g)\in N$, so
$O\subseteq p_0(N)$.
\end{proof}

\section{From the rational to the complete Urysohn space}
\label{sec:completion}

In Section~\ref{sec:lifting} we lifted isometries of the countable
space $\QU$ to the countable cube $C$, and showed that the lifting map
$p_0$ is open. We now pass to the completions, where the groups are
Polish, and prove property~(L) of the introduction
(Theorem~\ref{thm:cover}). The tool is a general lemma about Polish
groups (Lemma~\ref{lem:dense-open}).

Let $\Chat$ be the completion of the weighted cube $C$; it is a
complete separable metric space, whose metric we still denote by
$\rho$. Being nonexpansive, the coloring $\chi$ is uniformly
continuous, so it extends uniquely to a nonexpansive map
\[
                   \chihat:\Chat\to\Ury .
\]
Its image contains $\chi(C)=\QU$ (Proposition~\ref{prop:rich}) and is
therefore dense. In analogy with $\Aut(\chi)$ we define
\[
 \Aut(\chihat)=\{(h,g)\in\Iso(\Chat)\times\Iso(\Ury):\
               \chihat\circ h=g\circ\chihat\},
 \qquad p(h,g)=g .
\]
This is the group that will be realized as a closed subgroup of the
unitary group. It is a subgroup of the Polish group
$\Iso(\Chat)\times\Iso(\Ury)$, and it is closed: for each
$x\in\Chat$, both sides of $\chihat(hx)=g\chihat(x)$ depend
continuously on $(h,g)$. Hence $\Aut(\chihat)$ is a Polish group, and
$p:\Aut(\chihat)\to\Iso(\Ury)$ is a continuous homomorphism. By
Fact~\ref{fact:iso}(b) we may regard $\Aut(\chi)$ as a subgroup of
$\Aut(\chihat)$, with the subspace topology: if
$\chi\circ h=g\circ\chi$ on $C$, then the extensions satisfy
$\chihat\circ h=g\circ\chihat$ on $\Chat$ by continuity. The
restriction of $p$ to $\Aut(\chi)$ is $p_0$.

We know that $p_0$ maps $\Aut(\chi)$ onto $\Iso(\QU)$, a dense
subgroup of\/ $\Iso(\Ury)$. This alone does not imply that $p$ is
onto. For example, the inclusion $\ell^1\to\ell^2$ is a continuous
homomorphism of Polish groups which maps the dense subgroup of
finitely supported sequences of $\ell^1$ bijectively onto a dense
subgroup of $\ell^2$, and it is not onto. What makes the difference is
that $p_0$ is open. The next lemma shows that this is all that is
needed. The idea is the following. Openness of a homomorphism
$\varphi$ on a subgroup $K$ means that if $\varphi(a)$ is close to the
identity, then $a$ is close to the kernel of $\varphi$. So, modulo the
kernel, the domain of $\varphi$ and its image carry the same topology.
The image is then a Polish subgroup, hence closed; and if it is dense,
it is everything. In the example this fails because a finitely
supported sequence can be small in $\ell^2$ without being small in
$\ell^1$.

\begin{lemma}\label{lem:dense-open}
Let $\varphi:H\to G$ be a continuous homomorphism between Polish
groups, and let $K\leq H$ be a subgroup. Suppose that $\varphi(K)$ is
dense in $G$ and that the restriction $\varphi|_K:K\to\varphi(K)$ is
an open map, where $K$ and $\varphi(K)$ carry the subspace topologies.
Then $\varphi$ is surjective and open.
\end{lemma}
\begin{proof}
Assume first that $K$ is dense in $H$. Let $N=\ker\varphi$, let
$Q:H\to H/N$ be the quotient map, and let $\bar\varphi:H/N\to G$ be
the injective continuous homomorphism with
$\varphi=\bar\varphi\circ Q$. By Fact~\ref{fact:polish}(b), $H/N$ is a
Polish group. We claim that $\bar\varphi$ is a topological embedding.
Then its image $\varphi(H)$ is closed in $G$ by
Fact~\ref{fact:polish}(a). It contains the dense set $\varphi(K)$, so
$\varphi(H)=G$. Thus $\bar\varphi$ is an isomorphism of topological
groups, and $\varphi=\bar\varphi\circ Q$ is onto and open.

To prove the claim, it suffices to show that the inverse of
$\bar\varphi$, which is a homomorphism defined on $\varphi(H)$, is
continuous at the identity: for every open neighborhood $O$ of the
identity in $H/N$ we need an open neighborhood $P$ of the identity in
$G$ with
\begin{equation}\label{eq:embedding}
                  Q\bigl(\varphi^{-1}(P)\bigr)\subseteq O .
\end{equation}
Choose an open neighborhood $O_1$ of the identity in $H/N$ with
$\cl O_1\subseteq O$, and let $V=Q^{-1}(O_1)$. Being a full preimage,
$V$ satisfies $VN=V$. The set $V\cap K$ is an open neighborhood of
the identity in $K$. As $\varphi|_K$ is open, there is an open
neighborhood $P$ of the identity in $G$ with
\[
             P\cap\varphi(K)\subseteq\varphi(V\cap K).
\]
Let $a\in\varphi^{-1}(P)\cap K$. Then $\varphi(a)=\varphi(a')$ for
some $a'\in V\cap K$, so $a\in a'N\subseteq VN=V$. This shows
$\varphi^{-1}(P)\cap K\subseteq V$. Since $\varphi^{-1}(P)$ is open
and $K$ is dense in $H$,
\[
  \varphi^{-1}(P)\subseteq\cl\bigl(\varphi^{-1}(P)\cap K\bigr)
  \subseteq\cl V\subseteq Q^{-1}(\cl O_1)\subseteq Q^{-1}(O),
\]
which is~\eqref{eq:embedding}.

In general, let $H_0$ be the closure of $K$ in $H$. By the case
already proved, the restriction of $\varphi$ to the Polish group
$H_0$ is onto and open. Hence $\varphi$ is onto. Moreover, if $V$ is
a neighborhood of the identity in $H$, then $\varphi(V)$ contains
$\varphi(V\cap H_0)$, which is a neighborhood of the identity in
$G$; since $\varphi$ is a homomorphism, this means that $\varphi$ is
open.
\end{proof}

\begin{theorem}\label{thm:cover}
The homomorphism $p:\Aut(\chihat)\to\Iso(\Ury)$, $p(h,g)=g$, is
continuous, open and surjective.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:dense-open} to $H=\Aut(\chihat)$,
$G=\Iso(\Ury)$, $\varphi=p$ and $K=\Aut(\chi)$. The image
$p(K)=\Iso(\QU)$ is dense in $\Iso(\Ury)$ by
Fact~\ref{fact:urysohn}(a). The restriction $p|_K=p_0$ is open onto
$\Iso(\QU)$ by Corollary~\ref{cor:rational-open}; here we use that
the subspace topologies on $\Aut(\chi)$ and on $\Iso(\QU)$ are the
topologies of pointwise convergence on $C$ and on $\QU$
(Fact~\ref{fact:iso}(b)), which are the ones used in that corollary.
\end{proof}

This is property~(L) of the introduction. In particular, every
isometry $g$ of\/ $\Ury$ has a lift to $\Chat$: an isometry $h$ of
$\Chat$ with $\chihat\circ h=g\circ\chihat$.

\section{The unitary representation and the proofs of
Theorem~\ref{thm:A} and Corollary~\ref{cor:B}}\label{sec:unitary}

\subsection{Isometries of the cube act unitarily}
It remains to realize $\Aut(\chihat)$ as a closed subgroup of a
unitary group. The cube's
metric is an $L^1$-distance between indicator functions, which is the
same as the squared $L^2$-distance. Regard $\wt$ as a measure on $W$,
in which the wall $w$ has mass $r_w$. For $s,t\in C$,
\[
   \rho(s,t)=\wt(s\sd t)=\|1_s-1_t\|_{L^1(W,\wt)}
            =\|1_s-1_t\|^2_{L^2(W,\wt)} .
\]
Hence $s\mapsto1_s$ is uniformly continuous from $(C,\rho)$ to the
real Hilbert space $L^2(W,\wt)$, and it extends to a continuous map
$\iota:\Chat\to L^2(W,\wt)$ with
$\|\iota(x)-\iota(y)\|^2=\rho(x,y)$ for all $x,y\in\Chat$. Thus
$\rho^{1/2}$ is a metric on $\Chat$ for which $\iota$ is an isometric
embedding into a real Hilbert space, and by
Fact~\ref{fact:kernel}(b) the kernel $e^{-\rho}$ is positive definite
on $\Chat$. Let $(\VV,\xi)$ be the Hilbert space of this kernel
(Fact~\ref{fact:kernel}(a)), and let $\HH_C=\VV_\CC$ be its
complexification. So $(\xi_x)_{x\in\Chat}$ is a total family of unit
vectors in the complex Hilbert space $\HH_C$ with
\begin{equation}\label{eq:vector-distance}
      \langle\xi_x,\xi_y\rangle=e^{-\rho(x,y)},\qquad
      \|\xi_x-\xi_y\|^2=2\bigl(1-e^{-\rho(x,y)}\bigr)\leq2\rho(x,y)
      \qquad(x,y\in\Chat).
\end{equation}
In particular $x\mapsto\xi_x$ is continuous, and $\HH_C$ is separable
because $\Chat$ is.

\begin{proposition}\label{prop:unitary}
For every $h\in\Iso(\Chat)$ there is a unique unitary operator $U_h$
on $\HH_C$ with
\[
               U_h\xi_x=\xi_{hx}\qquad(x\in\Chat).
\]
The map $h\mapsto U_h$ is a topological embedding of\/ $\Iso(\Chat)$
into $\UU(\HH_C)$.
\end{proposition}
\begin{proof}
An isometry $h$ of\/ $\Chat$ is a bijection which preserves the kernel
$e^{-\rho}$. By Fact~\ref{fact:kernel}(a) there is an orthogonal
operator on $\VV$ which maps $\xi_x$ to $\xi_{hx}$ for every
$x\in\Chat$; let $U_h$ be its complexification. A unitary operator on
$\HH_C$ is determined by its values on the total set
$\{\xi_x:x\in\Chat\}$. So $U_h$ is unique, and $U_{hh'}=U_hU_{h'}$.

By~\eqref{eq:vector-distance}, for all $h,h'\in\Iso(\Chat)$ and
$x\in\Chat$,
\[
    \|U_h\xi_x-U_{h'}\xi_x\|^2=2\bigl(1-e^{-\rho(hx,h'x)}\bigr).
\]
So $U_h=U_{h'}$ implies $h=h'$, and $h_j\to h$ pointwise on $\Chat$ if
and only if $U_{h_j}\xi_x\to U_h\xi_x$ for every $x$. Since the
vectors $\xi_x$ span a dense subspace and unitary operators have norm
one, the latter is equivalent to $U_{h_j}\to U_h$ in the strong
operator topology.
\end{proof}

The group $\Aut(\chihat)$ consists of pairs $(h,g)$, and we represent
a pair by the operator $U_h$. Nothing is lost, because $h$ determines
$g$; this is where we use that the image of $\chihat$ is dense. The
resulting corollary is property~(U) of the introduction in the form
in which we need it.

\begin{corollary}\label{cor:closed}
The map $(h,g)\mapsto U_h$ is a topological embedding of\/
$\Aut(\chihat)$ into $\UU(\HH_C)$, and its image is closed.
\end{corollary}
\begin{proof}
We first show that the projection $(h,g)\mapsto h$ is a topological
embedding of $\Aut(\chihat)$ into $\Iso(\Chat)$. It is a continuous
homomorphism. It is injective: if $(h,g)$ and $(h,g')$ belong to
$\Aut(\chihat)$, then $g\chihat(x)=\chihat(hx)=g'\chihat(x)$ for all
$x\in\Chat$, so $g$ and $g'$ agree on the dense set $\chihat(\Chat)$
and hence everywhere. Its inverse is continuous: let $(h_j,g_j)$ and
$(h,g)$ be elements of $\Aut(\chihat)$ with $h_j\to h$. For every
$x\in\Chat$,
\[
   g_j\chihat(x)=\chihat(h_jx)\longrightarrow\chihat(hx)=g\chihat(x).
\]
So $g_j\to g$ pointwise on the dense set $\chihat(\Chat)$, and
therefore on all of\/ $\Ury$ by~\eqref{eq:dense-convergence}.

Composing with the embedding of Proposition~\ref{prop:unitary}, we
see that $(h,g)\mapsto U_h$ is a topological embedding. Since
$\Aut(\chihat)$ is a Polish group, its image is closed by
Fact~\ref{fact:polish}(a).
\end{proof}

\begin{remark}[The vectors $\xi_s$, explicitly]\label{rem:explicit}
For the points of the cube the vectors $\xi_s$ can be written down,
which gives a direct proof that $e^{-\rho}$ is positive definite on
$C$, and hence by continuity on $\Chat$, without Schoenberg's theorem.
Let
$(\omega_w)_{w\in W}$ be the coordinate functions on $\{-1,1\}^W$ with
the product of the uniform measures, a family of independent random
variables taking the values $\pm1$ with probability $\tfrac12$ each.
Put $a_w=e^{-r_w}$ and $b_w=(1-a_w^2)^{1/2}$, so that
$a_w+b_w\omega_w$ has mean $a_w$ and mean square $1$, and let
$\xi'_s=\prod_{w\in s}(a_w+b_w\omega_w)\in L^2(\{-1,1\}^W)$ for
$s\in C$. In the inner product of $\xi'_s$ and $\xi'_t$, a wall which
belongs to both sets contributes the mean square $1$, and a wall which
separates $s$ from $t$ contributes the mean $e^{-r_w}$:
\[
  \langle\xi'_s,\xi'_t\rangle
  =\prod_{w\in s\cap t}\EE\bigl[(a_w+b_w\omega_w)^2\bigr]
   \prod_{w\in s\sd t}\EE\bigl[a_w+b_w\omega_w\bigr]
  =\prod_{w\in s\sd t}a_w=e^{-\rho(s,t)}.
\]
By Fact~\ref{fact:kernel}(a), the closed real span of the vectors
$\xi'_s$ is a model of the Hilbert space of the kernel $e^{-\rho}$ on
$C$, with $\xi'_s$ in the role of $\xi_s$.
\end{remark}

\subsection{Proofs of Theorem~\ref{thm:A} and Corollary~\ref{cor:B}}
Corollary~\ref{cor:closed} and Theorem~\ref{thm:cover} give one closed
subgroup of\/ $\UU(\HH)$ which maps openly onto $\Iso(\Ury)$.
Uspenskij's theorem then takes care of every Polish group, and
Mackey's induced action gives the corollary.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The Hilbert space $\HH_C$ is separable. Rather than check that it is
infinite-dimensional, we enlarge it: $\HH_C\oplus\HH$ is isomorphic to
$\HH$, and $U\mapsto U\oplus1$ is a topological embedding of\/
$\UU(\HH_C)$ into $\UU(\HH_C\oplus\HH)\cong\UU(\HH)$. Together with
Corollary~\ref{cor:closed} this gives a topological embedding $j$ of
the Polish group $\Aut(\chihat)$ into $\UU(\HH)$. Let $R_0$ be its
image; it is closed by Fact~\ref{fact:polish}(a). By
Theorem~\ref{thm:cover},
\[
                 \bar p=p\circ j^{-1}:R_0\to\Iso(\Ury)
\]
is a continuous open surjective homomorphism. Now let $G$ be a Polish
group. By Uspenskij's theorem (Fact~\ref{fact:urysohn}(b)) we may
assume that $G$ is a closed subgroup of\/ $\Iso(\Ury)$. Then
$R=\bar p^{-1}(G)$ is a closed subgroup of $R_0$, hence of\/
$\UU(\HH)$, and $\bar p$ maps $R$ onto $G$. The restriction
$\bar p|_R:R\to G$ is open, because
$\bar p(V\cap R)=\bar p(V)\cap G$ for every $V\subseteq R_0$.

For the last assertion we use a theorem of Ding
\cite[Theorem~3.4]{Din12}: there is a Polish group $G_0$ of which
every Polish group is a quotient, that is, which admits a continuous
open surjective homomorphism onto every Polish group. By what we have
proved, there are a closed subgroup $R\leq\UU(\HH)$ and a continuous
open surjective homomorphism $R\to G_0$. Composing it with the
homomorphisms from $G_0$ onto the Polish groups, we obtain continuous
open surjective homomorphisms from $R$ onto every Polish group.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
Let a Polish group $G$ act in a Borel way on a standard Borel space
$X$. By Theorem~\ref{thm:A} there are a closed subgroup
$R\leq\UU(\HH)$ and a continuous surjective homomorphism
$\varphi:R\to G$. Then $\gamma\cdot x=\varphi(\gamma)\cdot x$, for
$\gamma\in R$ and $x\in X$, is a Borel action of $R$ on $X$, and it
has the same orbits as the action of $G$, because $\varphi$ is onto.
Thus $E^R_X=E^G_X$. By Mackey's induced action
(Fact~\ref{fact:bk}(b)), applied to the closed subgroup $R$ of\/
$\UU(\HH)$, there are a Borel action of\/ $\UU(\HH)$ on a standard
Borel space $Y$ and a Borel reduction of $E^G_X=E^R_X$ to
$E^{\UU(\HH)}_Y$.
\end{proof}

\subsection{Remarks}

\begin{remark}[The covering group, concretely]\label{rem:concrete}
The objects of the proof have a description, which the proof
does not need. The completion $\Chat$ is the set of all $s\subseteq W$
with $\wt(s)<\infty$, with the metric $\rho(s,t)=\wt(s\sd t)$. Every
isometry of\/ $\Chat$ has the form
\[
    s\longmapsto b\sd\sigma(s),
\]
where $b\in\Chat$ and $\sigma$ is a weight-preserving permutation of
$W$. To see this, compose with the translation $s\mapsto s\sd b$ to
arrange that the isometry $h$ fixes $\varnothing$. The identity
\[
   \rho(\varnothing,s)+\rho(s,t)-\rho(\varnothing,t)=2\wt(s\setminus t)
\]
shows that $s\subseteq t$ if and only if $s$ lies metrically between
$\varnothing$ and $t$. So $h$ and $h^{-1}$ preserve inclusion. Hence
$h$ permutes the minimal nonempty elements of\/ $\Chat$, which are the
singletons: $h(\{w\})=\{\sigma(w)\}$ for a permutation $\sigma$ of
$W$, and $r_{\sigma(w)}=\rho(\varnothing,h(\{w\}))=r_w$. Finally
$w\in s$ if and only if $\{w\}\subseteq s$, if and only if
$\sigma(w)\in h(s)$; that is, $h(s)=\sigma(s)$. The same argument
applies to $C$, where $b$ is finite and the maps are those
of~\eqref{eq:global-cube-map}.

Thus $\Iso(\Chat)$ is the semidirect product of the abelian group
$(\Chat,\sd)$, which has exponent two, and the group
$\prod_{q\in\Qp}\Sym(\{q\}\times\NN)$ of weight-preserving
permutations of $W$, a product of countably many copies of the
infinite symmetric group. All the lifts constructed in
Section~\ref{sec:lifting} have this form with $b$ finite. The proof of
Theorem~\ref{thm:A}, through Theorem~\ref{thm:cover} and the first
step of the proof of Corollary~\ref{cor:closed}, therefore shows that
every Polish group is a quotient of a closed subgroup of this
particular semidirect product.
\end{remark}

\begin{remark}[Lifts cannot be chosen canonically]\label{rem:section}
By Theorem~\ref{thm:cover} every isometry of\/ $\Ury$ has a lift to
$\Chat$, but the lifts cannot be chosen in a continuous and
multiplicative way. Indeed, suppose that
$\lambda:\Iso(\Ury)\to\Aut(\chihat)$ is a continuous homomorphism with
$p\circ\lambda=\mathrm{id}$. Then $\lambda$ is a topological
embedding, since $p$ is a continuous inverse on its image. By
Corollary~\ref{cor:closed}, $\Iso(\Ury)$ and all its subgroups would
then embed into a unitary group. This is impossible: by Uspenskij's
theorem $\Iso(\Ury)$ contains a copy of\/
$\operatorname{Homeo}_+[0,1]$, which has no nontrivial continuous
unitary representations \cite{Meg01}. In this sense the choices made
in the back-and-forth argument of Section~\ref{sec:lifting} cannot be
replaced by a canonical construction.
\end{remark}

\section{Von Neumann algebras, Gaussian actions and the finitary
symmetric group}\label{sec:prelim2}

The rest of the paper is devoted to Theorem~\ref{thm:C}. This section
collects the additional preliminaries. Measure preserving maps are
defined, and equalities between them hold, modulo null sets. Countable
groups are discrete. For a pmp action of a countable group $\Lambda$
on a standard probability space $(Y,\nu)$, the \emph{Koopman
representation} $\kappa$ on $L^2(Y,\nu)$ is given by
$\kappa(g)f=f\circ g^{-1}$, and $L^2_0(Y,\nu)$ is the orthocomplement
of the constants. In Sections~\ref{sec:gauss} and~\ref{sec:E}, which
deal with Gaussian actions, all Hilbert spaces are real, and
$L^2(Y,\nu)$, $L^2_0(Y,\nu)$ denote the real Hilbert spaces of
real-valued functions; in the sections on von Neumann algebras they
are complex.

\subsection{Von Neumann algebras and Hilbertian spaces}\label{sec:dst}
A \emph{von Neumann algebra} on the separable Hilbert space $\HH$ is a
unital ${}^*$-subalgebra of $B(\HH)$ closed in the weak operator
topology; $(M)_1=\{x\in M:\|x\|\leq1\}$ denotes its unit ball. The set
$\vN(\HH)$ of von Neumann algebras on $\HH$ carries the \emph{Effros
Borel structure}, generated by the sets
$\{M:(M)_1\cap O\neq\varnothing\}$ for weakly open $O\subseteq B(\HH)$;
it is a standard Borel space \cite[Theorem~1 and Section~3]{Eff65},
see also \cite[p.~21]{TL12}. A map $z\mapsto M_z$ is Borel if there are Borel
maps $f_n$ into $B(\HH)$ with its weak Borel structure such that
$\{f_n(z)\}_n$ is weakly dense in $(M_z)_1$ for each $z$
\cite[Corollary to Theorem~2]{Eff65}. The factors
(algebras with trivial center) form a Borel subset \cite{Eff65} (see also \cite{Eff66}), and so do the $\mathrm{II}_1$ factors, the
infinite-dimensional factors with a faithful normal tracial state
\cite{Eff66}, see also \cite{Nie73,HW98}. Isomorphism of separable
$\mathrm{II}_1$ factors is the isomorphism relation on the latter set
for $\HH=\ell^2(\NN)$. A factor is of type $\mathrm{II}_\infty$ if it
is isomorphic to $N\mathbin{\bar\otimes}B(\ell^2(\NN))$ for a
$\mathrm{II}_1$ factor $N$. The $\mathrm{II}_\infty$ factors and the
factors of type $\mathrm{III}$ also form Borel subsets of\/ $\vN(\HH)$
\cite{Nie73}, see also \cite[Corollary~5.5]{Azo83} and
\cite[Section~4.1]{ST09b}, and isomorphism of separable
$\mathrm{II}_\infty$ factors is the isomorphism relation on the former
set. For $\lambda\in[0,1]$, the factors of type $\mathrm{III}_\lambda$
in the classification of Connes \cite{Con73} form a Borel subset
$\mathcal F_{\mathrm{III}_\lambda}(\HH)$ of\/ $\vN(\HH)$. Indeed, put
$A_\mu=\bigcup_{\mu\leq t\leq1}\mathcal F_{\mathrm{III}_t}(\HH)$ for
$\mu\in[0,1]$. Haagerup and Winsl\o w proved that $A_\mu$ is a
$G_\delta$ subset of the space of factors, which is itself $G_\delta$
in $\vN(\HH)$, for the Effros--Mar\'echal topology
\cite[Corollary~3.11(i) and Theorem~4.9]{HW98}; this topology induces
the Effros Borel structure \cite[Theorem~2.8 and
Definition~2.9]{HW98}. Hence
$\mathcal F_{\mathrm{III}_\lambda}(\HH)=A_\lambda\setminus
\bigcup_{q\in\QQ\cap(\lambda,1]}A_q$ is Borel. For completeness we
include a direct proof (Lemma~\ref{lem:IIIborel} below), based,
like the proof of Haagerup and Winsl\o w, on a theorem of Connes,
Haagerup and St\o rmer. Isomorphism of separable factors of type
$\mathrm{III}_\lambda$ is the isomorphism relation on this set. Thus each of these isomorphism relations is an
equivalence relation on a standard Borel space.

For a von Neumann algebra $N$ on $\HH$ let $S(N)$ be its set of normal
states and $\UU(N)$ its unitary group. For $\varphi,\psi\in S(N)$ put
\[
d_N(\varphi,\psi)=\inf_{u\in\UU(N)}\|\varphi\circ\Ad u-\psi\|,
\qquad (\varphi\circ\Ad u)(x)=\varphi(uxu^*),
\]
the norm being that of the predual $N_*$, and
$D(N)=\sup_{\varphi,\psi\in S(N)}d_N(\varphi,\psi)\in[0,2]$. Since
$\varphi\mapsto\varphi\circ\Ad u$ is an isometry of\/ $N_*$, $d_N$ is
a pseudometric, and
$\|\varphi\circ\Ad u-\psi\circ\Ad v\|=\|\varphi\circ\Ad(uv^*)-\psi\|$;
hence $d_N(\varphi,\psi)$ is the distance between the norm closures of
the inner orbits of $\varphi$ and $\psi$, and $D(N)$ is the diameter
of the normal state space modulo approximate unitary equivalence
studied by Connes, Haagerup and St\o rmer \cite{CHS85}, see also
\cite{HS90}.

\begin{fact}[Connes--Haagerup--St\o rmer \cite{CHS85}, see also {\cite[Proposition~10.4, pp.~246--247]{HS90}}]\label{fact:diam}
If\/ $N$ is a factor of type $\mathrm{III}_\lambda$ with separable
predual, $0\leq\lambda\leq1$, then
$D(N)=2\,(1-\sqrt\lambda)/(1+\sqrt\lambda)$.
\end{fact}

\begin{lemma}[the second assertion follows from
{\cite[Theorem~4.9]{HW98}}]\label{lem:IIIborel}
The map $D\colon\vN(\HH)\to[0,2]$ is Borel. Consequently, for every
$\lambda\in[0,1]$ the set $\mathcal F_{\mathrm{III}_\lambda}(\HH)$ of
factors of type $\mathrm{III}_\lambda$ on $\HH$ is a Borel subset of\/
$\vN(\HH)$.
\end{lemma}

\begin{proof}
We use the following standard facts. (a) On the unit ball
$(B(\HH))_1$ the weak, strong and strong${}^*$ operator topologies
are Polish and have the same Borel sets (the identity maps from
strong${}^*$ to strong and from strong to weak are continuous
bijections, so their inverses are Borel by
\cite[Theorem~15.1]{Kec95}).
(b) Multiplication is jointly strong${}^*$ continuous on bounded sets
and $x\mapsto x^*$ is strong${}^*$ continuous; since the exponential
series converges uniformly in norm on bounded sets, $h\mapsto
e^{i\pi h}$ is strong${}^*$ continuous on the self-adjoint part of\/
$(B(\HH))_1$. (c) Every $u\in\UU(N)$ is $e^{i\pi h}$ for a
self-adjoint $h\in(N)_1$, namely $h=\pi^{-1}\operatorname{Arg}(u)$,
$\operatorname{Arg}$ with values in $(-\pi,\pi]$ (Borel functional
calculus). (d) Every normal state of\/ $N$ has the form
$\sum_n\omega_{\xi_n}|_N$ with $\sum_n\|\xi_n\|^2=1$
\cite[Theorem~7.1.12]{KR86}, hence is the restriction of a normal
state of\/ $B(\HH)$. (e) A normal functional on $N$ is weakly
continuous on $(N)_1$.

\emph{Selectors.} By the definition of the Effros Borel structure,
$N\mapsto(N)_1$ is a Borel map into the Effros Borel space of the
nonempty closed subsets of the compact metrizable space
$((B(\HH))_1,\text{weak})$, so by the Kuratowski--Ryll-Nardzewski
theorem \cite[Theorem~12.13]{Kec95} there are Borel maps $a_m$ from
$\vN(\HH)$ to $(B(\HH))_1$ with $\{a_m(N)\}_m$ weakly dense in
$(N)_1$. Let $(b_k)$ enumerate the rational convex combinations of
the $a_m$. The set $\{b_k(N)\}_k$ is strong${}^*$ dense in $(N)_1$:
if $x\in(N)_1$ and $\xi_1,\dots,\xi_n\in\HH$, the real-linear map
$T\mapsto(T\xi_1,\dots,T\xi_n,T^*\xi_1,\dots,T^*\xi_n)$ into
$\HH^{2n}$ is continuous from the weak operator topology to the weak
topology, so the image of\/ $x$ lies in the weak, hence (by convexity)
the norm closure of the image of the convex hull of\/
$\{a_m(N)\}_m$, and rational convex combinations are norm dense in
the convex hull. Put $v_k(N)=\exp\bigl(i\pi(b_k(N)+b_k(N)^*)/2\bigr)$.
By (b) and (c), $\{v_k(N)\}_k$ is a strong${}^*$ dense subset of\/
$\UU(N)$, and by (a) and (b) each $v_k$ is a Borel map into
$(B(\HH))_1$.

\emph{States.} Fix a norm-dense sequence $(\omega_j)$ in the normal
states of\/ $B(\HH)$. By (d), and since restriction is
norm-contractive, $(\omega_j|_N)_j$ is norm dense in $S(N)$. As
$|d_N(\varphi,\psi)-d_N(\varphi',\psi')|\leq\|\varphi-\varphi'\|
+\|\psi-\psi'\|$, we get $D(N)=\sup_{i,j}d_N(\omega_i|_N,\omega_j|_N)$.
If $\omega=\sum_n\omega_{\xi_n}$ with $\sum_n\|\xi_n\|^2=1$, then
$\|\omega\circ\Ad u-\omega\circ\Ad v\|\leq\sum_n2\|\xi_n\|
\|(u^*-v^*)\xi_n\|$ for unitaries $u,v$, which tends to $0$ as $v\to
u$ in the strong${}^*$ topology; so the infimum defining $d_N$ may be
taken over the $v_k(N)$. Finally, by (e) the norm of a normal
functional on $N$ is the supremum of its modulus on $\{a_m(N)\}_m$.
Altogether
\[
D(N)=\sup_{i,j}\,\inf_k\,\sup_m\,
\bigl|\omega_i\bigl(v_k(N)a_m(N)v_k(N)^*\bigr)-\omega_j(a_m(N))\bigr|.
\]
By (a) and (b) each function
$N\mapsto\omega_i(v_k(N)a_m(N)v_k(N)^*)-\omega_j(a_m(N))$ is Borel,
and so is $D$.

\emph{The type $\mathrm{III}_\lambda$ factors.} Every factor of type
$\mathrm{III}$ on $\HH$ has separable predual and is of type
$\mathrm{III}_\mu$ for exactly one $\mu\in[0,1]$ \cite[p.~213]{Con73}.
The function $c(\mu)=2(1-\sqrt\mu)/(1+\sqrt\mu)$ is strictly
decreasing on $[0,1]$. By Fact~\ref{fact:diam},
$\mathcal F_{\mathrm{III}_\lambda}(\HH)=\mathcal F_{\mathrm{III}}(\HH)
\cap D^{-1}(\{c(\lambda)\})$, where $\mathcal F_{\mathrm{III}}(\HH)$
is the Borel set of type $\mathrm{III}$ factors \cite{Nie73}.
\end{proof}

The intersection with $\mathcal F_{\mathrm{III}}(\HH)$ is needed:
let $N$ be a $\mathrm{II}_1$ factor with normalized trace $\tau$.
For a nonzero projection $p\in N$ put $t=\tau(p)$ and
$\psi_p=\tau(p\,\cdot\,p)/t$. Since $\tau$ is invariant under inner
automorphisms, $d_N(\psi_p,\tau)=\|\psi_p-\tau\|\geq
|(\psi_p-\tau)(2p-1)|=2(1-t)$. As $N$ has projections of arbitrarily
small positive trace, $D(N)=2=c(0)$.

Fix a separable infinite-dimensional real Hilbert space $\mathcal E$.
Every Hilbertian space is isometric to a nonempty closed subset of
$\mathcal E$, so isometry of Hilbertian spaces is isometry on the
standard Borel space $F(\mathcal E)\setminus\{\varnothing\}$ of
nonempty closed subsets of $\mathcal E$.

\begin{fact}[Gao {\cite[Theorem~4.3 and the remark on p.~54]{Gao05}}]
\label{fact:gao}
Isometry of nonempty closed subsets of $\mathcal E$ is Borel
bireducible with $E_{\UU(\HH)}$.
\end{fact}

Gao works with the orthogonal group $O(\mathcal E)$; his reduction
\cite[p.~69]{Gao05} takes nonempty, indeed infinite, values. The
groups $O(\mathcal E)$ and $\UU(\HH)$ are each isomorphic to a closed
subgroup of the other (realification and complexification), so
$E_{O(\mathcal E)}\sim_BE_{\UU(\HH)}$ by the remark after
Fact~\ref{fact:bk}.

\subsection{Gaussian actions}\label{sec:gauss}
A \emph{Gaussian space} over a separable real Hilbert space $\VV$ is a
standard probability space $(\Omega,\PP)$ with a linear isometry
$\omega:\VV\to L^2_\RR(\Omega,\PP)$ whose values are centered Gaussian
random variables and generate the $\sigma$-algebra (a model is given
in Section~\ref{sec:model}).

\begin{fact}[{\cite[Chapters~1--4]{Jan97}}, see also {\cite[Appendices~C--E]{Kec10}}]
\label{fact:gauss}
Let $(\Omega,\PP,\omega)$ and $(\Omega',\PP',\omega')$ be Gaussian
spaces over $\VV$ and $\VV'$. Every orthogonal operator $U:\VV\to\VV'$
induces a measure preserving isomorphism $T_U:\Omega\to\Omega'$,
unique modulo null sets, with
$\omega'(U\eta)=\omega(\eta)\circ T_U^{-1}$ for $\eta\in\VV$; and
$T_{UV}=T_UT_V$.
\end{fact}

For an orthogonal representation $\pi$ of a countable group $\Lambda$
on $\VV$ this gives the \emph{Gaussian action} $g\mapsto T_{\pi(g)}$
on $(\Omega,\PP)$. If\/ $U\pi(g)=\pi'(\delta(g))U$ for an isomorphism
$\delta:\Lambda\to\Lambda'$ and an orthogonal representation $\pi'$ of
$\Lambda'$ on $\VV'$, then $T_UT_{\pi(g)}=T_{\pi'(\delta g)}T_U$:
equivalent representations, twisted by $\delta$, have conjugate
Gaussian actions, twisted by $\delta$. Over an orthogonal direct sum
$\bigoplus_{k\in\ZZ}\VV$, the product $(\Omega^\ZZ,\PP^\ZZ)$ with
$\omega((\eta_k)_k)=\sum_k\omega(\eta_k)\circ\mathrm{pr}_k$ is a
Gaussian space (the summands are independent centered Gaussians), and
the uniqueness in Fact~\ref{fact:gauss} shows that the Gaussian action
of\/ $\pi\otimes\mathrm{id}_{\ell^2(\ZZ)}=\bigoplus_{k\in\ZZ}\pi$ is
the diagonal action $(T_{\pi(g)})^{\otimes\ZZ}$.

The Koopman representation of a Gaussian action is described by
exponential vectors. (In fact $L^2(\Omega)$ is the symmetric Fock
space over $\VV$ \cite[Theorem~2.6 and Chapter~4]{Jan97}; an isometric
embedding into the full Fock space suffices for us, and we prove it.)
Let $\VV^{\otimes n}$ be the $n$-th Hilbert tensor power of the real
Hilbert space $\VV$ ($\VV^{\otimes0}=\RR$), let
$\Fock(\VV)=\bigoplus_{n\geq0}\VV^{\otimes n}$, and put
$\Exp(\eta)=(\eta^{\otimes n}/\sqrt{n!})_{n\geq0}$ for $\eta\in\VV$,
so that
$\langle\Exp(\eta),\Exp(\eta')\rangle=e^{\langle\eta,\eta'\rangle}$;
an orthogonal operator $O$ on $\VV$ gives the orthogonal operator
$\Fock(O)=\bigoplus_nO^{\otimes n}$ with
$\Fock(O)\Exp(\eta)=\Exp(O\eta)$. The subspace
$\Fock_+(\VV)=\bigoplus_{n\geq1}\VV^{\otimes n}$ is the orthocomplement
of $\Exp(0)$, and it is invariant under $\Fock(O)$.

\begin{lemma}[Fock embedding]\label{lem:fock}
Let $\pi$ be an orthogonal representation of a group $\Lambda$, not
necessarily countable, on a separable real Hilbert space $\VV$, let
$(\Omega,\PP,\omega)$ be a Gaussian space over $\VV$, and let
$\kappa(g)f=f\circ T_{\pi(g)}^{-1}$ be the corresponding Koopman
operators. There is a linear isometry
$V:L^2_0(\Omega)\to\Fock_+(\VV)$ with $V\kappa(g)=\Fock(\pi(g))V$ for
all $g\in\Lambda$. Hence for $f\in L^2_0(\Omega)$ we have
$Vf=(v_n)_{n\geq1}$ with $v_n\in\VV^{\otimes n}$,
$\|f\|^2=\sum_n\|v_n\|^2$ and
$\langle f,\kappa(g)f\rangle=\sum_n\langle v_n,\pi(g)^{\otimes n}
v_n\rangle$.
\end{lemma}
\begin{proof}
For $\eta\in\VV$ put
$\phi_\eta=\exp(\omega(\eta)-\tfrac12\|\eta\|^2)$. Since
$\omega(\eta)+\omega(\eta')$ is centered Gaussian with variance
$\|\eta+\eta'\|^2$, we have
$\langle\phi_\eta,\phi_{\eta'}\rangle=e^{\langle\eta,\eta'\rangle}$,
so $\sum_ka_k\phi_{\eta_k}\mapsto\sum_ka_k\Exp(\eta_k)$ is a
well-defined linear isometry on the span of the $\phi_\eta$. We show
below that this span is dense in $L^2(\Omega)$; the isometry then
extends to a linear isometry $\tilde V:L^2(\Omega)\to\Fock(\VV)$. By
Fact~\ref{fact:gauss}, $\kappa(g)\phi_\eta=\phi_{\pi(g)\eta}$, so
$\tilde V\kappa(g)=\Fock(\pi(g))\tilde V$. As
$\tilde V1=\tilde V\phi_0=\Exp(0)$, the isometry $\tilde V$ maps
$L^2_0(\Omega)$, the orthocomplement of\/ $1$, into $\Fock_+(\VV)$, the
orthocomplement of\/ $\Exp(0)$; let $V$ be its restriction to
$L^2_0(\Omega)$. The formulas follow.
It remains to show that the $\phi_\eta$ are total. Let
$f\perp\phi_\eta$ for all $\eta$, let $(\eta_k)$ be dense in $\VV$,
and let $\mathcal A_N$ be the $\sigma$-algebra generated by
$\omega(\eta_1),\dots,\omega(\eta_N)$. The $\mathcal A_N$ generate the
$\sigma$-algebra of\/ $\Omega$, so
$f_N=\EE[f\mid\mathcal A_N]\to f$. Write
$f_N=G(\omega(\eta_1),\dots,\omega(\eta_N))$ with
$G\in L^2(\RR^N,\lambda)$, $\lambda$ the centered Gaussian law of
$(\omega(\eta_k))_{k\le N}$. As $\phi_{\sum_kt_k\eta_k}$ is a positive
multiple of $e^{\langle t,(\omega(\eta_k))_k\rangle}$, we get $\int
G(x)e^{\langle t,x\rangle}d\lambda(x)=0$ for $t\in\RR^N$. This
function of $t$ extends to an entire function on $\CC^N$, which
therefore vanishes; so the Fourier transform of $G\,d\lambda$
vanishes, $G=0$, and $f=0$.
\end{proof}

\subsection{Group measure space factors}\label{sec:gms}
Let a countable group $\Lambda$ act by pmp transformations on a
standard probability space $(Y,\nu)$, with Koopman representation
$\kappa$. The \emph{group measure space algebra}
$L^\infty(Y)\rtimes\Lambda$ is the von Neumann algebra on
$L^2(Y)\otimes\ell^2(\Lambda)$ generated by the operators $f\otimes1$
($f\in L^\infty(Y)$) and $u_g=\kappa(g)\otimes\lambda_g$
($g\in\Lambda$), where $\lambda_g\mathbf 1_h=\mathbf 1_{gh}$; thus
$u_g(f\otimes1)u_g^*=(f\circ g^{-1})\otimes1$. (This is the model of
\cite[Section~2]{ST09}; the unitary $f\otimes\mathbf
1_g\mapsto\kappa(g)^{-1}f\otimes\mathbf 1_g$ carries it onto the usual
crossed product.) The action is \emph{free} if every $g\neq e$ has a
null fixed point set, and \emph{ergodic} if invariant sets are null or
conull.

\begin{fact}[{\cite[Proposition~1.4.5 and Section~1.4.3]{AP}}]\label{fact:crossed}
\leavevmode
\begin{enumerate}
\item[(a)] If\/ $\Lambda\curvearrowright(Y,\nu)$ is free and ergodic
and $Y$ is nonatomic, then $L^\infty(Y)\rtimes\Lambda$ is a
$\mathrm{II}_1$ factor.
\item[(b)] If\/ $\delta:\Lambda\to\Lambda'$ is a group isomorphism and
$\Theta:(Y,\nu)\to(Y',\nu')$ a measure preserving isomorphism with
$\Theta(gy)=\delta(g)\Theta(y)$, then
$L^\infty(Y)\rtimes\Lambda\cong L^\infty(Y')\rtimes\Lambda'$.
\end{enumerate}
\end{fact}

A free ergodic pmp action $\Lambda\curvearrowright(Y,\nu)$ is
\emph{W$^*$-superrigid} if for every free ergodic pmp action
$\Lambda'\curvearrowright(Y',\nu')$ of a countable group with
$L^\infty(Y)\rtimes\Lambda\cong L^\infty(Y')\rtimes\Lambda'$ there are
$\delta$ and $\Theta$ as in Fact~\ref{fact:crossed}(b). If\/ $\Lambda$
acts on a countable set $I$ and $(Y_0,\nu_0)$ is a standard
probability space, the \emph{generalized Bernoulli action}
$\Lambda\curvearrowright(Y_0,\nu_0)^I$ permutes the coordinates:
$(g\cdot y)_i=y_{g^{-1}i}$.

Let $N$ be a $\mathrm{II}_1$ factor with trace $\tau$, and let
$\mathrm{Tr}$ be the usual trace of $B(\ell^2(\NN))$. For $t>0$ the
\emph{amplification} $N^t$ is the $\mathrm{II}_1$ factor
$p(N\mathbin{\bar\otimes}B(\ell^2(\NN)))p$, where $p$ is a projection
with $(\tau\otimes\mathrm{Tr})(p)=t$; it is well defined up to
isomorphism, and $(N^s)^t\cong N^{st}$ \cite[Section~4.2]{AP}. If
$M$ is a further $\mathrm{II}_1$ factor and
$\theta:M\mathbin{\bar\otimes}B(\ell^2(\NN))\to
N\mathbin{\bar\otimes}B(\ell^2(\NN))$ is an isomorphism, then
$M\cong N^t$ for some $t>0$. Indeed, let $e_{11}$ be a minimal
projection of $B(\ell^2(\NN))$. The projection $1\otimes e_{11}$ is
finite, its corner being $M$, so $p=\theta(1\otimes e_{11})$ is a
nonzero finite projection of the semifinite factor
$N\mathbin{\bar\otimes}B(\ell^2(\NN))$; hence
$t=(\tau\otimes\mathrm{Tr})(p)$ is finite \cite[Section~8.3]{AP}, and
$\theta$ restricts to an isomorphism of $M$ onto
$p(N\mathbin{\bar\otimes}B(\ell^2(\NN)))p=N^t$.

\subsection{Automorphisms of the finitary symmetric group}
Recall that $S=\Symf(\NN)$. Every $\theta\in\Sym(\NN)$ normalizes $S$,
and $\Ad(\theta)(\tau_{ij})=\tau_{\theta(i)\theta(j)}$ for the
transpositions $\tau_{ij}=(i\;j)$; the converse below is used in
Proposition~\ref{prop:backward}. The analogous statement for the full
symmetric group is due to Schreier and Ulam \cite{SU37}; for the
finitary group we include a proof for completeness.

\begin{lemma}\label{lem:aut}
Every automorphism of $S$ is $\Ad(\theta)$ for a unique
$\theta\in\Sym(\NN)$.
\end{lemma}
\begin{proof}
Involutions of $S$ are conjugate if and only if they have the same
number $k\geq1$ of $2$-cycles; let $\mathcal C_k$ be this class. A
product of two transpositions has order at most $3$. If $k\geq2$,
write $t=(a\;b)(c\;d)r\in\mathcal C_k$ with $r$ a product of
$2$-cycles disjoint from $\{a,b,c,d\}$, pick $v$ outside the support
of $t$, and put $t'=(b\;c)(d\;v)r\in\mathcal C_k$; then $tt'$ is a
$5$-cycle. So $\mathcal C_1$ is the only class of involutions in which
all products of two elements have order at most $3$, and every
automorphism $\delta$ preserves $\mathcal C_1$. Distinct
transpositions fail to commute if and only if their supports meet in
one point, so a maximal set of pairwise noncommuting transpositions is
either a star $\mathcal S_n=\{\tau_{nm}:m\neq n\}$, which is infinite,
or a triangle $\{(a\;b),(a\;c),(b\;c)\}$. (If $(a\;b),(a\;c)$ belong
to such a set, every further member contains $a$ or equals $(b\;c)$,
and $(b\;c)$ commutes with $(a\;v)$ for $v\notin\{b,c\}$.) Hence
$\delta(\mathcal S_n)=\mathcal S_{\theta(n)}$ for a bijection
$\theta$, and since $\tau_{nm}$ is the unique element of
$\mathcal S_n\cap\mathcal S_m$,
$\delta(\tau_{nm})=\tau_{\theta(n)\theta(m)}$. Transpositions generate
$S$, so $\delta=\Ad(\theta)$; only the identity of\/ $\Sym(\NN)$
commutes with all transpositions.
\end{proof}

\section{Hilbertian spaces and Gaussian actions of
\texorpdfstring{$S$}{S}}\label{sec:E}

This section proves Theorem~\ref{thm:E}.

\subsection{The tensor representation}\label{sec:tensor}
Let $(X,d)$ be a Hilbertian space. A \emph{reference sequence} for $X$
is a dense sequence $\bx=(x_i)_{i\in\NN}$ in $X$ in which every term
occurs infinitely often; e.g.\ $x_i=a_{\varpi(i)}$ for a dense
sequence $(a_n)$ and a surjection $\varpi:\NN\to\NN$ with infinite
fibers. Let
\[
   \Lt=\Bigl\{q\in X^\NN:\ \sum_{i}d(q_i,x_i)^2<\infty\Bigr\},
   \qquad
   d_2(q,q')=\Bigl(\sum_i d(q_i,q'_i)^2\Bigr)^{1/2},
\]
the sequences square-summably close to $\bx$, with the $\ell^2$-sum of
the coordinate distances. Call $q$ \emph{$m$-local} if $q_i=x_i$ for
$i>m$, and \emph{local} if it is $m$-local for some $m$.

\begin{lemma}\label{lem:separable}\leavevmode
\begin{enumerate}
\item[(a)] $(\Lt,d_2)$ embeds isometrically into a real Hilbert
space, so $k(q,q')=e^{-d_2(q,q')^2}$ is a positive definite kernel on
$\Lt$.
\item[(b)] The local sequences with all terms in $\{x_j:j\in\NN\}$
form a countable $d_2$-dense subset of\/ $\Lt$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\iota:X\to\mathcal E$ is an isometric embedding,
$q\mapsto(\iota(q_i)-\iota(x_i))_i$ is an isometric embedding into
$\ell^2(\NN;\mathcal E)$; apply Fact~\ref{fact:kernel}(b). (b) Given
$q$ and $\varepsilon>0$, choose $m$ with
$\sum_{i>m}d(q_i,x_i)^2<\varepsilon^2/2$ and $j_i$ with
$d(q_i,x_{j_i})^2<\varepsilon^2/(2m)$ for $i\leq m$; replace $q_i$ by
$x_{j_i}$ for $i\le m$ and by $x_i$ for $i>m$.
\end{proof}

\begin{definition}\label{def:HX}
Let $(\HH_X,\xi)$ be the Hilbert space of the kernel $k$ on $\Lt$, a
real Hilbert space. The group $S$ acts on $\Lt$ by permuting
coordinates, $(sq)_i=q_{s^{-1}(i)}$, preserving $d_2$; the
\emph{tensor representation} $\pi_X$ is the orthogonal representation
of $S$ on $\HH_X$ with $\pi_X(s)\xi_q=\xi_{sq}$
(Fact~\ref{fact:kernel}(a)). For a nonzero separable real Hilbert
space $\KK$, the Gaussian action of\/ $\pi_X\otimes\mathrm{id}_\KK$ on
$\HH_X\otimes\KK$ is denoted $\Gau_X^\KK$, with Gaussian space
$(\Omega,\PP,\omega)$ and Koopman representation $\kappa$ on
$L^2(\Omega,\PP)$. The \emph{Gaussian tensor action} is
$\Gau_X=\Gau_X^\RR$.
\end{definition}

By~\eqref{eq:kernel-distance}, Lemma~\ref{lem:separable}(b) shows
that the $\xi_q$ with $q$ local and with terms in $\{x_j\}$ are total;
so $\HH_X$ is separable. (In the outline given in the introduction,
$\xi_q$ is the elementary tensor $\bigotimes_i\xi_{q_i}$ of the
canonical vectors $\xi_{q_i}\in\VV_X$ of the kernel $e^{-d^2}$ on
$X$.) The space $\Omega$ is nonatomic, as
$\omega(\eta)$ has law $N(0,1)$ for a unit vector $\eta$. As noted
after Fact~\ref{fact:gauss}, $\Gau_X^{\ell^2(\ZZ)}$ is conjugate to
$\Gau_X^{\otimes\ZZ}$. Thus
Theorem~\ref{thm:E} follows from Proposition~\ref{prop:forward}
((i)$\Rightarrow$(ii); (ii)$\Rightarrow$(iii) is clear) and
Proposition~\ref{prop:backward} with $\KK=\ell^2(\ZZ)$
((iii)$\Rightarrow$(i)).

\subsection{Transpositions and the first chaos}\label{sec:swap}
Fix $X$, $\bx$ and $\KK$; write $\pi=\pi_X\otimes\mathrm{id}_\KK$ and
$\VV=\HH_X\otimes\KK$. Put $c_{ij}=e^{-2d(x_i,x_j)^2}\in(0,1]$ for
$i\neq j$. We write $f(i,j)\to0$ \emph{as $\min(i,j)\to\infty$} if for
every $\varepsilon>0$ there is $m$ with $|f(i,j)|<\varepsilon$
whenever $i\neq j$ and $i,j>m$. Let $\VV_m$ be the closed span of the
vectors $\xi_q\otimes a$ with $q$ $m$-local and $a\in\KK$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},scale=0.92]
 \foreach \k/\lab in {0/{q_1},1/{\cdots},2/{q_m}}
   {\draw[fill=gray!15] (\k*1.25,0) rectangle +(1.05,0.6);
    \node at (\k*1.25+0.525,0.3) {$\lab$};}
 \foreach \k/\lab in {3/{x_{m+1}},4/{\cdots},5/{x_i},6/{\cdots},7/{x_j},8/{\cdots}}
   {\draw (\k*1.25,0) rectangle +(1.05,0.6);
    \node at (\k*1.25+0.525,0.3) {$\lab$};}
 \draw[<->,thick] (5*1.25+0.525,0.7) to[bend left=35]
     node[above] {$\tau_{ij}$} (7*1.25+0.525,0.7);
 \node[anchor=west,align=left] at (11.3,0.3)
   {$d_2(q,\tau_{ij}q)^2=2d(x_i,x_j)^2$,\\
    $\langle\xi_q,\pi_X(\tau_{ij})\xi_q\rangle=c_{ij}$};
\end{tikzpicture}
\caption{An $m$-local sequence $q$ and a transposition $\tau_{ij}$,
$i,j>m$: the matrix coefficient reads off the distance between the two
swapped reference points.}
\label{fig:swap}
\end{figure}

\begin{lemma}[Swap formula]\label{lem:swap}\leavevmode
\begin{enumerate}
\item[(a)] $\VV_1\subseteq\VV_2\subseteq\cdots$, with dense union.
\item[(b)] If $\eta,\eta'\in\VV_m$ and $i\neq j$ are $>m$, then
$\langle\eta,\pi(\tau_{ij})\eta'\rangle
=c_{ij}\langle\eta,\eta'\rangle$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds because the $\xi_q\otimes a$, $q$ local, are total.
(b) Let $q,q'$ be $m$-local. The sequence $\tau_{ij}q'$ agrees with
$q'$ off $\{i,j\}$ and has $x_j$ at $i$ and $x_i$ at $j$, while $q$ has
$x_i,x_j$ there; hence
$d_2(q,\tau_{ij}q')^2=d_2(q,q')^2+2d(x_i,x_j)^2$ and
$\langle\xi_q\otimes a,\pi(\tau_{ij})(\xi_{q'}\otimes b)\rangle
=c_{ij}\langle\xi_q\otimes a,\xi_{q'}\otimes b\rangle$. Extend by
bilinearity and continuity.
\end{proof}

Part (b) is not uniform in $\eta,\eta'$: a vector of\/ $\VV_{m'}$ with
$m'\geq\max(i,j)$ may be $\tau_{ij}$-invariant. We pass to the tensor
powers $\VV^{\otimes n}$, which describe the Gaussian action
(Lemma~\ref{lem:fock}).

\begin{lemma}[Tensor powers]\label{lem:tensor}
Let $n\geq1$. For every $v\in\VV^{\otimes n}$,
$\langle v,\pi(\tau_{ij})^{\otimes n}v\rangle
-c_{ij}^{\,n}\|v\|^2\to0$ as $\min(i,j)\to\infty$.
\end{lemma}
\begin{proof}
Write $Q_{ij}(v)=\langle v,\pi(\tau_{ij})^{\otimes n}v\rangle
-c_{ij}^n\|v\|^2$, and let $\mathcal D_m$ be the span of the
elementary tensors $\eta_1\otimes\cdots\otimes\eta_n$ with
$\eta_k\in\VV_m$. By Lemma~\ref{lem:swap}(b), for elementary tensors
$\eta=\eta_1\otimes\cdots\otimes\eta_n$ and
$\eta'=\eta'_1\otimes\cdots\otimes\eta'_n$ in $\mathcal D_m$ and
$i,j>m$ we have
$\langle\eta,\pi(\tau_{ij})^{\otimes n}\eta'\rangle
=\prod_k\langle\eta_k,\pi(\tau_{ij})\eta'_k\rangle
=c_{ij}^n\langle\eta,\eta'\rangle$; so $Q_{ij}=0$ on $\mathcal D_m$
for such $i,j$. The $\mathcal D_m$ increase and, by
Lemma~\ref{lem:swap}(a) and the estimate
$\|\eta_1\otimes\cdots\otimes\eta_n
-\eta'_1\otimes\cdots\otimes\eta'_n\|\leq
\sum_k\|\eta_1\|\cdots\|\eta_{k-1}\|\,
\|\eta_k-\eta'_k\|\,\|\eta'_{k+1}\|\cdots\|\eta'_n\|$, their union is
dense. Since
$|Q_{ij}(v)-Q_{ij}(v')|\leq2(\|v\|+\|v'\|)\|v-v'\|$, given $v$ and
$\varepsilon\in(0,1]$ we choose $m$ and $v'\in\mathcal D_m$ with
$\|v-v'\|\leq\varepsilon/(2(2\|v\|+1))$, and get
$|Q_{ij}(v)|\leq\varepsilon$ for $i,j>m$.
\end{proof}

\begin{proposition}[Chaos asymptotics]\label{prop:chaos}\leavevmode
\begin{enumerate}
\item[(a)] For $\eta\in\VV$ and $f=\omega(\eta)$,
$\langle f,\kappa(\tau_{ij})f\rangle-c_{ij}\|f\|^2\to0$ as
$\min(i,j)\to\infty$.
\item[(b)] For $f\in L^2_0(\Omega)$ and $\varepsilon>0$ there is $m$
with $\langle f,\kappa(\tau_{ij})f\rangle\leq
c_{ij}\|f\|^2+\varepsilon$ whenever $i\neq j$ and $i,j>m$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Fact~\ref{fact:gauss},
$\kappa(\tau_{ij})\omega(\eta)=\omega(\pi(\tau_{ij})\eta)$, so
$\langle f,\kappa(\tau_{ij})f\rangle
=\langle\eta,\pi(\tau_{ij})\eta\rangle$; apply
Lemma~\ref{lem:tensor} with $n=1$. (b) With $Vf=(v_n)$ as in
Lemma~\ref{lem:fock}, choose $N$ with
$\sum_{n>N}\|v_n\|^2<\varepsilon/2$ and then $m$ such that
$\langle v_n,\pi(\tau_{ij})^{\otimes n}v_n\rangle\leq
c_{ij}^n\|v_n\|^2+\varepsilon/(2N)$ for $n\leq N$ and $i,j>m$
(Lemma~\ref{lem:tensor}). Since $c_{ij}^n\leq c_{ij}$ and the terms
with $n>N$ are at most $\|v_n\|^2$, Lemma~\ref{lem:fock} gives the
claim.
\end{proof}

Part (b) concerns \emph{all} mean-zero functions, and therefore
survives any conjugacy of actions; part (a) shows that the bound is
attained on the first chaos $\omega(\VV)$.

\subsection{Proof of Theorem~\ref{thm:E}}\label{sec:proofE}
Let $X,X'$ be Hilbertian spaces with metrics $d,d'$, reference
sequences $\bx=(x_i)$, $\by=(y_j)$, and coefficients $c_{ij}$,
$c'_{ij}$; primes refer to $X'$.

\begin{lemma}[Matching]\label{lem:matching}
If $\varphi:X\to X'$ is a distance-preserving bijection, there is
$\theta\in\Sym(\NN)$ with
$\sum_id'(\varphi(x_i),y_{\theta(i)})^2<\infty$.
\end{lemma}
\begin{proof}
The sequences $a_i=\varphi(x_i)$ and $(y_j)$ are dense in $X'$ with
every term repeated infinitely often, so every ball meets both outside
any finite set of indices. Build finite partial injections
$\theta_0\subseteq\theta_1\subseteq\cdots$: at odd steps $k$ take the
least $i$ outside the domain and some $j$ outside the range with
$d'(a_i,y_j)<2^{-k}$; at even steps take the least $j$ outside the
range and some $i$ outside the domain with $d'(a_i,y_j)<2^{-k}$. Then
$\theta=\bigcup_k\theta_k$ is a bijection and the sum is at most
$\sum_k4^{-k}$.
\end{proof}

\begin{proposition}\label{prop:forward}
If $X$ and $X'$ are isometric, there are $\theta\in\Sym(\NN)$ and an
orthogonal operator $U:\HH_X\to\HH_{X'}$ with
$U\pi_X(s)=\pi_{X'}(\theta s\theta^{-1})U$ for $s\in S$. In particular
$\Gau_X\simAut\Gau_{X'}$, with $\delta=\Ad(\theta)$.
\end{proposition}
\begin{proof}
Let $\varphi,\theta$ be as in Lemma~\ref{lem:matching}, and define
$\Phi(q)_{\theta(i)}=\varphi(q_i)$: the isometry is applied to every
term and the terms are relabeled by $\theta$. By the triangle
inequality,
$\sum_jd'(\Phi(q)_j,y_j)^2\leq2\sum_id(q_i,x_i)^2+
2\sum_id'(\varphi(x_i),y_{\theta(i)})^2<\infty$, so $\Phi$ maps $\Lt$
into $\Ltp$, with inverse $\Psi(q')_i=\varphi^{-1}(q'_{\theta(i)})$
(same estimate), and $d_2'(\Phi q,\Phi q')=d_2(q,q')$. Moreover
$\Phi(sq)_j=\varphi(q_{s^{-1}\theta^{-1}(j)})
=((\theta s\theta^{-1})\Phi(q))_j$. Fact~\ref{fact:kernel}(a) gives
$U$ with $U\xi_q=\xi'_{\Phi(q)}$, which intertwines as claimed; the
Gaussian functor (Section~\ref{sec:gauss}) gives \eqref{eq:simaut}
with $\delta=\Ad(\theta)$.
\end{proof}

The next lemma is used in Proposition~\ref{prop:backward} and in
Corollary~\ref{cor:actions}.

\begin{lemma}[Recovering the space]\label{lem:recover}
If $\theta\in\Sym(\NN)$ satisfies
\begin{equation}\label{eq:cagree}
   c_{ij}-c'_{\theta(i)\theta(j)}\longrightarrow0\qquad
   \text{as }\min(i,j)\to\infty,
\end{equation}
then $X$ and $X'$ are isometric.
\end{lemma}
\begin{proof}
Since $\theta$ is a bijection, $\min(i,j)\to\infty$ if and only if
$\min(\theta(i),\theta(j))\to\infty$. For $x\in X$, call a sequence of
distinct indices $(i_k)$ \emph{$x$-admissible} if $x_{i_k}\to x$; such
sequences exist by density and repetition (even for isolated $x$), and
$i_k\to\infty$. If $(i_k)$, $(j_k)$ are $x$-admissible, then along $k$
with $i_k\neq j_k$ we have $c_{i_kj_k}\to1$, so
$c'_{\theta(i_k)\theta(j_k)}\to1$ by \eqref{eq:cagree} and
$d'(y_{\theta(i_k)},y_{\theta(j_k)})\to0$. Applied to subsequences of
one admissible sequence, this shows that $(y_{\theta(i_k)})_k$ is
Cauchy, and its limit $\varphi(x)$ in the complete space $X'$ does not
depend on the admissible sequence. If $x\neq x^*$ and $(i_k)$, $(j_k)$
are $x$- and $x^*$-admissible, then $c_{i_kj_k}\to e^{-2d(x,x^*)^2}>0$,
so $c'_{\theta(i_k)\theta(j_k)}$ has the same limit and, as
$t\mapsto(-\frac12\log t)^{1/2}$ is continuous on $(0,1]$,
$d'(\varphi(x),\varphi(x^*))=d(x,x^*)$. With the roles exchanged and
$\theta^{-1}$ in place of $\theta$ we get a distance-preserving map
$\psi:X'\to X$ with $\psi(y)=\lim_kx_{\theta^{-1}(j_k)}$ for
$y$-admissible $(j_k)$; then $\theta^{-1}(j_k)$ is
$\psi(y)$-admissible and $\varphi(\psi(y))=\lim_ky_{j_k}=y$. So
$\varphi$ is onto.
\end{proof}

\begin{proposition}\label{prop:backward}
Let $\KK,\KK'$ be nonzero separable real Hilbert spaces. If\/
$\Gau_X^\KK\simAut\Gau_{X'}^{\KK'}$, then $X$ and $X'$ are isometric.
\end{proposition}
\begin{proof}
Let $T$ and $\delta$ satisfy \eqref{eq:simaut}. By
Lemma~\ref{lem:aut}, $\delta=\Ad(\theta)$ with $\theta\in\Sym(\NN)$,
so $\delta(\tau_{ij})=\tau_{\theta(i)\theta(j)}$. Since $\theta$ is a
bijection, $\min(\theta(i),\theta(j))\to\infty$ as
$\min(i,j)\to\infty$. The orthogonal operator $U_Tf=f\circ T^{-1}$
maps $L^2_0(\Omega)$ onto $L^2_0(\Omega')$, and
$U_T\kappa(s)=\kappa'(\delta s)U_T$. Fix a unit vector
$\eta\in\HH_X\otimes\KK$ and put $f=\omega(\eta)$. By
Proposition~\ref{prop:chaos}(a) for $X$ and
Proposition~\ref{prop:chaos}(b) for $X'$, applied to the fixed unit
vector $U_Tf\in L^2_0(\Omega')$,
\[
  c_{ij}+o(1)=\langle f,\kappa(\tau_{ij})f\rangle
   =\langle U_Tf,\kappa'(\tau_{\theta(i)\theta(j)})U_Tf\rangle
   \leq c'_{\theta(i)\theta(j)}+o(1).
\]
The same argument with $T^{-1}$ and $\delta^{-1}=\Ad(\theta^{-1})$
gives $c'_{kl}\leq c_{\theta^{-1}(k)\theta^{-1}(l)}+o(1)$ as
$\min(k,l)\to\infty$. Hence \eqref{eq:cagree}, and
Lemma~\ref{lem:recover} applies.
\end{proof}

This completes the proof of Theorem~\ref{thm:E} (see the end of
Section~\ref{sec:tensor}). The same argument applies to
representations. Recall that $\pi_{X,\CC}$ denotes the complexification
of the tensor representation, a unitary representation of $S$ on
$(\HH_X)_\CC$.

\begin{corollary}\label{cor:reps}
For Hilbertian spaces $X,X'$, with any choice of reference sequences,
the following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $X$ and $X'$ are isometric;
\item[\textup{(ii)}] $\pi_X$ and $\pi_{X'}\circ\delta$ are
orthogonally equivalent for some $\delta\in\Aut(S)$;
\item[\textup{(iii)}] $\pi_{X,\CC}$ and $\pi_{X',\CC}\circ\delta$ are
unitarily equivalent for some $\delta\in\Aut(S)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i)$\Rightarrow$(ii) is Proposition~\ref{prop:forward}, and
(ii)$\Rightarrow$(iii) holds because an orthogonal equivalence extends
to a unitary equivalence of the complexifications. For
(iii)$\Rightarrow$(i), let $W$ be a unitary operator with
$W\pi_{X,\CC}(s)=\pi_{X',\CC}(\delta(s))W$, and let
$\delta=\Ad(\theta)$ (Lemma~\ref{lem:aut}). With the real part of its
inner product, $(\HH_X)_\CC$ is the real Hilbert space
$\HH_X\otimes\RR^2$, on which $\pi_{X,\CC}$ is
$\pi_X\otimes\mathrm{id}_{\RR^2}$, and $W$ is orthogonal. So we are in
the situation of Section~\ref{sec:swap} with $\KK=\RR^2$ for both
spaces. Fix a unit vector $\eta\in\HH_X\otimes\RR^2$. By
Lemma~\ref{lem:tensor} with $n=1$, applied to $\eta$ and to the unit
vector $W\eta$,
\[
  c_{ij}+o(1)=\langle\eta,\pi(\tau_{ij})\eta\rangle
   =\langle W\eta,\pi'(\tau_{\theta(i)\theta(j)})W\eta\rangle
   =c'_{\theta(i)\theta(j)}+o(1)
\]
as $\min(i,j)\to\infty$, where
$\pi=\pi_X\otimes\mathrm{id}_{\RR^2}$ and
$\pi'=\pi_{X'}\otimes\mathrm{id}_{\RR^2}$. This is \eqref{eq:cagree},
and Lemma~\ref{lem:recover} applies.
\end{proof}

\section{From pmp actions to \texorpdfstring{$\mathrm{II}_1$}{II1}
factors}\label{sec:F}

This section proves Theorem~\ref{thm:F}. Let $\Gamma_1=\PSL(n,\ZZ)$,
$\Sigma=\langle u\rangle$, $L=S\times\langle\zeta\rangle$,
$\Gamma_2=\Sigma\times L$ and $\Gamma=\Gamma_1*_\Sigma\Gamma_2$ be as
in \eqref{eq:Gamma} (cf.\ \cite[Examples~6.8 and~6.9]{PV10}).

\subsection{Coinduction}\label{sec:coinduction}
After discarding an invariant null set, a pmp action of a countable
group is a Borel action by measure preserving Borel automorphisms. Let
$\alpha$ be a pmp action of $S$ on a standard nonatomic probability
space $(B,\mu)$ and $\tilde\alpha(s\zeta^k)=\alpha(s)$ its extension
to $L$. The coinduced action $\Ind(\alpha)$ is left translation on
equivariant functions:
\[
   Y_\alpha=\bigl\{F:\Gamma\to B\ :\
   F(\gamma l)=\tilde\alpha(l)^{-1}F(\gamma)
   \ (\gamma\in\Gamma,\ l\in L)\bigr\},
   \qquad (\gamma\cdot F)(\gamma')=F(\gamma^{-1}\gamma').
\]
For a transversal $\T$ of\/ $\Gamma/L$, $F\mapsto(F(t))_{t\in\T}$ is a
Borel bijection $Y_\alpha\to B^\T$ (with inverse
$F(tl)=\tilde\alpha(l)^{-1}b_t$), and $\nu_\alpha$ is the measure
corresponding to $\mu^\T$; it does not depend on $\T$, since another
transversal $\{tl_t\}$ changes each coordinate by the measure
preserving map $\tilde\alpha(l_t)^{-1}$. In words: $Y_\alpha$ has one
independent coordinate with law $\mu$ for each coset of $L$. For
$P\subseteq\Gamma/L$ let $\mathcal B_P$ be the $\sigma$-algebra
generated by the maps $F\mapsto F(\gamma)$, $\gamma L\in P$; then
$\mathcal B_P$ and $\mathcal B_{P'}$ are independent when $P\cap
P'=\varnothing$, and $\gamma$ maps $\mathcal B_P$ onto $\mathcal
B_{\gamma P}$, so $\Ind(\alpha)$ is measure preserving. We put
$M(\alpha)=L^\infty(Y_\alpha,\nu_\alpha)\rtimes\Gamma$. In the
coordinates of a section, $\Ind(\alpha)$ is the coinduced action of
\cite[Section~6.2]{PV10}.

Since $\Sigma$ commutes with $L$, for $\sigma,\sigma'\in\Sigma$ and
$s\in S$,
\begin{equation}\label{eq:basecoord}
   (s\cdot F)(\sigma)=\alpha(s)F(\sigma),\qquad
   (\zeta\cdot F)(\sigma)=F(\sigma),\qquad
   (\sigma'\cdot F)(\sigma)=F(\sigma'^{-1}\sigma),
\end{equation}
because $F(s^{-1}\sigma)=F(\sigma s^{-1})=\alpha(s)F(\sigma)$. The
cosets $\sigma L$, $\sigma\in\Sigma$, are distinct and are exactly the
cosets in $\Gamma_2/L$. Hence the restriction map
\[
   \res_\alpha:Y_\alpha\to B^\Sigma,\qquad
   \res_\alpha(F)=(F(\sigma))_{\sigma\in\Sigma},
\]
carries $\nu_\alpha$ to $\mu^\Sigma$, generates $\mathcal
B_{\Gamma_2/L}$, and is $\Gamma_2$-equivariant when $\Sigma$ shifts
$B^\Sigma$, $\zeta$ acts trivially, and $S$ acts diagonally, that is,
by $\alpha^{\otimes\ZZ}$ after identifying $\Sigma$ with $\ZZ$. Let
$A_\alpha=\{f\circ\res_\alpha:f\in L^\infty(B^\Sigma)\}$.

\subsection{Group theory}
In Lemma~\ref{lem:grp}, (b) serves Lemma~\ref{lem:factor} (Bernoulli
structure, freeness), (c) Lemma~\ref{lem:zfix} (ergodicity), (d)
Lemma~\ref{lem:pv}, and (a), (e) the proof of Theorem~\ref{thm:F}. We
use the Bass--Serre tree of\/ $\Gamma$ \cite[Chapter~I]{Ser80}: its
vertices are the cosets $g\Gamma_1$, $g\Gamma_2$, its edges the cosets
$g\Sigma$, joining $g\Gamma_1$ to $g\Gamma_2$; $\Gamma$ acts by left
translation, and the stabilizer of $g\Gamma_i$, $g\Sigma$ is
$g\Gamma_ig^{-1}$, $g\Sigma g^{-1}$. An element fixing two vertices
fixes the geodesic between them. We write $Z(x)$ for the centralizer
in $\Gamma$ of an element $x$.

\begin{lemma}\label{lem:tree}\leavevmode
\begin{enumerate}
\item[(a)] If $g\notin\Gamma_2$, then
$\Gamma_2\cap g\Gamma_2g^{-1}\subseteq\Sigma$.
\item[(b)] $\Gamma_1\cap g\Gamma_2g^{-1}\subseteq g\Sigma g^{-1}$ for
every $g\in\Gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) An element of\/ $\Gamma_2\cap g\Gamma_2g^{-1}$ fixes the distinct
vertices $\Gamma_2$, $g\Gamma_2$, hence the first edge $\gamma\Sigma$
($\gamma\in\Gamma_2$) of the geodesic between them, whose stabilizer is
$\gamma\Sigma\gamma^{-1}=\Sigma$ because $\Sigma\lhd\Gamma_2$. (b) An
element of\/ $\Gamma_1\cap g\Gamma_2g^{-1}$ fixes the last edge
$g\gamma\Sigma$ ($\gamma\in\Gamma_2$) of the geodesic from $\Gamma_1$
to $g\Gamma_2$, with stabilizer $g\Sigma g^{-1}$.
\end{proof}

\begin{lemma}\label{lem:grp}\leavevmode
\begin{enumerate}
\item[(a)] $L\cap gLg^{-1}=\{e\}$ for $g\notin\Gamma_2$, and
$Z(c)\subseteq\Gamma_2$ for every $c\in L\setminus\{e\}$.
\item[(b)] $\Gamma_1$ acts freely on $\Gamma/L$, and every
$\gamma\neq e$ moves some coset of $L$.
\item[(c)] If $c=u^a\zeta^b$ with $a\neq0$, every
$\langle c\rangle$-orbit on $\Gamma/L$ is infinite. If $k\neq0$,
$\zeta^k$ fixes the cosets in $\Gamma_2/L$, and all its other orbits
are infinite.
\item[(d)] $\Gamma$ has no nontrivial finite normal subgroup.
\item[(e)] Every $\delta_S\in\Aut(S)$ extends to
$\delta\in\Aut(\Gamma)$ with $\delta|_{\Gamma_1}=\mathrm{id}$ and
$\delta(\sigma s\zeta^k)=\sigma\,\delta_S(s)\,\zeta^k$ on $\Gamma_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $L\cap gLg^{-1}\subseteq\Gamma_2\cap g\Gamma_2g^{-1}\cap L\subseteq
\Sigma\cap L=\{e\}$ by Lemma~\ref{lem:tree}(a). If $xcx^{-1}=c$, then
$c\in L\cap xLx^{-1}$, so $x\in\Gamma_2$.

(b) If $h\in\Gamma_1$ fixes $gL$, then $h\in\Gamma_1\cap gLg^{-1}
\subseteq g(\Sigma\cap L)g^{-1}=\{e\}$ by Lemma~\ref{lem:tree}(b).
For the second claim take $g\in\Gamma_1\setminus\Sigma$; then
$g\notin\Gamma_2$ and $\bigcap_\gamma\gamma L\gamma^{-1}\subseteq
L\cap gLg^{-1}=\{e\}$.

(c) Let $c\in\Sigma\times\langle\zeta\rangle$, the center of\/
$\Gamma_2$, and $m\neq0$. For $g\in\Gamma_2$, $c^mgL=gL$ if and only
if $c^m\in L$. For $g\notin\Gamma_2$, $c^mgL=gL$ means
$g^{-1}c^mg\in L\cap g^{-1}\Gamma_2g\subseteq\Sigma\cap L=\{e\}$
(Lemma~\ref{lem:tree}(a)), so $c^m=e$. Now $(u^a\zeta^b)^m\in L$ if
and only if $am=0$.

(d) Let $x$ lie in a finite normal subgroup. Its centralizer $Z(x)$
has finite index, so it contains some $\zeta^m$, $m\geq1$, and some
$g\in\Gamma_1\setminus\Sigma$ (otherwise $Z(x)\cap\Gamma_1\subseteq
\Sigma\cong\ZZ$ would have finite index in $\Gamma_1$, which contains
$\ZZ^2$, e.g.\ the images of $1+kE_{1n}+lE_{1,n-1}$). By (a),
$x\in Z(\zeta^m)\subseteq\Gamma_2$ and $x\in Z(g\zeta^mg^{-1})
\subseteq g\Gamma_2g^{-1}$, so $x\in\Sigma$ by
Lemma~\ref{lem:tree}(a); as $x$ has finite order, $x=e$.

(e) The maps $\mathrm{id}_{\Gamma_1}$ and $\mathrm{id}_\Sigma\times
\delta_S\times\mathrm{id}_{\langle\zeta\rangle}$ agree on $\Sigma$ and
define an endomorphism of\/ $\Gamma$; $\delta_S^{-1}$ gives its
inverse.
\end{proof}

\subsection{Freeness, ergodicity and rigidity}
The next lemma detects, from the dynamics, finite orbits on
$\Gamma/L$.

\begin{lemma}\label{lem:bernoulli}
Let $h\in\Gamma$ and let $P\subseteq\Gamma/L$ be nonempty,
$h$-invariant, with only infinite $\langle h\rangle$-orbits. Then
$Y_\alpha$ is the product of the $h$-invariant factors $\mathcal B_P$
and $\mathcal B_{P^c}$, and $h$ acts on $\mathcal B_P$ as a Bernoulli
shift with nontrivial base, hence ergodically. If all
$\langle h\rangle$-orbits on $\Gamma/L$ are infinite,
$\Ind(\alpha)(h)$ is ergodic.
\end{lemma}
\begin{proof}
Let the cosets $rL$, $r\in\mathcal R$, represent the
$\langle h\rangle$-orbits in $P$. Then $\{h^mr:m\in\ZZ,\
r\in\mathcal R\}$, together with a transversal of $P^c$, is a
transversal of\/ $\Gamma/L$, and in these coordinates
$(h\cdot F)(h^mr)=F(h^{m-1}r)$ is the shift of\/
$(B^{\mathcal R})^\ZZ$.
\end{proof}

\begin{lemma}\label{lem:factor}
$\Ind(\alpha)$ is free and ergodic, its restriction to $\Gamma_1$ is a
generalized Bernoulli action
$\Gamma_1\curvearrowright(B,\mu)^{\Gamma/L}$ with infinite $\Gamma_1$-
and $\Sigma$-orbits on $\Gamma/L$, and $M(\alpha)$ is a
$\mathrm{II}_1$ factor.
\end{lemma}
\begin{proof}
\emph{Bernoulli.} Let $\mathcal R$ represent the double cosets
$\Gamma_1\backslash\Gamma/L$. By Lemma~\ref{lem:grp}(b) every coset is
$\gamma rL$ for a unique $(\gamma,r)\in\Gamma_1\times\mathcal R$, so
$\phi(\gamma rL)=\gamma r$ is a section with
$\phi(\gamma i)=\gamma\phi(i)$ for $\gamma\in\Gamma_1$, and in the
coordinates $b_i=F(\phi(i))$ we get
$(\gamma\cdot b)_i=b_{\gamma^{-1}i}$. The $\Gamma_1$- and
$\Sigma$-orbits are infinite since $\Gamma_1\supseteq\Sigma$ acts
freely.

\emph{Ergodic.} By Lemma~\ref{lem:grp}(c), $u$ has only infinite
orbits on $\Gamma/L$, so Lemma~\ref{lem:bernoulli} applies.

\emph{Free.} Let $\gamma\neq e$; by Lemma~\ref{lem:grp}(b) there is
$\gamma'$ with $\gamma^{-1}\gamma'L\neq\gamma'L$. If $\gamma F=F$, then
$F(\gamma^{-1}\gamma')=F(\gamma')$; writing
$\gamma^{-1}\gamma'=t_1l_1$, $\gamma'=t_2l_2$ with $t_1\neq t_2$ in
$\T$, this is $b_{t_2}=\tilde\alpha(l_2l_1^{-1})b_{t_1}$ for two
independent coordinates with nonatomic law $\mu$, an event of
probability $0$. Fact~\ref{fact:crossed}(a) applies as $Y_\alpha$ is
nonatomic.
\end{proof}

\begin{fact}[Popa--Vaes {\cite[Theorem~6.7(1), p.~26, and Lemma~6.5,
p.~25]{PV10}}]\label{fact:pv}
Let $\Gamma_1,\Gamma_2$ be countable groups with a common infinite
amenable subgroup $\Sigma$, proper and normal in $\Gamma_2$, such that
$\bigcap_ig_i\Sigma g_i^{-1}$ is finite for some
$g_1,\dots,g_k\in\Gamma_1$, and let $\Gamma=\Gamma_1*_\Sigma\Gamma_2$.
Assume $\Gamma_1$ has a nonamenable normal subgroup $N$ with the
relative property (T). Let $\Gamma\curvearrowright(Y,\nu)$ be a free
ergodic pmp action whose restriction to $\Gamma_1$ is a generalized
Bernoulli action $\Gamma_1\curvearrowright(Y_0,\nu_0)^I$ with $N\cdot
i$ and $\Sigma\cdot i$ infinite for all $i\in I$. If\/
$\Lambda\curvearrowright(Y',\nu')$ is a free ergodic pmp action of a
countable group and $L^\infty(Y)\rtimes\Gamma$ is isomorphic to the
amplification $(L^\infty(Y')\rtimes\Lambda)^t$ for some $t>0$, then,
among other conclusions, $\Lambda\curvearrowright Y'$ is induced from
an action of a finite index subgroup $\Lambda_0$ on $Y'_0\subseteq
Y'$, and there are a finite normal subgroup $\Gamma_0\lhd\Gamma$, an
isomorphism $\delta:\Gamma/\Gamma_0\to\Lambda_0$ and a measure space
isomorphism $\Delta:Y/\Gamma_0\to Y'_0$ with
$\Delta(gy)=\delta(g)\Delta(y)$, and
$t=|\Gamma_0|/[\Lambda:\Lambda_0]$.
\end{fact}

(By \cite[Theorem~6.7]{PV10} ``all actions appearing in the theorem
satisfy the conclusions of Lemma~6.5'', of which we state a part; the
proof uses \cite[Theorem~5.2]{PV10} and \cite[Theorem~0.1]{Pop07}.)

\begin{lemma}\label{lem:pv}
$\Ind(\alpha)$ is W$^*$-superrigid.
\end{lemma}
\begin{proof}
We check the hypotheses of Fact~\ref{fact:pv}. The group
$\Sigma\cong\ZZ$ is amenable, normal and proper in $\Gamma_2$. Let
$g_0\in\Gamma_1$ be the image of the matrix which maps $e_1$ to $e_n$,
$e_n$ to $-e_1$, and fixes the other vectors $e_k$ of the standard
basis; it is orthogonal with determinant $1$, and conjugates
$1+E_{1n}$ to $1-E_{n1}$, so $\Sigma\cap g_0\Sigma g_0^{-1}=\{e\}$.
The group $\PSL(n,\ZZ)$, $n\geq3$, has property (T), as a quotient of\/
$\mathrm{SL}(n,\ZZ)$, and is infinite, hence nonamenable
\cite[Chapter~1]{BHV08}; take $N=\Gamma_1$. The Bernoulli condition is
Lemma~\ref{lem:factor}. Now let
$M(\alpha)\cong L^\infty(Y')\rtimes\Lambda$ ($t=1$). By
Lemma~\ref{lem:grp}(d), $\Gamma_0=\{e\}$, so
$[\Lambda:\Lambda_0]=1$, $Y'_0=Y'$, $\delta:\Gamma\to\Lambda$ is an
isomorphism and $\Delta$ conjugates the actions;
$\Delta_*\nu_\alpha$ is an invariant probability measure equivalent to
$\nu'$, so its density is invariant, hence $1$ by ergodicity.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:F}}

\begin{lemma}\label{lem:zfix}\leavevmode
\begin{enumerate}
\item[(a)] For $k\neq0$, the $\Ind(\alpha)(\zeta^k)$-invariant
functions in $L^\infty(Y_\alpha)$ are exactly those in $A_\alpha$; in
particular $\Ind(\alpha)(\zeta^k)$ is not ergodic.
\item[(b)] $\Ind(\alpha)(u^a\zeta^b)$ is ergodic if $a\neq0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemmas~\ref{lem:grp}(c) and~\ref{lem:bernoulli} with
$P=\Gamma/L\setminus\Gamma_2/L$ (nonempty, as $\Gamma\neq\Gamma_2$),
$Y_\alpha=B^\Sigma\times Z$, where the first factor is given by
$\res_\alpha$, and $\zeta^k$ acts trivially on $B^\Sigma$ by
\eqref{eq:basecoord} and ergodically on $Z$. By Fubini an invariant
function $f(b,z)$ is, for a.e.\ $b$, constant in $z$. Conversely
$A_\alpha$ is invariant, and contains nonconstant functions as $\mu$
is nonatomic. (b) Lemmas~\ref{lem:grp}(c) and~\ref{lem:bernoulli}.
\end{proof}

\begin{lemma}\label{lem:transport}
Let $\delta\in\Aut(\Gamma)$ with $\delta(L)=L$, and let $T_0:B\to B'$
be a measure preserving isomorphism with
$T_0\circ\tilde\alpha(l)=\tilde\beta(\delta(l))\circ T_0$ for $l\in
L$, everywhere (after discarding invariant null sets, which changes
$Y_\alpha$, $Y_\beta$ only by null sets). Then
$\Theta(F)=T_0\circ F\circ\delta^{-1}$ is a measure preserving
isomorphism $Y_\alpha\to Y_\beta$ with
$\Theta(\gamma\cdot F)=\delta(\gamma)\cdot\Theta(F)$, and
$M(\alpha)\cong M(\beta)$.
\end{lemma}
\begin{proof}
The map $\Theta$ relabels the cosets through $\delta$ and applies
$T_0$ to each coordinate. With $m=\delta^{-1}(l)$,
\[
\Theta(F)(\gamma l)=T_0\tilde\alpha(m)^{-1}F(\delta^{-1}(\gamma))
=\tilde\beta(l)^{-1}\Theta(F)(\gamma),\quad
\Theta(\gamma\cdot F)(\gamma')
=T_0F\bigl(\delta^{-1}(\delta(\gamma)^{-1}\gamma')\bigr),
\]
so $\Theta(F)\in Y_\beta$ and
$\Theta(\gamma\cdot F)=\delta(\gamma)\cdot\Theta(F)$. In the
coordinates of transversals $\T$ and $\delta(\T)$, $\Theta$ is
$(b_t)_t\mapsto(T_0b_t)_{\delta(t)}$, which is measure preserving.
Apply Fact~\ref{fact:crossed}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
By Lemma~\ref{lem:factor}, $M(\alpha)$ is a $\mathrm{II}_1$ factor; it
is separable, that is, has separable predual, because it acts on the
separable Hilbert space $L^2(Y_\alpha)\otimes\ell^2(\Gamma)$.

\emph{First implication.} Let $T_0\alpha(s)=\beta(\delta_S(s))T_0$, and
let $\delta$ extend $\delta_S$ as in Lemma~\ref{lem:grp}(e). Then
$\delta(s\zeta^k)=\delta_S(s)\zeta^k$, so
$T_0\tilde\alpha(l)=\tilde\beta(\delta(l))T_0$; apply
Lemma~\ref{lem:transport}.

\emph{Second implication.} By Lemmas~\ref{lem:factor}
and~\ref{lem:pv} there are $\delta\in\Aut(\Gamma)$ and a measure
preserving isomorphism $\Theta:Y_\alpha\to Y_\beta$ with
$\Theta(\gamma\cdot F)=\delta(\gamma)\cdot\Theta(F)$; $\Theta^{-1}$
does the same with $\delta^{-1}$, so all statements below hold
symmetrically.

\emph{Step 1: $\delta(\Gamma_2)$ is conjugate to $\Gamma_2$.} By
Lemma~\ref{lem:zfix}(a), $\Ind(\alpha)(\zeta)$ is not ergodic, hence
neither is its conjugate $\Ind(\beta)(\delta(\zeta))$, and by (the
contrapositive of) Lemma~\ref{lem:bernoulli} $\delta(\zeta)$ has a
finite orbit: some $\lambda=\delta(\zeta)^m$, $m\geq1$, fixes a coset
$\gamma_1L$ ($\lambda\neq e$ as $\zeta$, hence $\delta(\zeta)$, has
infinite order), i.e.\
$\gamma_1^{-1}\lambda\gamma_1\in L\setminus\{e\}$. As $\zeta$ is
central in $\Gamma_2$, Lemma~\ref{lem:grp}(a) gives
$\delta(\Gamma_2)\subseteq Z(\lambda)\subseteq\gamma_1\Gamma_2
\gamma_1^{-1}$. Symmetrically
$\delta^{-1}(\Gamma_2)\subseteq\gamma_2\Gamma_2\gamma_2^{-1}$, so with
$\gamma_0=\delta(\gamma_2)$ and $g=\gamma_0\gamma_1$,
$\Gamma_2\subseteq\gamma_0\delta(\Gamma_2)\gamma_0^{-1}\subseteq
g\Gamma_2g^{-1}$. If $g\notin\Gamma_2$, Lemma~\ref{lem:tree}(a) would
give $\Gamma_2\subseteq\Sigma$, which is absurd; so $g\in\Gamma_2$,
the inclusions are equalities, and
$\delta(\Gamma_2)=\gamma_0^{-1}\Gamma_2\gamma_0$. Replacing $\delta$
by $\Ad(\gamma_0)\circ\delta$ and $\Theta$ by $\gamma_0\cdot\Theta$,
we may assume $\delta(\Gamma_2)=\Gamma_2$.

\emph{Step 2: $\delta$ on $\Gamma_2$.} The automorphism $\delta$
preserves the center $\Sigma\times\langle\zeta\rangle\cong\ZZ^2$ of\/
$\Gamma_2$ ($S$ is centerless). For $s\in S$ write
$\delta(s)=c(s)\delta_S(s)$ with
$c(s)\in\Sigma\times\langle\zeta\rangle$ and $\delta_S(s)\in S$; both
$c$ and $\delta_S$ are homomorphisms, and $c$ is trivial because $S$
is generated by involutions and $\Sigma\times\langle\zeta\rangle$ is
torsion-free. So $\delta(S)\subseteq S$, likewise
$\delta^{-1}(S)\subseteq S$, and $\delta_S=\delta|_S\in\Aut(S)$. Write
$\delta(\zeta)=u^a\zeta^b$; if $a\neq0$, $\Ind(\beta)(\delta(\zeta))$
would be ergodic (Lemma~\ref{lem:zfix}(b)), contrary to Step~1. So
$\delta(\zeta)=\zeta^b$, $b\neq0$.

\emph{Step 3: the fixed algebras.} A function $f$ is
$\Ind(\beta)(\zeta^b)$-invariant if and only if $f\circ\Theta$ is
$\Ind(\alpha)(\zeta)$-invariant, so
$\{f\circ\Theta:f\in A_\beta\}=A_\alpha$ by Lemma~\ref{lem:zfix}(a).
By von Neumann's point realization theorem the resulting isomorphism
$L^\infty(B'^\Sigma)\to L^\infty(B^\Sigma)$ is implemented by a measure
preserving isomorphism $\Theta_0:B^\Sigma\to B'^\Sigma$ with
$\res_\beta\circ\Theta=\Theta_0\circ\res_\alpha$ a.e.

\emph{Step 4: conclusion.} For $s\in S$, by the equivariance of\/
$\res_\alpha$, $\res_\beta$ and $\delta(s)=\delta_S(s)$,
$\Theta_0(\res_\alpha(sF))=\res_\beta(\delta_S(s)\Theta(F))
=\delta_S(s)\cdot\Theta_0(\res_\alpha(F))$. Since
$(\res_\alpha)_*\nu_\alpha=\mu^\Sigma$ and $S$ acts on $B^\Sigma$,
$B'^\Sigma$ by $\alpha^{\otimes\ZZ}$, $\beta^{\otimes\ZZ}$, this says
$\alpha^{\otimes\ZZ}\simAut\beta^{\otimes\ZZ}$.
\end{proof}

In particular $M(\alpha)\cong M(\beta)$ if and only if
$\alpha\simAut\beta$ when $\alpha\cong\alpha^{\otimes\ZZ}$ and
$\beta\cong\beta^{\otimes\ZZ}$, e.g.\ for
$\alpha=\alpha_0^{\otimes\NN}$, $\beta=\beta_0^{\otimes\NN}$. We do
not know whether the second implication of Theorem~\ref{thm:F} holds
with $\alpha,\beta$ in place of
$\alpha^{\otimes\ZZ},\beta^{\otimes\ZZ}$.

\subsection{Amplifications}\label{sec:amp}
The theorem of Popa and Vaes also controls isomorphisms onto
amplifications (Section~\ref{sec:gms}). We use this for the
$\mathrm{II}_\infty$ case of Theorem~\ref{thm:C}.

\begin{proposition}\label{prop:amp}
Let $\alpha,\beta$ be pmp actions of $S$ on standard nonatomic
probability spaces, and let $t>0$. If\/ $M(\alpha)\cong M(\beta)^t$,
then $t=1$. Consequently
$M(\alpha)\mathbin{\bar\otimes}B(\ell^2(\NN))\cong
M(\beta)\mathbin{\bar\otimes}B(\ell^2(\NN))$ if and only if\/
$M(\alpha)\cong M(\beta)$, and the fundamental group of\/ $M(\alpha)$
is trivial.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:factor} and the verification in the proof of
Lemma~\ref{lem:pv}, the action $\Ind(\alpha)$ satisfies the hypotheses
of Fact~\ref{fact:pv}, and $\Ind(\beta)$ is a free ergodic pmp action
of the countable group $\Gamma$. Fact~\ref{fact:pv}, applied with
$\Lambda=\Gamma$, gives a finite normal subgroup $\Gamma_0\lhd\Gamma$
and a subgroup $\Lambda_0\leq\Gamma$ of finite index with
$t=|\Gamma_0|/[\Gamma:\Lambda_0]$. By Lemma~\ref{lem:grp}(d),
$\Gamma_0=\{e\}$, so $t=1/[\Gamma:\Lambda_0]\leq1$. Since
$M(\beta)\cong M(\alpha)^{1/t}$, the same argument with the roles of
$\alpha$ and $\beta$ exchanged gives $1/t\leq1$. Hence $t=1$. The
second assertion follows, because an isomorphism of the stabilizations
gives $M(\alpha)\cong M(\beta)^t$ for some $t>0$
(Section~\ref{sec:gms}); the third is the case $\beta=\alpha$.
\end{proof}

For the application we use the two-sided form of the proposition:
triviality of the fundamental groups alone would not exclude that two
different factors $M(\alpha)$, $M(\beta)$ are proper amplifications of
one another.

\subsection{Tensor products with amenable factors}\label{sec:full}
For type $\mathrm{III}$ we tensor $M(\alpha)$ with a fixed amenable
factor and need to recover $M(\alpha)$ from the tensor product. A
$\mathrm{II}_1$ factor $M$ with trace $\tau$ and norm
$\|x\|_2=\tau(x^*x)^{1/2}$ is \emph{full} if every bounded sequence
$(x_k)$ in $M$ with $\|x_ky-yx_k\|_2\to0$ for all $y\in M$ satisfies
$\|x_k-\tau(x_k)1\|_2\to0$; that is, if $M$ does not have property
$\Gamma$ of Murray and von Neumann \cite{MvN43}, see
\cite[Corollary~3.8]{Con74}. The following argument is the standard
spectral gap argument, cf.\ \cite{Cho82}.

\begin{lemma}\label{lem:full}
The $\mathrm{II}_1$ factor $M(\alpha)$ is full.
\end{lemma}
\begin{proof}
Write $M=M(\alpha)$, and let $u_g$, $g\in\Gamma$, be its canonical
unitaries.

\emph{Step 1: every $g\in\Gamma\setminus\{e\}$ has infinitely many
conjugates $hgh^{-1}$ with $h\in\Gamma_1$.} Equivalently, the
centralizer of $g$ in $\Gamma_1$ has infinite index in $\Gamma_1$. Let
first $g\in\Gamma_1$, the image of a matrix $A$, and suppose that this
centralizer has finite index. Then for all $i\neq j$ it contains the
image of\/ $1+kE_{ij}$ for some $k>0$, so
$A(1+kE_{ij})A^{-1}=\pm(1+kE_{ij})$; the sign is $+$, as one sees by
taking traces. Hence $A$ commutes with all matrix units $E_{ij}$,
$i\neq j$, and is a scalar matrix, that is, $g=e$. Let now
$g\notin\Gamma_1$. An element $h\in\Gamma_1$ which commutes with $g$
fixes the two distinct vertices $\Gamma_1$ and $g\Gamma_1$ of the
Bass--Serre tree, hence the first edge $\gamma\Sigma$
($\gamma\in\Gamma_1$) of the geodesic between them. So the centralizer
of $g$ in $\Gamma_1$ is contained in the cyclic group
$\gamma\Sigma\gamma^{-1}$, which has infinite index in $\Gamma_1$,
because $\Gamma_1$ contains $\ZZ^2$.

\emph{Step 2: the unitary representation $h\mapsto\Ad(u_h)$ of\/
$\Gamma_1$ on $L^2(M,\tau)$ has no invariant vectors orthogonal to
$1$.} Every $\xi\in L^2(M,\tau)$ has a Fourier expansion
$\xi=\sum_{g\in\Gamma}\xi_gu_g$ with $\xi_g\in L^2(Y_\alpha)$ and
$\|\xi\|_2^2=\sum_g\|\xi_g\|_2^2$, and
$u_h\xi u_h^*=\sum_g(\xi_g\circ h^{-1})u_{hgh^{-1}}$. If $\xi$ is
invariant, then $\|\xi_{hgh^{-1}}\|_2=\|\xi_g\|_2$ for all
$h\in\Gamma_1$, so $\xi_g=0$ for $g\neq e$ by Step~1, and $\xi_e$ is a
$\Gamma_1$-invariant function. By Lemma~\ref{lem:grp}(c) and
Lemma~\ref{lem:bernoulli} the element $u\in\Gamma_1$ acts ergodically
on $Y_\alpha$, so $\xi_e$ is constant.

\emph{Step 3: conclusion.} The group $\Gamma_1$ has property (T)
\cite{BHV08}. By Step~2 there are therefore a finite set
$K\subseteq\Gamma_1$ and $c>0$ such that
$\max_{h\in K}\|u_h\xi u_h^*-\xi\|_2\geq c\|\xi\|_2$ for all
$\xi\in L^2(M,\tau)$ orthogonal to $1$. If\/ $(x_k)$ is a bounded
sequence in $M$ with $\|x_ky-yx_k\|_2\to0$ for all $y\in M$, we apply
this to $\xi=x_k-\tau(x_k)1$ and $y=u_h$, $h\in K$, and obtain
$\|x_k-\tau(x_k)1\|_2\to0$.
\end{proof}

A factor is \emph{amenable} if it is injective, equivalently
hyperfinite. The following fact is a special case of the theorem of
Houdayer, Marrakchi and Verraedt on the uniqueness of McDuff
decompositions; for $\mathrm{II}_1$ factors it goes back to Popa
\cite[Theorem~5.1]{Pop07b}.

\begin{fact}[{\cite[Theorem~E and Definition~6.2]{HMV19}}]
\label{fact:hmv}
Let $M_1,M_2$ be full\/ $\mathrm{II}_1$ factors with separable predual,
and let $P$ be an amenable factor with separable predual which is not
of type~$\mathrm{I}$. If\/ $M_1\mathbin{\bar\otimes}P\cong
M_2\mathbin{\bar\otimes}P$, then
$M_1\mathbin{\bar\otimes}B(\ell^2(\NN))\cong
M_2\mathbin{\bar\otimes}B(\ell^2(\NN))$.
\end{fact}

(In the terminology of \cite{HMV19}, the factor
$\mathcal M=M_2\mathbin{\bar\otimes}P$ is McDuff, since $P$ absorbs
the hyperfinite $\mathrm{II}_1$ factor, and by
\cite[Theorem~E]{HMV19} its decomposition as the tensor product of a
factor which is not McDuff and an amenable factor not of
type~$\mathrm{I}$ is unique up to stable unitary conjugacy. So if\/
$\theta:M_1\mathbin{\bar\otimes}P\to\mathcal M$ is an isomorphism,
there are type~$\mathrm{I}$ factors $F_1,F_2$ with separable predual
and a unitary in
$\mathcal M\mathbin{\bar\otimes}F_1\mathbin{\bar\otimes}F_2$ which
conjugates $\theta(M_1\otimes1)\mathbin{\bar\otimes}F_1$ onto
$M_2\mathbin{\bar\otimes}F_1$. Thus
$M_1\mathbin{\bar\otimes}F_1\cong M_2\mathbin{\bar\otimes}F_1$, and
tensoring with $B(\ell^2(\NN))$ gives the statement.)

\begin{proposition}\label{prop:amenable}
Let $P$ be an amenable factor with separable predual which is not of
type~$\mathrm{I}$, and let $\alpha,\beta$ be pmp actions of $S$ on
standard nonatomic probability spaces. Then
$M(\alpha)\mathbin{\bar\otimes}P\cong M(\beta)\mathbin{\bar\otimes}P$
if and only if\/ $M(\alpha)\cong M(\beta)$.
\end{proposition}
\begin{proof}
If\/ $M(\alpha)\mathbin{\bar\otimes}P\cong
M(\beta)\mathbin{\bar\otimes}P$, then
$M(\alpha)\mathbin{\bar\otimes}B(\ell^2(\NN))\cong
M(\beta)\mathbin{\bar\otimes}B(\ell^2(\NN))$ by
Lemma~\ref{lem:full} and Fact~\ref{fact:hmv}, and
$M(\alpha)\cong M(\beta)$ by Proposition~\ref{prop:amp}. The converse
is clear.
\end{proof}

\section{Borel coding}\label{sec:borel}

It remains to see that the factors $M(\Gau_X)$ can be computed in a
Borel way from codes of the spaces $X$.

\subsection{Codes}\label{sec:coding}
Let $\mathcal M_H\subseteq\RR^{\NN\times\NN}$ be the set of
pseudometrics $z$ on $\NN$ satisfying
$\sum_{a,b\in A}c_ac_bz_{ab}^2\leq0$ for all finite $A\subseteq\NN$ and
real $(c_a)_{a\in A}$ with $\sum_ac_a=0$. It is closed, and by
Schoenberg \cite[Section~3]{Sch38} $z\in\mathcal M_H$ if and only if
the completion $X_z$ of\/ $(\NN,z)$ (modulo $z=0$) is Hilbertian. By
the Kuratowski--Ryll-Nardzewski theorem \cite[Theorem~12.13]{Kec95}
there are Borel maps
$\varsigma_a:F(\mathcal E)\setminus\{\varnothing\}\to\mathcal E$,
$a\in\NN$, with $\{\varsigma_a(K)\}_a$ dense in $K$; then
$K\mapsto z_K$, $z_K(a,b)=\|\varsigma_a(K)-\varsigma_b(K)\|$, reduces
isometry of nonempty closed subsets of $\mathcal E$ to isometry of the
spaces $X_z$ on $\mathcal M_H$. By Fact~\ref{fact:gao},
$E_{\UU(\HH)}$ is Borel reducible to the latter. Fix a surjection
$\varpi:\NN\to\NN$ with infinite fibers, e.g.\
$\varpi(2^{a-1}(2b-1))=a$; for $z\in\mathcal M_H$,
$x_i=[\varpi(i)]$ is a reference sequence of $X_z$ with
$d(x_i,x_j)=z_{\varpi(i)\varpi(j)}$, and defines $\Gau_{X_z}$
(trivial, on a nonatomic space, if $X_z$ is a point;
Theorem~\ref{thm:F} allows this).

\subsection{A fixed model}\label{sec:model}
Let $J$ be the countable set of maps $\psi:\NN\to\NN$ with
$\psi(i)=i$ for all but finitely many $i$, and
$q^\psi=(x_{\psi(i)})_i$: finitely many reference points are moved
onto other reference points. These are exactly the local sequences
with terms in $\{x_j\}$, so the $\xi_{q^\psi}$ are total
(Lemma~\ref{lem:separable}(b)). The group $S$ acts on $J$ by
$s\cdot\psi=\psi\circ s^{-1}$, and $q^{s\cdot\psi}=s\,q^\psi$. The
kernel
\[
   k_z(\psi,\psi')=\langle\xi_{q^\psi},\xi_{q^{\psi'}}\rangle
   =\exp\Bigl(-\sum_{i}
     z_{\varpi(\psi(i))\,\varpi(\psi'(i))}^2\Bigr)
\]
is a finite sum in the exponent, hence continuous in $z$, and
$S$-invariant. Let $\PP_z$ be the centered Gaussian measure on $\RR^J$
with covariance $k_z$ (possibly degenerate), with $S$ acting by
$(s\omega)_\psi=\omega_{s^{-1}\cdot\psi}$. Then
$\xi_{q^\psi}\mapsto\omega_\psi$ makes $(\RR^J,\PP_z)$ a Gaussian
space over $\HH_{X_z}$, and since
$\omega_\psi\circ s^{-1}=\omega_{s\cdot\psi}$ is the variable of\/
$\pi_{X_z}(s)\xi_{q^\psi}$, the shift is $\Gau_{X_z}$
(Fact~\ref{fact:gauss}).

Take $B=\RR^J$ and $\alpha$ the shift. A function $F:\Gamma\to\RR^J$
is a function $f(\psi,\gamma)=F(\gamma)_\psi$ on $J\times\Gamma$, and
$F\in Y_\alpha$ means that $f$ is invariant under the free right
action $(\psi,\gamma)\cdot s\zeta^k=(s^{-1}\cdot\psi,\gamma s\zeta^k)$
of $L$. So $Y_\alpha=\RR^I$ with $I=(J\times\Gamma)/L$, and $\Gamma$
acts by the coordinate permutation induced by
$\gamma\cdot[\psi,\gamma']=[\psi,\gamma\gamma']$. This action is the
same for all $z$; only the measure $\nu_z=\nu_\alpha$ depends on $z$.
It is the centered Gaussian measure with covariance
$K_z([\psi,\gamma],[\psi',\gamma])=k_z(\psi,\psi')$ and
$K_z([\psi,\gamma],[\psi',\gamma'])=0$ if $\gamma L\neq\gamma'L$ (well
defined by $S$-invariance of $k_z$, since
$[\psi,\gamma]=[s^{-1}\cdot\psi,\gamma s]$), and
$M(\Gau_{X_z})=L^\infty(\RR^I,\nu_z)\rtimes\Gamma$.

\subsection{The crossed product}\label{sec:crossed}
For $a\in\QQ^{(I)}$ (finitely supported) let
$e_a(\omega)=\exp(\ii\langle a,\omega\rangle)$, and let
$\mathcal L_z=L^2(\RR^I,\nu_z)\otimes\ell^2(\Gamma)$.

(i) \emph{The $e_a$ generate $L^\infty(\nu_z)$, and the
$e_a\otimes\mathbf 1_\gamma$ are total in $\mathcal L_z$.} The map
$t\mapsto(e^{\ii qt})_{q\in\QQ}$ is a continuous injection of\/ $\RR$,
so by the Lusin--Souslin theorem each coordinate $\omega_\iota$,
$\iota\in I$, is a Borel function of the $e_a$. The linear span of the
$e_a$ is a unital ${}^*$-algebra ($e_ae_b=e_{a+b}$,
$\overline{e_a}=e_{-a}$), so it is weakly dense in $L^\infty(\nu_z)$,
and hence norm dense in $L^2(\nu_z)$.

(ii) \emph{Gram matrix and generators.}
$\langle e_a\otimes\mathbf 1_\gamma,e_b\otimes\mathbf 1_{\gamma'}\rangle
=[\gamma=\gamma']\exp(-\frac12(b-a)^{\mathsf T}K_z(b-a))$ is continuous
in $z$. The algebra $M(\Gau_{X_z})$ is generated by the operators
$e_b\otimes1$ and $u_g$, acting by the fixed formulas
$(e_b\otimes1)(e_a\otimes\mathbf 1_\gamma)=e_{a+b}\otimes\mathbf
1_\gamma$ and $u_g(e_a\otimes\mathbf 1_\gamma)=e_{g\cdot a}\otimes
\mathbf 1_{g\gamma}$, where $(g\cdot a)_\iota=a_{g^{-1}\iota}$.

(iii) \emph{Borel Gram--Schmidt.} Enumerate the
$e_a\otimes\mathbf 1_\gamma$ as $v_1,v_2,\dots$, and discard $v_n$ on
the Borel set of $z$ where the Gram determinant of $v_n$ and the
previously kept vectors vanishes. On each Borel piece where the kept
indices among $v_1,\dots,v_n$ are fixed, the Gram--Schmidt vectors
$o_k=\sum_mc_{k,m}(z)v_m$ have coefficients continuous in finitely many
Gram entries. As $\dim\mathcal L_z=\infty$, the unitary operator
$V_z:o_k\mapsto\mathbf b_k$, with $(\mathbf b_k)$ the standard basis
of $\ell^2(\NN)$, identifies $\mathcal L_z$ with $\ell^2(\NN)$.

(iv) \emph{Effros measurability.} For a generator $x$ (one of the
operators $e_b\otimes1$, $u_g$),
$\langle\mathbf b_k,V_zxV_z^*\mathbf b_l\rangle
=\sum_{m,m'}\overline{c_{k,m}}c_{l,m'}\langle v_m,xv_{m'}\rangle$ is a
finite sum of Borel functions, since $xv_{m'}$ is again in the family.
Let $f_n(z)$ enumerate the finite products (including the empty
product $1$) of these operators and their adjoints and their
$(\QQ+\ii\QQ)$-linear combinations. Their matrix coefficients are
Borel (expand products through the basis), and $\|f_n(z)\|\leq r_n$
independently of $z$; as the weak topology on the ball of radius $r_n$
is compact metrizable and generated by matrix coefficients, each $f_n$
is Borel into it. So is $z\mapsto\|f_n(z)\|
=\sup_{k,l}|\langle\eta_k,f_n(z)\eta_l\rangle|$, where $(\eta_k)$
enumerates the finitely supported vectors of norm $\leq1$ with
coordinates in $\QQ+\ii\QQ$. Let $A_z$ be the unital ${}^*$-algebra
generated by the operators $V_zxV_z^*$; the $f_n(z)$ are norm dense in
$A_z$. By the bicommutant theorem $A_z$ is weakly dense in
$M_z:=V_zM(\Gau_{X_z})V_z^*$, and by Kaplansky's density theorem
\cite{Kap51} (see also \cite[Theorem~5.3.5]{KR83}) $(A_z)_1$ is weakly dense in
$(M_z)_1$.

\begin{proposition}\label{prop:borel}
The map $z\mapsto M_z$ from $\mathcal M_H$ to $\vN(\ell^2(\NN))$ is
Borel, and $M_z\cong M(\Gau_{X_z})$ is a $\mathrm{II}_1$ factor.
\end{proposition}
\begin{proof}
Let $O$ be weakly open. We claim
$\{z:(M_z)_1\cap O\neq\varnothing\}=\bigcup_n\{z:\|f_n(z)\|<1,\
f_n(z)\in O\}$, which is Borel by (iv). The inclusion $\supseteq$ is
clear. Conversely, if\/ $(M_z)_1\cap O\neq\varnothing$, then by (iv)
there is $a\in(A_z)_1\cap O$. Since $O$ is also norm open, there are
$t\in(0,1)$ and $\varepsilon>0$ such that $O$ contains the norm ball
of radius $\varepsilon$ about $(1-t)a$. Choose $n$ with
$\|f_n(z)-(1-t)a\|<\min(t,\varepsilon)$; then $f_n(z)\in O$ and
$\|f_n(z)\|<(1-t)+t=1$. The second claim is Theorem~\ref{thm:F}.
\end{proof}

\begin{corollary}\label{cor:stab}
Let $N$ be a von Neumann algebra on $\ell^2(\NN)$. The map
$z\mapsto M_z\mathbin{\bar\otimes}N$ from $\mathcal M_H$ to
$\vN(\ell^2(\NN)\otimes\ell^2(\NN))$ is Borel. For
$N=B(\ell^2(\NN))$ its values are $\mathrm{II}_\infty$ factors.
\end{corollary}
\begin{proof}
The unit ball of $N$ is separable and metrizable in the weak
topology, so there is a countable unital ${}^*$-algebra $N_0$ over
$\QQ+\ii\QQ$ which is weakly dense in $N$; for $N=B(\ell^2(\NN))$ one
can take the $(\QQ+\ii\QQ)$-span of\/ $1$ and the matrix units. Let
$B_z$ be the linear span of the operators $a\otimes b$ with
$a\in A_z$, $b\in N_0$. It is a unital ${}^*$-algebra whose weak
closure contains $M_z\otimes1$ and $1\otimes N$, and is therefore
$M_z\mathbin{\bar\otimes}N$. Let $g_m(z)$ enumerate the
$(\QQ+\ii\QQ)$-linear combinations of the operators
$f_n(z)\otimes b$, $b\in N_0$. They are norm dense in $B_z$, are
bounded independently of $z$, and have Borel matrix coefficients,
hence Borel norms as in (iv). By Kaplansky's density theorem the unit
ball of $B_z$ is weakly dense in that of $M_z\mathbin{\bar\otimes}N$,
and the proof of Proposition~\ref{prop:borel} applies verbatim with
the $g_m$ in place of the $f_n$. (Alternatively,
$M\mapsto M\mathbin{\bar\otimes}N$ is Borel by
\cite[Lemma~10]{ST09}.) For $N=B(\ell^2(\NN))$ the values are
$\mathrm{II}_\infty$ factors because the $M_z$ are $\mathrm{II}_1$
factors.
\end{proof}

\section{Proofs of Theorem~\ref{thm:C} and Corollary~\ref{cor:D}, and
further consequences}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{Upper bound} (Sasyk and T\"ornquist
\cite[Theorem~16(i)]{ST09}, see also \cite[Theorem~4.10]{TL12}). The map $M\mapsto M\otimes1\in
\vN(\HH\otimes\HH)$ is Borel (by \cite[Theorem~2 and its
Corollary]{Eff65}, as $x\mapsto x\otimes1$ is isometric and weakly
continuous on bounded sets), and reduces isomorphism on all of\/
$\vN(\HH)$ to unitary conjugacy, as $M\otimes1$ has properly infinite
commutant and isomorphisms of von Neumann algebras with properly
infinite commutants are spatial; unitary conjugacy is the orbit
equivalence relation of a Borel action of\/
$\UU(\HH\otimes\HH)\cong\UU(\HH)$ (both facts are due to Effros
\cite{Eff66}, see also \cite[proof of Corollary~15]{ST09}).

\emph{Lower bound.} By Section~\ref{sec:coding}, $E_{\UU(\HH)}$ is
Borel reducible to isometry of the spaces $X_z$ on $\mathcal M_H$.
Writing $\cong$ also for the isometry of metric spaces, we have by
Theorems~\ref{thm:E} and~\ref{thm:F}
\[
X_z\cong X_{z'}\Rightarrow\Gau_{X_z}\simAut\Gau_{X_{z'}}\Rightarrow
M(\Gau_{X_z})\cong M(\Gau_{X_{z'}})\Rightarrow
\Gau_{X_z}^{\otimes\ZZ}\simAut\Gau_{X_{z'}}^{\otimes\ZZ}\Rightarrow
X_z\cong X_{z'},
\]
and $z\mapsto M_z$ is Borel by Proposition~\ref{prop:borel}. So
$E_{\UU(\HH)}$ is Borel reducible to isomorphism of separable
$\mathrm{II}_1$ factors. As the $\mathrm{II}_1$ factors form a Borel
subset of the factors and of\/ $\vN(\HH)$ (Section~\ref{sec:dst}), the
lower bound passes to both.

\emph{$\mathrm{II}_\infty$ factors.} The upper bound is the
restriction of the upper bound for von Neumann algebras to the Borel
set of\/ $\mathrm{II}_\infty$ factors (Section~\ref{sec:dst}). For the
lower bound, fix a unitary operator from
$\ell^2(\NN)\otimes\ell^2(\NN)$ onto $\ell^2(\NN)$. By
Corollary~\ref{cor:stab}, $z\mapsto
M_z\mathbin{\bar\otimes}B(\ell^2(\NN))$ is then a Borel map from
$\mathcal M_H$ into the $\mathrm{II}_\infty$ factors on
$\ell^2(\NN)$. If $X_z$ and $X_{z'}$ are isometric, then
$M_z\cong M_{z'}$ by the implications displayed above, so the
stabilizations are isomorphic. Conversely, if the stabilizations of
$M_z$ and $M_{z'}$ are isomorphic, then $M_z\cong M_{z'}$ by
Proposition~\ref{prop:amp}, and $X_z$, $X_{z'}$ are isometric, again
by the implications displayed above.

\emph{Factors of type $\mathrm{III}_\lambda$.} Fix $\lambda\in[0,1]$
and an amenable factor $P_\lambda$ of type $\mathrm{III}_\lambda$ on
$\ell^2(\NN)$: for instance the Powers factor if\/ $0<\lambda<1$, the
Araki--Woods factor of type $\mathrm{III}_1$ if\/ $\lambda=1$, and a
Krieger factor of type $\mathrm{III}_0$ if\/ $\lambda=0$. If $M$ is a
$\mathrm{II}_1$ factor, then
$S(M\mathbin{\bar\otimes}P_\lambda)=S(P_\lambda)$ for the invariant
$S$ of Connes \cite[Corollaire~3.2.8]{Con73}, so
$M\mathbin{\bar\otimes}P_\lambda$ is a factor of type
$\mathrm{III}_\lambda$. The upper bound is again the restriction of
the upper bound for von Neumann algebras, now to the Borel set
$\mathcal F_{\mathrm{III}_\lambda}(\ell^2(\NN))$ (\cite{HW98}, see
Lemma~\ref{lem:IIIborel}). For the lower bound, by
Corollary~\ref{cor:stab} the map
$z\mapsto M_z\mathbin{\bar\otimes}P_\lambda$, composed with the fixed
unitary from $\ell^2(\NN)\otimes\ell^2(\NN)$ onto $\ell^2(\NN)$, is a
Borel map from $\mathcal M_H$ into the factors of type
$\mathrm{III}_\lambda$ on $\ell^2(\NN)$. By
Proposition~\ref{prop:amenable},
$M_z\mathbin{\bar\otimes}P_\lambda\cong
M_{z'}\mathbin{\bar\otimes}P_\lambda$ if and only if\/
$M_z\cong M_{z'}$, that is, if and only if $X_z$ and $X_{z'}$ are
isometric.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
By Corollary~\ref{cor:B} and the definition of $E_{\UU(\HH)}$, every
$E^G_X$ is Borel reducible to $E_{\UU(\HH)}$, which by
Theorem~\ref{thm:C} is Borel bireducible with each of the
isomorphism relations in question. These are therefore complete for orbit
equivalence relations, $E_{\UU(\HH)}$ being itself an orbit
equivalence relation.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:G}]
(a) Isomorphism of separable $C^*$-algebras, linear isometry of
separable Banach spaces, isometry of Polish metric spaces and
homeomorphism of compact metric spaces are complete for orbit
equivalence relations, by \cite{Sab16} (with \cite{EFPRTT13}),
\cite{Mel07}, \cite{CGK01} (see also \cite{GK03,Cle12}) and \cite{Zie16} respectively. So are the
isomorphism relations of Corollary~\ref{cor:D}, and any two
relations which are complete for orbit equivalence relations are Borel
bireducible.

(b) Let $F$ be the relation of isomorphism of separable Banach spaces,
on the standard Borel space of closed linear subspaces of $C[0,1]$. By
\cite{FLR09}, every analytic equivalence relation on a standard Borel
space is Borel reducible to $F$. The orbit equivalence relation of a
Borel action of a Polish group $G$ on a standard Borel space $X$ is
analytic, being the image of the Borel map $(g,x)\mapsto(x,g\cdot x)$
on $G\times X$. Hence $E_{\UU(\HH)}\leq_BF$, and by (a) and
Theorem~\ref{thm:C} every relation in (a) is Borel reducible to $F$.
Conversely, suppose that $F$ is Borel reducible to one of the
relations in (a), hence to $E_{\UU(\HH)}$. Let $E_1$ be the
equivalence relation on $\RR^\NN$ in which two sequences are
equivalent if they agree in all but finitely many terms. It is Borel,
so $E_1\leq_BF\leq_BE_{\UU(\HH)}$. This contradicts the theorem of
Kechris and Louveau \cite[Section~4]{KL97} that $E_1$ is not Borel
reducible to the orbit equivalence relation of any Borel action of a
Polish group.
\end{proof}

\subsection{Actions and representations}
For a countable group $\Lambda$, $A(\Lambda,Y,\nu)$ is the Polish
space of pmp actions of\/ $\Lambda$ on $(Y,\nu)$. As Gao's reduction
takes infinite values (Section~\ref{sec:dst}), $E_{\UU(\HH)}$ is Borel
reducible to isometry of the spaces $X_z$ on the open set
$\mathcal M_H^{(2)}\subseteq\mathcal M_H$ of codes of spaces with at
least two points.

\begin{lemma}\label{lem:models}\leavevmode
\begin{enumerate}
\item[(a)] If $X$ has at least two points, $\HH_X$ is
infinite-dimensional.
\item[(b)] There are Borel maps $z\mapsto\pi_z$ from
$\mathcal M_H^{(2)}$ to the orthogonal representations of $S$ on
$\ell^2_\RR(\NN)$, and $z\mapsto a_z\in A(S,\RR^\NN,\mathsf n^{\NN})$,
$\mathsf n=N(0,1)$, with $\pi_z$ equivalent to $\pi_{X_z}$ and $a_z$
conjugate to $\Gau_{X_z}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If\/ $\dim\HH_X<\infty$, then $\VV_m=\HH_X$ for some $m$
(Lemma~\ref{lem:swap}(a) with $\KK=\RR$), so by
Lemma~\ref{lem:swap}(b) the orthogonal operators $\pi_X(\tau_{ij})$,
$i,j>m$, equal $c_{ij}\cdot1$; hence $c_{ij}=1$, i.e.\ $x_i=x_j$ for
all $i,j>m$, and $X=\overline{\{x_i:i>m\}}$ is a point.

(b) Borel Gram--Schmidt (item (iii) of Section~\ref{sec:crossed})
applied to the $\xi_{q^\psi}$, $\psi\in J$, with Gram matrix $k_z$,
gives by (a) orthogonal operators $U_z:\HH_{X_z}\to\ell^2_\RR(\NN)$
such that $\pi_z(s)=U_z\pi_{X_z}(s)U_z^{-1}$ has Borel matrix
coefficients. Let $a_z(s)=T_{\pi_z(s)}$ on the Gaussian space
$(\RR^\NN,\mathsf n^\NN)$ with coordinate variables. By
Lemma~\ref{lem:fock}, applied to the identity representation of the
orthogonal group of\/ $\ell^2_\RR(\NN)$, the Koopman operator of $T_O$
on mean-zero functions is $V^*\Fock(O)V$, which depends continuously
on the orthogonal operator $O$ in the strong operator topology; as the
topology of\/ $\Aut(\RR^\NN,\mathsf n^\NN)$ is
induced by the Koopman representation, $z\mapsto a_z$ is Borel, and
$T_{U_z}$ conjugates $\Gau_{X_z}$ to $a_z$.
\end{proof}

\begin{corollary}\label{cor:actions}
Each of the following relations is Borel above $E_{\UU(\HH)}$; by
Corollary~\ref{cor:B} it is Borel bireducible with $E_{\UU(\HH)}$,
hence complete for orbit equivalence relations:
\begin{enumerate}
\item[(a)] conjugacy up to $\Aut(S)$ of pmp actions of $S$ on a
standard nonatomic probability space;
\item[(b)] unitary equivalence up to $\Aut(S)$ of unitary
representations of $S$ on $\HH$ \textup{(}$\pi\sim\pi'$ if\/
$\pi'(\delta(s))=U\pi(s)U^*$ for some $U\in\UU(\HH)$,
$\delta\in\Aut(S)$ and all $s$\textup{)}, and its orthogonal analogue.
\end{enumerate}
\end{corollary}
\begin{proof}
\emph{Upper bounds} (using Corollary~\ref{cor:B}). By the isomorphism
theorem for measures \cite[Theorem~17.41]{Kec95}, all standard
nonatomic probability spaces are isomorphic, so in (a) we may take
$(Y,\nu)=(\RR^\NN,\mathsf n^\NN)$. By
Lemma~\ref{lem:aut}, these are the orbit equivalence relations of the
continuous actions of\/ $\Aut(Y,\nu)\times\Sym(\NN)$ on $A(S,Y,\nu)$
and of\/ $\UU(\HH)\times\Sym(\NN)$ on the representations of $S$, by
$((T,\theta)\cdot a)(s)=T\,a(\theta^{-1}s\theta)\,T^{-1}$ and
$((U,\theta)\cdot\pi)(s)=U\,\pi(\theta^{-1}s\theta)\,U^*$; apply
Corollary~\ref{cor:B}.

\emph{Lower bounds.} (a) $z\mapsto a_z$ is a reduction by
Theorem~\ref{thm:E}. (b) By Corollary~\ref{cor:reps}, $X_z$ and
$X_{z'}$ are isometric if and only if\/ $\pi_z\sim\pi_{z'}$, if and
only if their complexifications are unitarily equivalent up to an
automorphism of $S$; so $z\mapsto\pi_z$ is a reduction for the
orthogonal relation, and $z\mapsto(\pi_z)_\CC$ for the unitary one.
\end{proof}

\begin{remark}[Limits of the method]\label{rem:noKoopman}
Our reduction is detected by Koopman representations up to the
uncountable group $\Aut(S)$ (Proposition~\ref{prop:backward}). Up to a
countable group of automorphisms this is impossible: for a countable
group $\Lambda$ and a countable subgroup $\Lambda_1\leq\Aut(\Lambda)$,
the relation ``$\kappa_a\cong\kappa_b\circ\delta$ for some
$\delta\in\Lambda_1$'' between the Koopman representations of pmp
actions $a,b$ of\/ $\Lambda$ is Borel \cite{HT12}, whereas
$E_{\UU(\HH)}$ is not, being $\geq_B$ isomorphism of\/
$\mathrm{II}_1$ factors, which is not Borel
\cite[Corollary~15]{ST09}; so the method says nothing about Sabok's
conjecture \cite[Conjecture~4.1]{BCF23}.
\end{remark}


{\small
\begin{thebibliography}{EFP+13}
\setlength{\itemsep}{0pt}

\bibitem[AP]{AP}
C.~Anantharaman and S.~Popa,
\emph{An Introduction to $\mathrm{II}_1$ Factors},
book draft, \url{https://www.math.ucla.edu/~popa/Books/IIunV15.pdf}.

\bibitem[Azo83]{Azo83}
E.~A.~Azoff,
Borel maps on sets of von Neumann algebras,
\emph{J. Operator Theory} \textbf{9} (1983), no.~2, 319--340.

\bibitem[BCF+23]{BCF23}
J.~Buzzi, N.~Chandgotia, M.~Foreman, S.~Gao, F.~Garc\'{\i}a-Ramos,
A.~Gorodetski, F.~Le~Ma\^{\i}tre, F.~Rodr\'{\i}guez-Hertz, and M.~Sabok,
Open questions in descriptive set theory and dynamical systems,
preprint, 2023.
\href{https://arxiv.org/abs/2305.00248}{arXiv:2305.00248}.

\bibitem[BHV08]{BHV08}
B.~Bekka, P.~de~la~Harpe, and A.~Valette,
\emph{Kazhdan's Property (T)},
New Math. Monogr., vol.~11, Cambridge Univ. Press, Cambridge, 2008.

\bibitem[BK96]{BK96}
H.~Becker and A.~S.~Kechris,
\emph{The Descriptive Set Theory of Polish Group Actions},
London Math. Soc. Lecture Note Ser., vol.~232,
Cambridge Univ. Press, Cambridge, 1996.

\bibitem[Bou13]{Bou13}
R.~Boutonnet,
W$^*$-superrigidity of mixing Gaussian actions of rigid groups,
\emph{Adv. Math.} \textbf{244} (2013), 69--90.

\bibitem[CDH10]{CDH10}
I.~Chatterji, C.~Dru\c{t}u, and F.~Haglund,
Kazhdan and Haagerup properties from the median viewpoint,
\emph{Adv. Math.} \textbf{225} (2010), no.~2, 882--921.

\bibitem[CG17]{CG17}
C.~Chang and S.~Gao,
The complexity of the classification problem of continua,
\emph{Proc. Amer. Math. Soc.} \textbf{145} (2017), no.~3, 1329--1342.

\bibitem[CGK01]{CGK01}
J.~D.~Clemens, S.~Gao, and A.~S.~Kechris,
Polish metric spaces: their classification and isometry groups,
\emph{Bull. Symbolic Logic} \textbf{7} (2001), no.~3, 361--375.

\bibitem[Cho82]{Cho82}
M.~Choda,
Inner amenability and fullness,
\emph{Proc. Amer. Math. Soc.} \textbf{86} (1982), no.~4, 663--666.

\bibitem[Cie19]{Cie19}
T.~Cie\'sla,
Completeness of the homeomorphism relation of locally connected
continua,
\emph{Proc. Amer. Math. Soc.} \textbf{147} (2019), no.~3, 1269--1276.

\bibitem[Cle12]{Cle12}
J.~D.~Clemens,
Isometry of Polish metric spaces,
\emph{Ann. Pure Appl. Logic} \textbf{163} (2012), no.~9, 1196--1209.

\bibitem[CMV04]{CMV04}
P.-A.~Cherix, F.~Martin, and A.~Valette,
Spaces with measured walls, the Haagerup property and property (T),
\emph{Ergodic Theory Dynam. Systems} \textbf{24} (2004), no.~6,
1895--1908.

\bibitem[CV06]{CV06}
P.~J.~Cameron and A.~M.~Vershik,
Some isometry groups of the Urysohn space,
\emph{Ann. Pure Appl. Logic} \textbf{143} (2006), 70--78.
\href{https://arxiv.org/abs/math/0407186}{arXiv:math/0407186}.

\bibitem[Con73]{Con73}
A.~Connes,
Une classification des facteurs de type $\mathrm{III}$,
\emph{Ann. Sci. \'Ecole Norm. Sup. (4)} \textbf{6} (1973), 133--252.

\bibitem[Con74]{Con74}
A.~Connes,
Almost periodic states and factors of type $\mathrm{III}_1$,
\emph{J. Funct. Anal.} \textbf{16} (1974), 415--445.

\bibitem[Con76]{Con76}
A.~Connes,
Classification of injective factors. Cases $\mathrm{II}_1$,
$\mathrm{II}_\infty$, $\mathrm{III}_\lambda$, $\lambda\neq1$,
\emph{Ann. of Math. (2)} \textbf{104} (1976), no.~1, 73--115.

\bibitem[CHS85]{CHS85}
A.~Connes, U.~Haagerup, and E.~St\o rmer,
Diameters of state spaces of type $\mathrm{III}$ factors,
in: \emph{Operator Algebras and their Connections with Topology and
Ergodic Theory (Bu\c{s}teni, 1983)}, Lecture Notes in Math.,
vol.~1132, Springer, Berlin, 1985, pp.~91--116.

\bibitem[Din12]{Din12}
L.~Ding,
On surjectively universal Polish groups,
\emph{Adv. Math.} \textbf{231} (2012), 2557--2572.
\href{https://arxiv.org/abs/1109.2283}{arXiv:1109.2283}.

\bibitem[DLP26]{DLP26}
L.~Ding, R.~Li, and B.~Peng,
Complete orbit equivalence relations and non-universal Polish groups,
\emph{J. Symbolic Logic}, published online 2026,
doi:10.1017/jsl.2026.10207.
\href{https://arxiv.org/abs/2601.13030}{arXiv:2601.13030}.

\bibitem[Dri18]{Dri18}
D.~Drimbe,
W$^*$-superrigidity for coinduced actions,
\emph{Internat. J. Math.} \textbf{29} (2018), no.~4, 1850033.

\bibitem[Eff65]{Eff65}
E.~G.~Effros,
The Borel space of von Neumann algebras on a separable Hilbert space,
\emph{Pacific J. Math.} \textbf{15} (1965), 1153--1164.

\bibitem[Eff66]{Eff66}
E.~G.~Effros,
Global structure in von Neumann algebras,
\emph{Trans. Amer. Math. Soc.} \textbf{121} (1966), 434--454.

\bibitem[EFP+13]{EFPRTT13}
G.~A.~Elliott, I.~Farah, V.~I.~Paulsen, C.~Rosendal, A.~S.~Toms, and
A.~T\"ornquist,
The isomorphism relation for separable $C^*$-algebras,
\emph{Math. Res. Lett.} \textbf{20} (2013), no.~6, 1071--1080.

\bibitem[FLR09]{FLR09}
V.~Ferenczi, A.~Louveau, and C.~Rosendal,
The complexity of classifying separable Banach spaces up to
isomorphism,
\emph{J. Lond. Math. Soc. (2)} \textbf{79} (2009), no.~2, 323--345.
\href{https://arxiv.org/abs/math/0610289}{arXiv:math/0610289}.

\bibitem[FRW11]{FRW11}
M.~Foreman, D.~J.~Rudolph, and B.~Weiss,
The conjugacy problem in ergodic theory,
\emph{Ann. of Math. (2)} \textbf{173} (2011), no.~3, 1529--1586.

\bibitem[FTT14]{FTT14}
I.~Farah, A.~S.~Toms, and A.~T\"ornquist,
Turbulence, orbit equivalence, and the classification of nuclear
$C^*$-algebras,
\emph{J. Reine Angew. Math.} \textbf{688} (2014), 101--146.

\bibitem[FW04]{FW04}
M.~Foreman and B.~Weiss,
An anti-classification theorem for ergodic measure preserving
transformations,
\emph{J. Eur. Math. Soc. (JEMS)} \textbf{6} (2004), no.~3, 277--292.

\bibitem[Gao05]{Gao05}
S.~Gao,
Unitary group actions and Hilbertian Polish metric spaces,
in: \emph{Logic and Its Applications},
Contemp. Math., vol.~380, Amer. Math. Soc., Providence, RI, 2005,
pp.~53--72.

\bibitem[Gao09]{Gao09}
S.~Gao,
\emph{Invariant Descriptive Set Theory},
Pure Appl. Math., vol.~293,
CRC Press, Boca Raton, FL, 2009.

\bibitem[GK03]{GK03}
S.~Gao and A.~S.~Kechris,
On the classification of Polish metric spaces up to isometry,
\emph{Mem. Amer. Math. Soc.} \textbf{161} (2003), no.~766.

\bibitem[GL26]{GL26}
E.~Gardella and M.~Lupini,
The complexity of conjugacy, orbit equivalence, and von Neumann
equivalence of actions of nonamenable groups,
\emph{Mem. Amer. Math. Soc.} \textbf{321} (2026), no.~1638.

\bibitem[GP03]{GP03}
S.~Gao and V.~Pestov,
On a universality property of some abelian Polish groups,
\emph{Fund. Math.} \textbf{179} (2003), 1--15.
\href{https://arxiv.org/abs/math/0205291}{arXiv:math/0205291}.

\bibitem[HC75]{HC75}
W.~Herer and J.~P.~R.~Christensen,
On the existence of pathological submeasures and the construction of
exotic topological groups,
\emph{Math. Ann.} \textbf{213} (1975), 203--210.

\bibitem[HMV19]{HMV19}
C.~Houdayer, A.~Marrakchi, and P.~Verraedt,
Fullness and Connes' $\tau$ invariant of type $\mathrm{III}$ tensor
product factors,
\emph{J. Math. Pures Appl. (9)} \textbf{121} (2019), 113--134.
\href{https://arxiv.org/abs/1611.07914}{arXiv:1611.07914}.

\bibitem[HPV13]{HPV13}
C.~Houdayer, S.~Popa, and S.~Vaes,
A class of groups for which every action is W$^*$-superrigid,
\emph{Groups Geom. Dyn.} \textbf{7} (2013), no.~3, 577--590.

\bibitem[HS90]{HS90}
U.~Haagerup and E.~St\o rmer,
Equivalence of normal states on von Neumann algebras and the flow
of weights,
\emph{Adv. Math.} \textbf{83} (1990), no.~2, 180--262.

\bibitem[HT12]{HT12}
G.~Hjorth and A.~T\"ornquist,
The conjugacy relation on unitary representations,
\emph{Math. Res. Lett.} \textbf{19} (2012), no.~3, 525--535.

\bibitem[HW98]{HW98}
U.~Haagerup and C.~Winsl\o w,
The Effros--Mar\'echal topology in the space of von Neumann algebras,
\emph{Amer. J. Math.} \textbf{120} (1998), no.~3, 567--617.

\bibitem[Ioa11]{Ioa11}
A.~Ioana,
W$^*$-superrigidity for Bernoulli actions of property (T) groups,
\emph{J. Amer. Math. Soc.} \textbf{24} (2011), no.~4, 1175--1226.

\bibitem[Jan97]{Jan97}
S.~Janson,
\emph{Gaussian Hilbert Spaces},
Cambridge Tracts in Math., vol.~129, Cambridge Univ. Press, Cambridge,
1997.

\bibitem[Kap51]{Kap51}
I.~Kaplansky,
A theorem on rings of operators,
\emph{Pacific J. Math.} \textbf{1} (1951), 227--232.

\bibitem[Kec95]{Kec95}
A.~S.~Kechris,
\emph{Classical Descriptive Set Theory},
Grad. Texts in Math., vol.~156, Springer-Verlag, New York, 1995.

\bibitem[Kec10]{Kec10}
A.~S.~Kechris,
\emph{Global Aspects of Ergodic Group Actions},
Math. Surveys Monogr., vol.~160,
Amer. Math. Soc., Providence, RI, 2010.

\bibitem[KL97]{KL97}
A.~S.~Kechris and A.~Louveau,
The classification of hypersmooth Borel equivalence relations,
\emph{J. Amer. Math. Soc.} \textbf{10} (1997), no.~1, 215--242.

\bibitem[KLP10]{KLP10}
D.~Kerr, H.~Li, and M.~Pichot,
Turbulence, representations, and trace-preserving actions,
\emph{Proc. Lond. Math. Soc. (3)} \textbf{100} (2010), no.~2, 459--484.

\bibitem[KR83]{KR83}
R.~V.~Kadison and J.~R.~Ringrose,
\emph{Fundamentals of the Theory of Operator Algebras, Vol.~I:
Elementary Theory},
Pure Appl. Math., vol.~100, Academic Press, New York, 1983.

\bibitem[KR86]{KR86}
R.~V.~Kadison and J.~R.~Ringrose,
\emph{Fundamentals of the Theory of Operator Algebras, Vol.~II:
Advanced Theory},
Pure Appl. Math., vol.~100, Academic Press, Orlando, FL, 1986.

\bibitem[KV20]{KV20}
P.~Krupski and B.~Vejnar,
The complexity of homeomorphism relations on some classes of compacta,
\emph{J. Symbolic Logic} \textbf{85} (2020), no.~2, 733--748.

\bibitem[LP18]{LP18}
M.~Lupini and A.~Panagiotopoulos,
Games orbits play and obstructions to Borel reducibility,
\emph{Groups Geom. Dyn.} \textbf{12} (2018), 1461--1483.

\bibitem[Meg01]{Meg01}
M.~G.~Megrelishvili,
Every semitopological semigroup compactification of the group
$H_+[0,1]$ is trivial,
\emph{Semigroup Forum} \textbf{63} (2001), 357--370.

\bibitem[Mel07]{Mel07}
J.~Melleray,
Computing the complexity of the relation of isometry between separable
Banach spaces,
\emph{MLQ Math. Log. Q.} \textbf{53} (2007), no.~2, 128--131.

\bibitem[MT21]{MT21}
I.~Moroz and A.~T\"ornquist,
The Borel complexity of von Neumann equivalence,
\emph{Ann. Pure Appl. Logic} \textbf{172} (2021), no.~5, 102913.

\bibitem[MvN43]{MvN43}
F.~J.~Murray and J.~von Neumann,
On rings of operators.~IV,
\emph{Ann. of Math. (2)} \textbf{44} (1943), 716--808.

\bibitem[Nie73]{Nie73}
O.~A.~Nielsen,
Borel sets of von Neumann algebras,
\emph{Amer. J. Math.} \textbf{95} (1973), 145--164.

\bibitem[Pes07]{Pes07}
V.~Pestov,
Forty-plus annotated questions about large topological groups,
in: \emph{Open Problems in Topology II} (E.~Pearl, ed.),
Elsevier, Amsterdam, 2007, pp.~439--450.
\href{https://arxiv.org/abs/math/0512564}{arXiv:math/0512564}.

\bibitem[Pet10]{Pet10}
J.~Peterson,
Examples of group actions which are virtually W$^*$-superrigid,
preprint, 2010.
\href{https://arxiv.org/abs/1002.1745}{arXiv:1002.1745}.

\bibitem[Pop06a]{Pop06c}
S.~Popa,
On a class of type $\mathrm{II}_1$ factors with Betti numbers
invariants,
\emph{Ann. of Math. (2)} \textbf{163} (2006), no.~3, 809--899.

\bibitem[Pop06b]{Pop06a}
S.~Popa,
Strong rigidity of $\mathrm{II}_1$ factors arising from malleable
actions of $w$-rigid groups.~I,
\emph{Invent. Math.} \textbf{165} (2006), no.~2, 369--408.

\bibitem[Pop06c]{Pop06b}
S.~Popa,
Strong rigidity of $\mathrm{II}_1$ factors arising from malleable
actions of $w$-rigid groups.~II,
\emph{Invent. Math.} \textbf{165} (2006), no.~2, 409--451.

\bibitem[Pop07a]{Pop07}
S.~Popa,
Cocycle and orbit equivalence superrigidity for malleable actions of
$w$-rigid groups,
\emph{Invent. Math.} \textbf{170} (2007), no.~2, 243--295.

\bibitem[Pop07b]{Pop07b}
S.~Popa,
On Ozawa's property for free group factors,
\emph{Int. Math. Res. Not. IMRN} \textbf{2007}, no.~11, Art.~ID
rnm036.

\bibitem[PU16]{PU16}
V.~G.~Pestov and V.~V.~Uspenskij,
Projectively universal countable metrizable groups,
\emph{Proc. Amer. Math. Soc.} \textbf{144} (2016), 4527--4532.
\href{https://arxiv.org/abs/1409.4108}{arXiv:1409.4108}.

\bibitem[PV10]{PV10}
S.~Popa and S.~Vaes,
Group measure space decomposition of $\mathrm{II}_1$ factors and
W$^*$-superrigidity,
\emph{Invent. Math.} \textbf{182} (2010), no.~2, 371--417.
\href{https://arxiv.org/abs/0906.2765}{arXiv:0906.2765}.

\bibitem[RS98]{RS98}
G.~Robertson and T.~Steger,
Negative definite kernels and a dynamical characterization of
property (T) for countable groups,
\emph{Ergodic Theory Dynam. Systems} \textbf{18} (1998), no.~1,
247--253.

\bibitem[Sab16]{Sab16}
M.~Sabok,
Completeness of the isomorphism problem for separable
$C^*$-algebras,
\emph{Invent. Math.} \textbf{204} (2016), no.~3, 833--868.
\href{https://arxiv.org/abs/1306.1049}{arXiv:1306.1049}.

\bibitem[Sch38]{Sch38}
I.~J.~Schoenberg,
Metric spaces and positive definite functions,
\emph{Trans. Amer. Math. Soc.} \textbf{44} (1938), no.~3, 522--536.

\bibitem[Ser80]{Ser80}
J.-P.~Serre,
\emph{Trees},
Springer-Verlag, Berlin, 1980.

\bibitem[SS25]{SS25}
F.~M.~Schneider and S.~Solecki,
Groups without unitary representations, submeasures, and the escape
property,
\emph{Math. Ann.} \textbf{391} (2025), 4145--4190.

\bibitem[ST09a]{ST09}
R.~Sasyk and A.~T\"ornquist,
The classification problem for von Neumann factors,
\emph{J. Funct. Anal.} \textbf{256} (2009), no.~8, 2710--2724.
\href{https://arxiv.org/abs/0903.4484}{arXiv:0903.4484}.

\bibitem[ST09b]{ST09b}
R.~Sasyk and A.~T\"ornquist,
Borel reducibility and classification of von Neumann algebras,
\emph{Bull. Symbolic Logic} \textbf{15} (2009), no.~2, 169--183.

\bibitem[ST10]{ST10}
R.~Sasyk and A.~T\"ornquist,
Turbulence and Araki--Woods factors,
\emph{J. Funct. Anal.} \textbf{259} (2010), no.~9, 2238--2252.

\bibitem[SU37]{SU37}
J.~Schreier and S.~Ulam,
\"Uber die Automorphismen der Permutationsgruppe der nat\"urlichen
Zahlenfolge,
\emph{Fund. Math.} \textbf{28} (1937), 258--260.

\bibitem[TL13]{TL12}
A.~T\"ornquist and M.~Lupini,
Set theory and von Neumann algebras,
in: \emph{Appalachian Set Theory 2006--2012},
London Math. Soc. Lecture Note Ser., vol.~406,
Cambridge Univ. Press, Cambridge, 2013, pp.~363--396.
\href{https://arxiv.org/abs/1501.00181}{arXiv:1501.00181}.

\bibitem[Ury27]{Ury27}
P.~Urysohn,
Sur un espace m\'etrique universel,
\emph{Bull. Sci. Math. (2)} \textbf{51} (1927), 43--64, 74--90.

\bibitem[Usp90]{Usp90}
V.~V.~Uspenskij,
On the group of isometries of the Urysohn universal metric space,
\emph{Comment. Math. Univ. Carolin.} \textbf{31} (1990), 181--182.
\href{https://dml.cz/handle/10338.dmlcz/106833}{dml.cz/handle/10338.dmlcz/106833}.

\bibitem[Usp08]{Usp08}
V.~V.~Uspenskij,
Unitary representability of free abelian topological groups,
\emph{Appl. Gen. Topol.} \textbf{9} (2008), 197--204.

\bibitem[vN39]{vN39}
J.~von~Neumann,
On infinite direct products,
\emph{Compositio Math.} \textbf{6} (1939), 1--77.

\bibitem[Zie16]{Zie16}
J.~Zielinski,
The complexity of the homeomorphism relation between compact metric
spaces,
\emph{Adv. Math.} \textbf{291} (2016), 635--645.

\end{thebibliography}
}
\end{document}